\pdfoutput=1
\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array,microtype}
\usepackage{graphicx}
\hypersetup{hypertexnames=false}
\usepackage[nameinlink,capitalize]{cleveref}
\theoremstyle{thmstyleone}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\csin}{c_{\sin}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}
\newcommand{\cT}{\mathcal T}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cA}{\mathcal A}
\newcommand{\sL}{\mathsf L}
\newcommand{\sG}{\mathsf G}
\newcommand{\sP}{\mathsf P}
\newcommand{\sQ}{\mathsf Q}
\newcommand{\sR}{\mathsf R}
\newcommand{\bK}{\mathbf K}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\arccosh}{arccosh}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\makeatletter
\newdimen\pagefoot@stretch
\def\@texttop{\begingroup\vbadness\@M\global\pagefoot@stretch\z@
 \loop\setbox\z@\vbox to\@colht{\unvcopy\@outputbox\vskip-\dp\@outputbox
 \vskip\z@\@plus\pagefoot@stretch}\@tempswafalse
 \ifnum\badness>100 \ifdim\pagefoot@stretch<\@colht\@tempswatrue\fi\fi
 \if@tempswa\global\advance\pagefoot@stretch2\p@\repeat\endgroup}
\def\@textbottom{\vskip\z@\@plus\pagefoot@stretch}
\@ifundefined{abstractfont}{}{\g@addto@macro\abstractfont{\relax\unboldmath}}
\@ifundefined{keywordfont}{}{\g@addto@macro\keywordfont{\relax\unboldmath}}
\AddToHook{env/equation/begin}{\everydisplay\expandafter{\the\everydisplay\textstyle}}
\AddToHook{env/equation*/begin}{\everydisplay\expandafter{\the\everydisplay\textstyle}}
\AddToHook{env/gather/begin}{}
\AddToHook{env/gather*/begin}{}
\AddToHook{env/multline/begin}{}
\AddToHook{env/multline*/begin}{}
\AddToHook{env/align*/begin}{}
\AddToHook{env/gathered/begin}{}
\makeatother

\begin{document}

\title{Resolvent energy of isospectral Jacobi matrices: persymmetric extremals and an \textit{L}-value}

\author*[1,2]{\fnm{Dmitry} \sur{Pasechnyuk-Vilensky}}\email{dmivilensky1@gmail.com}

\author[1]{\fnm{Martin} \sur{Tak\'a\v{c}}}\email{Takac.MT@gmail.com}

\affil[1]{\orgname{Mohamed bin Zayed University of Artificial Intelligence}, \orgaddress{\city{Abu Dhabi}, \country{United Arab Emirates}}}

\affil[2]{\orgdiv{Laboratoire Jean Kuntzmann}, \orgname{Universit\'e Grenoble Alpes}, \orgaddress{\city{Saint-Martin-d'H\`eres}, \country{France}}}

\abstract{Let $\cJ_n$ be the set of Jacobi matrices whose eigenvalues are the
zeros of the Jacobi polynomial $P_n^{(-1/2,\beta)}$, $\beta>-1$, and let
$E_n(J)=\sum_i[(I-J)^{-1}]_{ii}^2$. With $N=n+\frac12(\beta+\frac12)$, both
$\inf_{\cJ_n}E_n$ and $E_n$ at the persymmetric matrix of $\cJ_n$ equal
$\csin N^3(1+O(1/n))$ with an explicit constant $\csin=1.142692179\ldots$. The lower bound
$E_n(J)\ge\csin(\tr(I-J)^{-1})^{3/2}(1-O(1/n))$ holds for every Jacobi matrix whose
spectrum near $1$ has the shape of the Chebyshev zeros (a Chebyshev-type edge at $1$); it is the discretization of a continuum
inequality for densities on the line, whose remainder is a Hellinger stability estimate,
with explicit constants, for a functional of probability measures on an interval. The upper bound uses a representation of the resolvent diagonal by effective
resistances. The constant is given by a critical $L$-value, $\csin=\frac14+\frac{16}{\pi^2}L(g,2)$ for
$g(\tau)=\eta(2\tau)^{12}$; this expresses a moment of products of complete elliptic
integrals and a twelve-dimensional lattice sum through $L(g,2)$, and it gives the twist relation
$L(g_\chi,3)=\pi L(g,2)$ for the twist $g_\chi$ of $g$ by the character $\chi$ modulo $4$.}

\keywords{Jacobi matrices, inverse spectral problems, isospectral sets, persymmetric matrices, Krein strings, Legendre functions, critical $L$-values, elliptic integrals}

\pacs[MSC Classification]{47B36, 15A29, 33C45, 34L15, 49R05, 33E05, 11F67}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The problem}

A Jacobi matrix is a real symmetric tridiagonal matrix with positive
off-diagonal entries, the couplings of a chain on the vertices $1,\dots,n$. Fix $\beta>-1$ and let
$1>\zeta_{n,1}>\cdots>\zeta_{n,n}>-1$ be the zeros of the Jacobi polynomial
$P_n=P_n^{(-1/2,\beta)}$. The \emph{fiber} $\cJ_n$ consists of the
$n\times n$ Jacobi matrices with these eigenvalues, and the closed fiber $\bar\cJ_n$ consists of the
real symmetric tridiagonal matrices with these eigenvalues and nonnegative off-diagonal entries. By Tomei's theorem, $\bar\cJ_n$ is homeomorphic to the convex hull of the $n!$ permutations of $(1,\dots,n)$, and its interior $\cJ_n$ is diffeomorphic to $\R^{n-1}$~\cite[Section~3, p.~986; Section~4, p.~990, Lemma~4.4 and Theorem~4.1]{Tom84}; in particular $\cJ_n$ is dense in $\bar\cJ_n$. For
$J\in\bar\cJ_n$ let
\begin{equation}\label{eq:energy}
 G_J=(I-J)^{-1},\qquad d_i(J)=(G_J)_{ii},\qquad
 E_n(J)=\sum_{i=1}^n d_i(J)^2,\qquad M_n=\frac{\tr G_J}{n^2}.
\end{equation}
The trace is the same for all $J$: it equals
$\sum_k(1-\zeta_{n,k})^{-1}=P_n'(1)/P_n(1)=n(n+\beta+\frac12)$ by the
differentiation formula and the value at one~\cite[(18.9.15), Table~18.6.1]{DLMF},
so $M_n=(n+\beta+\frac12)/n$. The numbers $d_i(J)$ are the diagonal of the
Green function $(x-J)^{-1}$ of $J$ at the spectral edge $x=1$, and the
\emph{energy} $E_n(J)$ measures how unevenly their fixed sum is spread along the chain. Its square
root is the largest first-order response of the three-term recurrence of $J$ to a
change of the operator between steps, under a quadratic normalization of the change
(\cref{ss:context}).
Without the tridiagonal constraint the minimum follows from Cauchy--Schwarz
and Schur--Horn: among all real symmetric matrices with the spectrum of $G_J$,
the minimum of $\sum_id_i^2$ is $(\tr G_J)^2/n=n^3M_n^2$, attained by a matrix
with constant diagonal~\cite[Theorem~4, p.~622]{Hor54}. On $\bar\cJ_n$ the diagonal of $J$ has in general neither a convex nor a polyhedral image~\cite[p.~46]{BFR90}, and the diagonal of $k^{-1}\Lambda k$, for a suitable eigenvector matrix $k$ of $J=k\Lambda k^{-1}$, has the permutohedron of the eigenvalues as its image~\cite[Convexity Theorem, p.~42]{BFR90}. The tridiagonal
constraint raises the normalized minimum from $1$ to the constant
\begin{equation}\label{eq:csin}
 \csin=\frac4\pi\int_0^1\sqrt{p(1-p)}\,F(p)^2F(1-p)^2\dd p=1.142692179\ldots,
\end{equation}
where $F={}_2F_1(\frac12,\frac12;1;\cdot)$.
Exactly one matrix $J_n^*\in\cJ_n$ is \emph{persymmetric},
that is, $\sR J_n^*\sR=J_n^*$ for the reversal $\sR e_i=e_{n+1-i}$ of the standard basis
(\cref{app:finite}).

\begin{theorem}\label{thm:main}
Let $\beta>-1$ and $N=n+\frac12(\beta+\frac12)$. There is a constant
$A_\beta$, depending only on $\beta$, such that for all $n\ge1$
\begin{equation}\label{eq:main}
 \csin N^3\Bigl(1-\frac{A_\beta}n\Bigr)\ \le\ \inf_{J\in\bar\cJ_n}E_n(J)\ \le\ \inf_{J\in\cJ_n}E_n(J)
 \ \le\ E_n(J_n^*)\ \le\ \csin N^3\Bigl(1+\frac{A_\beta}n\Bigr).
\end{equation}
For $\beta=\pm\frac12$, $E_n(J_n^*)=\csin N^3(1+O(n^{-2}\log n))$ for $n\ge2$. In particular
$\inf_{\cJ_n}E_n/n^3$, $\inf_{\bar\cJ_n}E_n/n^3$ and $E_n(J_n^*)/n^3$ converge to $\csin$.
\end{theorem}

The normalization by $N^3$ is the trace normalization,
$N^2=\tr G_J+\frac14(\beta+\frac12)^2$ for $J\in\bar\cJ_n$, and the power $\frac32$ of the trace is the exact
response of the continuum bound to a dilation of the spectrum (\cref{lem:param}). At the precision of
\eqref{eq:main}, $N^3$ may be replaced by $n^3$; the refinement for $\beta=\pm\frac12$ requires $N^3$. The persymmetric matrix realizes the limiting
profile pointwise:
$d_i(J_n^*)=N\phi_{\sin}(t_i)(1+O(n^{-1}))$ with $t_i=(i-\frac12+\frac{N-n}2)/N$
whenever $\min(i,n+1-i)\ge\sqrt n$, where $\phi_{\sin}(t)=\sin(\pi t)F(p)F(1-p)$,
$p=\sin^2(\pi t/2)$, is a probability density with $\int_0^1\phi_{\sin}^2=\csin$
(\cref{thm:canonical}, \eqref{eq:profile}); $\phi_{\sin}$ and $\csin$ were introduced
in~\cite[Section~6]{PTCheb}.

The lower bound depends on the spectrum through its trace and its shape near $x=1$. Let $J$ be an
$n\times n$ real symmetric tridiagonal matrix with nonnegative off-diagonal entries and eigenvalues
$1>\zeta_1\ge\cdots\ge\zeta_n>-1$, and keep the notation \eqref{eq:energy}. We say that the
spectrum of $J$ has a \emph{Chebyshev-type edge} at $1$ with constant $C_0\ge1$ if
$\Sigma_J=\tr G_J=\sum_k(1-\zeta_k)^{-1}$ satisfies
\begin{equation}\label{eq:edge-hyp}
\begin{gathered}
 \frac{n^2}{C_0}\le\Sigma_J\le C_0n^2,\qquad
 \Bigl|(1-\zeta_1)\Sigma_J-\frac{\pi^2}8\Bigr|\le\frac{C_0}n,\\
 \Bigl|\sqrt{\frac{1-\zeta_1}{1-\zeta_k}}-\frac1{2k-1}\Bigr|\le\frac{C_0}n\quad(1\le k\le n).
\end{gathered}
\end{equation}
For the zeros $\cos((k-\frac12)\pi/n)$ of $T_n$, $\Sigma_J=n^2$, the middle left side is
$O(n^{-2})$, and the last one is $O(1/n)$, of exact order $1/n$ at $k=n$; since
$\sum_k(2k-1)^{-2}=\pi^2/8$, the middle condition says that the bulk of the spectrum contributes
$O(1/n)$ to $(1-\zeta_1)\Sigma_J$.

\begin{theorem}\label{thm:rate}
For every $C_0\ge1$ there is a constant $A$, depending only on $C_0$, such that every
real symmetric tridiagonal matrix $J$ with nonnegative off-diagonal entries whose spectrum has a
Chebyshev-type edge at $1$ with constant $C_0$ satisfies
\[
 E_n(J)\ \ge\ \csin\,(\tr G_J)^{3/2}\Bigl(1-\frac An\Bigr).
\]
\end{theorem}

If the last two conditions hold with $C_0\epsilon$ in place of $C_0/n$, $\epsilon\in(0,1]$, the same
proof gives the bound with $1-A(\epsilon+1/n)$. Summing the squares of the third condition gives
the middle one with $C(1+\log n)/n$, $C$ depending only on $C_0$, so without the middle condition the bound holds with $1-A(1+\log n)/n$. By \cref{lem:edge} the zeros of $P_n^{(-1/2,\beta)}$ have a Chebyshev-type edge with a
constant depending only on $\beta$, so \cref{thm:rate} gives the lower bound of
\cref{thm:main}, and the upper bound shows that $\csin$ is optimal in \cref{thm:rate} for
these spectra; the parameter $\beta$ acts at the edge $-1$ and enters through the trace, that
is, through $N$. The exponent
$-\frac12$ makes the edge Chebyshev-type: for $P_n^{(a,\beta)}$ the ratios
$(1-\zeta_{n,1})/(1-\zeta_{n,k})$ tend to $(j_{a,1}/j_{a,k})^2$, where $j_{a,k}$ are the
positive zeros of the Bessel function $J_a$~\cite[Theorem~8.1.2, (8.1.3), pp.~192--193]{Sz75}, and this limit
is $(2k-1)^{-2}$ only for $a=-\frac12$. Another exponent changes the canonical measure of
\cref{ss:canonical}, the base of \cref{sec:stability,sec:normal,sec:signs}.

The packing (\cref{prop:packing}) and the transfer to the zeros (\cref{prop:transfer}) cost a
factor $1+O(1/n)$ each. At finite $n$, $J_n^*$ is a critical point of $E_n$ on $\cJ_n$: in the coordinates
$\log(\mathfrak w_k/\mathfrak w_n)$, with the spectral weights $\mathfrak w_k$, the squared first coordinates
of the unit eigenvectors, the reversal $J\mapsto\sR J\sR$ preserves $E_n$ and is a point reflection about
$J_n^*$ (\cref{app:finite}), so the gradient of $E_n$ vanishes there, as in~\cite[Lemma~6.1]{PTCheb}.

\Cref{fig:kernel} compares $J_n^*$ for $\beta=-\frac12$ with the matrix
$J_n^{\rm si}$ of the Chebyshev semi-iterative method, the Jacobi matrix of the
orthonormalized polynomials of~\cite[(2.8)--(2.8$'$), p.~149]{GV61}; it has zero diagonal,
couplings $1/\sqrt2,\frac12,\dots,\frac12$, and the same spectrum
$\cos((k-\frac12)\pi/n)$. Its diagonal is $d_1=n$, $d_{m+1}=2(n-m)$ for
$1\le m<n$~\cite[Section~5, after Proposition~5.1]{PTCheb}, so
$E_n(J_n^{\rm si})=n^2+\frac23n(n-1)(2n-1)\sim\frac43n^3$.

\subsection{Method}

The lower bound (\cref{sec:packing,sec:continuum,sec:stability,sec:normal,sec:signs,sec:proof})
passes from $J$ to a density on the line and to a probability measure $\theta$ on
$(0,1)$. \Cref{prop:packing} packs $J$ into a density $m$ with $\int m^{3/2}=E_n(J)/n^3$ and the
spectrum of $n^{-2}G_J$ up to $1/n$ in the square roots. The ground state of $m$ turns the
energy into $\mu_1^{3/2}\sqrt{2/h}\,\cE_h(\theta)$ (\cref{lem:param}), with $\mu_1$ and $h$ explicit in
the spectrum. For the edge spectrum $\Lambda_k=2/(\pi^2(k-\frac12)^2)$ of the exponent
$-\frac12$, the ratios $\hat\Lambda_k=\Lambda_k/\Lambda_1=(2k-1)^{-2}$ give $h=\sum_{k\ge2}\hat\Lambda_k/(1-\hat\Lambda_k)=\sum_{k\ge2}\frac1{4k(k-1)}=\frac14$,
and the operator $T_\theta$ of $\theta$ (\cref{ss:measure}) has the eigenvalues $\hat\Lambda_{j+1}/((1-\hat\Lambda_{j+1})h)=1/(j(j+1))$ of the
uniform measure $\mathrm dp$, the case of equality in \cref{thm:stability}.
\Cref{sec:proof} derives \cref{thm:rate} from the following inequality, controlling $h$ and the
spectral defect $\mathfrak D(\theta)$ by \eqref{eq:edge-hyp}.

\begin{theorem}\label{thm:continuum}
Let $m\ge0$ be bounded with compact support and $\int m>0$, let $\mu_1>\mu_2\ge\cdots$ be the
eigenvalues of the operator $\cK_m$ with kernel $e^{-|x-z|}$ on $L^2(m\dd x)$, let
$E(m)=\int m^{3/2}\dd x$. Let $\theta$ be the probability measure on $(0,1)$ proportional to
$p(1-p)\dd Y(p)$, where $Y$ is the quantile function of the ground-state string measure of $m$
(\cref{ss:measure}), and $H_\theta=(\sqrt{\mathrm d\theta}-\sqrt{\mathrm dp})^2$ its Hellinger measure against
Lebesgue measure (\cref{sec:stability}). Then, with $r=\mu_1/\Lambda_1$,
$h=\sum_{k\ge2}\mu_k/(\mu_1-\mu_k)$, $\Omega(h)=\min(1,4h)^2/\sqrt{4h}$,
$\cE_*=\frac{\pi^3}{64}\csin$ and $c_H=\frac1{20}$,
\[
 E(m)\ \ge\ \csin\,r^{3/2}\,\Omega(h)\Bigl(1+\frac{c_H}{\cE_*}\int_0^1\sqrt{p(1-p)}\dd H_\theta(p)-\frac{\mathfrak D(\theta)}{\cE_*}\Bigr),
\]
where the spectral defect $\mathfrak D(\theta)\ge0$ is the explicit function of the ratios $\mu_k/\mu_1$ given by \cref{thm:stability,lem:string-measure}.
If $\mu_k=r\Lambda_k$ for all $k$, then $\Omega(h)=1$ and $\mathfrak D(\theta)=0$. The density $m_*$ of
\cref{lem:canonical}, which has support $\R$, has $\mu_k(m_*)=\Lambda_k$ and $E(m_*)=\csin$.
\end{theorem}

The term with $c_H$ is a quantitative stability estimate (\cref{thm:stability}) of Bianchi--Egnell type~\cite[Theorem, p.~19]{BE91}, \cite[Theorem~1, p.~3]{DEFFL25}, with a weighted squared Hellinger distance to the uniform measure in place of the squared distance to the optimizers, and with an explicit constant; it is informative when the $\mu_k$ are close to $r\Lambda_k$, so that $\mathfrak D(\theta)$ is small, as in \cref{thm:rate}. Its linear part is a series over Legendre polynomials (\cref{lem:normal}),
controlled by Ky Fan's principle once the coefficients $\omega_j$ of \eqref{eq:omega} decrease for $j\ge3$.
\Cref{sec:signs} writes them as integrals of explicit kernels against
$\sinh u\,Q_j(\cosh u)^2$, whose consecutive differences have decreasing
ratios, a new inequality for Legendre functions of the second kind (\cref{lem:legendre}); since the kernel that multiplies these differences is bounded above by a kernel with one sign change (\cref{prop:kernel}), one initial value decides the whole tail. The kernel estimates reduce, through the first three coefficients and coefficientwise majorants of a few theta series
(\cref{app:kernel}), to finitely many inequalities between explicit numbers; the program of \cref{ss:verify} checks them
and encloses four one-dimensional integrals, in exact rational arithmetic with outward rounding.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{kernel_figure.pdf}
\caption{Two Jacobi matrices of size $n=240$ with the spectrum
$\cos((k-\frac12)\pi/n)$ (the case $\beta=-\frac12$). (a) The kernel $G_{ij}/n$,
$G=(I-J)^{-1}$; since it is symmetric, each triangle shows one matrix: above the
diagonal the persymmetric matrix $J_n^*$, mirror-symmetric about the dashed
antidiagonal, below it the semi-iterative matrix $J_n^{\rm si}$. (b) The limits
of $G_{ii}/n=d_i/n$ at $t=(i-\frac12)/n$ (axis $i/n$), with their energies $\int_0^1(\cdot)^2$:
$2(1-t)$ for $J_n^{\rm si}$ and its reversal $2t$ (dashed), energy $\frac43$; $\phi_{\sin}$ of
\eqref{eq:profile} for $J_n^*$, energy $\csin=1.1427\ldots$; the constant
profile $1$ (dotted), the Schur--Horn value. Every profile has area one, so the
shaded regions above and below the constant profile have equal areas. Circles: the
values $d_i(J_{30}^*)/30$. In (a), white is $0$ and the darkest shade is $2$.}\label{fig:kernel}
\end{figure}

The upper bound (\cref{app:finite}) reads $d_i$ as an effective resistance.
For an explicit persymmetric chain with eigenvalues
$\cos((k-\frac12)\pi/N)$, shifted by $O(N^{-2})$, its electrical network (\cref{ss:context}) discretizes the Legendre form
$\int_0^\pi\sin s\,(\psi'^2+\frac14\psi^2)\dd s$, and Christoffel functions and norms of monic
orthogonal polynomials transfer the bound to the zeros of $P_n$.

\subsection{The constant}\label{ss:constant-intro}

Let $\bK=\frac\pi2F$ be the complete elliptic integral of the first kind as a
function of the parameter, let
$g(\tau)=\eta(2\tau)^{12}=\sum_{n\ {\rm odd}}a_ne^{2\pi in\tau}$ be the newform \textsf{4.6.a.a} of~\cite{LMFDB}
spanning $S_6(\Gamma_0(4))$~\cite[p.~84]{ORW}, let $\chi$ be the nontrivial
character modulo $4$, and let $g_\chi=\sum\chi(n)a_ne^{2\pi in\tau}$, the newform \textsf{16.6.a.b} of level $16$.
The $L$-functions $L(g,s)=\sum a_nn^{-s}$ and $L(g_\chi,s)=\sum\chi(n)a_nn^{-s}$, whose series
converge absolutely for $\Re s>\frac72$, continue to entire functions (\cref{sec:constant}).

\begin{theorem}\label{thm:lvalue}
The constant \eqref{eq:csin} satisfies
\begin{align*}
 \csin&=\frac14+\frac{16}{\pi^2}L(g,2)=\frac14+\frac{96}{\pi^4}L(g,4)=\frac14+\frac{16}{\pi^3}L(g_\chi,3)\\
 &=\frac14+64\!\sum_{n\ {\rm odd}}\!a_ne^{-\pi n}
 \Bigl[\frac1{2\pi n}+\frac1{\pi^2n^2}+\frac3{2\pi^3n^3}+\frac3{2\pi^4n^4}\Bigr].
\end{align*}
The form $g_\chi$ satisfies $g_\chi(i/(16y))=(4y)^6g_\chi(iy)$, its central value is
$L(g_\chi,3)=\pi L(g,2)$, and
\begin{equation}\label{eq:moment-identity}
 2\int_0^1\sqrt{p(1-p)}\,\bK(p)^2\bK(1-p)^2\dd p=\int_0^1p\,\bK(p)^3\bK(1-p)\dd p .
\end{equation}
\end{theorem}

The limiting profile $\phi_{\sin}$ is twice the diagonal of the Green function of the canonical
operator of \cref{ss:canonical}, a Legendre operator of degree $-\frac12$. Its
principal solutions are $\sqrt{\sin\pi t}$ times $F(p)$ and $F(1-p)$, the periods
of the Legendre family of elliptic curves, so $\csin=\int_0^1\phi_{\sin}^2$ is an integral of
a product of four periods; in the nome of the family it becomes the Mellin transform
of a theta product of weight six, which is the sum of an Eisenstein series and
the twist $g_\chi$ (\cref{sec:constant}).

\Cref{thm:lvalue} expresses the moment
$\int_0^1\sqrt{p(1-p)}\,\bK(p)^2\bK(1-p)^2\dd p=\frac{\pi^5}{64}\csin$ through $L(g,2)$. Wan and Zucker reduce such
moments to Mellin transforms of theta products~\cite[Proposition~1, (15)--(16), p.~261]{WZ},
and in their notation $\frac{\pi^3}8\csin$ is the twelve-dimensional lattice sum
$L(6,0,6;3)$. The arithmetic nature of the moments $\int_0^1(p(1-p))^{(k-1)/2}\bK(p)^k\bK(1-p)^k\dd p$,
of which ours is the case $k=2$, is investigated in~\cite{RWZ} and~\cite{Au2025}: for odd $k$ they are $L$-values of
level~$4$, as given in~\cite{Au2025}, and for even $k$ the method of~\cite{Au2025} also converts them into modular
$L$-values. For the same form $g$, Au records $\int_0^1\bK^4=24L(g,5)$ and
$\int_0^1\bK^3\bK(1-\cdot)=6\pi L(g,4)$~\cite{Au2025}, the second of which also follows
from \cref{sec:constant}. By Shimura's theorem~\cite[Theorem~1(ii), p.~212]{Shimura1977}, applied at $m=2$ with the trivial character
and at $m=3$ with $\chi$, whose values at $-1$ are both $(-1)^m$, and with the Gauss sum $2i$ of $\chi$, the ratio
$L(g_\chi,3)/(\pi L(g,2))$ is rational.
\cref{thm:lvalue} gives its value $1$, which we obtain from a modular-symbol relation
(cf.~\cite[Section~1.3(a), p.~21]{Man72}) on the ideal triangle with vertices $0,\frac14,i\infty$. The
relation is the weight-six analogue of the weight-four relations of Rogers, Wan and
Zucker~\cite[Section~5, (32)--(33)]{RWZ}. The identity \eqref{eq:moment-identity} (\cref{sec:constant}) is a linear relation among moments of products of four elliptic integrals; it ties the
new moment to $\int_0^1p\,\bK^3\bK(1-\cdot)$, half the sum of the two moments of $\bK^3\bK(1-\cdot)$ that Au records.

\subsection{Notation}\label{ss:notation}

Positive constants $C$ depend only on $\beta$ and change between estimates. Letters
introduced inside a proof are local to it, as are the letters introduced in \cref{sec:signs} with
\cref{app:kernel}, in \cref{sec:constant} and in \cref{app:finite}. The eigenvalues $\lambda_1(A)\ge\lambda_2(A)\ge\cdots$ of a compact positive operator $A$ are
listed with multiplicity and padded with zeros. \Cref{tab:notation} collects the notation.

\begin{table}[!t]
\caption{Notation}\label{tab:notation}
\begingroup
\small\renewcommand{\arraystretch}{1.08}
\centering
\begin{tabular}{@{}l@{\quad}>{\raggedright\arraybackslash}p{0.635\linewidth}@{\quad}r@{}}
\toprule
Symbol & Meaning & Where\\
\midrule
$P_n$, $\zeta_{n,k}=\cos\vartheta_k$ & $P_n^{(-1/2,\beta)}$, its zeros in decreasing order & \ref{sec:intro}, \ref{sec:packing}\\
$\cJ_n$, $\bar\cJ_n$, $J_n^*$ & fiber, closed fiber, persymmetric matrix & \ref{sec:intro}\\
$G_J$, $d_i$, $E_n$, $M_n$ & $(I-J)^{-1}$, its diagonal, energy, $n^{-2}\tr G_J$ & \eqref{eq:energy}\\
$\Sigma_J$, $C_0$ & $\tr G_J$, constant of a Chebyshev-type edge & \eqref{eq:edge-hyp}\\
$N$, $c_\beta$, $\Lambda_k$, $\gamma_k$ & $n+\frac12(\beta+\frac12)$, $\frac14-\beta^2$, $2/(\pi^2(k-\frac12)^2)$, eigenvalues of $n^{-2}G_J$ & \ref{sec:intro}, \ref{sec:packing}\\
$F$, $\bK$, $\csin$, $g$ & ${}_2F_1(\frac12,\frac12;1;\cdot)$, $\frac\pi2F$, the constant, $\eta(2\tau)^{12}$ & \ref{sec:intro}\\
$\sL$, $\sG$, $\phi_{\sin}$, $\vartheta$ & limiting operator, its Green kernel, $2\sG(t,t)$, angle~$\pi t$ & \ref{ss:canonical}\\
$m$, $E(m)$, $\cK_m$, $\mu_k$ & density on $\R$, $\int m^{3/2}$, operator with kernel $e^{-|x-z|}$ on $L^2(m)$, its eigenvalues & \ref{sec:packing}\\
$r$, $\Omega(h)$ & $\mu_1/\Lambda_1$, $\min(1,4h)^2/\sqrt{4h}$ & \ref{sec:intro}\\
$m_*$ & canonical density, spectrum $(\Lambda_k)$ & \ref{ss:canonical}\\
$\kappa$, $U$, $y$, $\rho$, $\varpi$, $b$ & $2/\mu_1$, ground-state product, string coordinate, string density, mass, half mean distance & \ref{sec:continuum}\\
$Y$, $\theta$, $\theta'$, $h$, $\hat\mu_k$, $\hat\lambda_k$ & quantile of $\rho\dd y$, probability measure of $m$ on $(0,1)$, $\mathrm d\theta_{\rm ac}/\mathrm dp$, $\kappa\varpi b$, $\mu_k/\mu_1$, $\hat\mu_k/(1-\hat\mu_k)$ & \ref{sec:continuum}\\
$w$, $K$, $\cH$, $T_\theta$, $K_\theta$ & $\sqrt{p(1-p)}$, $(\min(s,t)-st)/(w(s)w(t))$, its space with kernel vectors $k_s$, operators of $\theta$ & \ref{ss:measure}\\
$\lambda_j$, $\sigma_j$, $\Psi_j$, $v_j$, $\lambda_j^\theta$ & $1/(j(j+1))$, $\sqrt{\lambda_j}$, canonical eigenvectors, modes, eigenvalues of $T_\theta$ & \ref{ss:measure}, \ref{ss:canonical}\\
$u_p$, $S_{\theta,h}$, $\cE_h$, $S_\theta$, $\cE$ & cut vector, Green diagonal, functional, $S_{\theta,1/4}$, $\cE_{1/4}$ & \ref{ss:energy}\\
$S_*$, $\cE_*$ & $S_{\mathrm dp}$, ${\cE(\mathrm dp)=\pi^3\csin/64}$ & \ref{ss:canonical}\\
$t_p$, $Z$, $B$, $\cN$, $H_\theta$, $c_\theta$ & canonical residual, $wS_*^2$, $\int wS_*t_p^2$, normal, Hellinger measure, $(\sqrt{\lambda_1^\theta}+\sigma_1)^2$ & \ref{sec:stability}\\
$\sP_j$, $Q_j$, $\nu_j$, $\Upsilon_j$ & Legendre functions of both kinds, $j+\frac12$, modes of $\sL$ & \ref{ss:canonical}, \ref{sec:signs}\\
$\varsigma$, $\Phi$, $f$, $\xi_j$, $\omega_j$, $\Delta_j$ & Abel variable $\sin^2\vartheta$, $\phi_{\sin}^2/\sin\vartheta$ in $\varsigma$, Abel profile ($\cA f=\Phi$), profile coefficients, $-\frac{3\pi}{64}\varkappa_j\xi_j$, $\omega_j-\omega_{j+1}$ & \ref{sec:normal}\\
$\varkappa_j$, $c_H$, $\mathfrak D(\theta)$ & $(1-\frac1{4\nu_j^2})^2$, stability constant $\frac1{20}$, spectral defect & \ref{sec:normal}\\
\bottomrule
\end{tabular}

\endgroup
\end{table}

\subsection{Origin and context}\label{ss:context}

The problem comes from the Chebyshev iteration. Let $X$ be a real symmetric matrix
with spectrum in $[-1,1]$. Each $J\in\bar\cJ_n$ defines, for matrices
$X_1,\dots,X_n$, the recurrence
\begin{equation}\label{eq:three-term}
 \Pi_i=(X_i-J_{ii})\Pi_{i-1}-J_{i-1,i}^2\Pi_{i-2}\quad(1\le i\le n),\qquad
 \Pi_0=I,\quad\Pi_{-1}=0 .
\end{equation}
For $X_i=X$ the leading principal minors of $xI-J$ obey the same recurrence, so
${\Pi_n=\prod_k(X-\zeta_{n,k})}$ for every $J\in\bar\cJ_n$. If $X$ is the affine
image of a Hessian, with the spectral interval sent onto $[-1,1]$ and its lower end to
$1$, then $\Pi_i$ times a positive constant fixed by $J$ and the interval maps the
initial error to the $i$-th error of a gradient method with momentum. For
$\beta=-\frac12$ every $J$ yields after $n$ steps the Chebyshev iteration~\cite[(2.6)--(2.7), p.~149]{GV61},
$\Pi_n=2^{1-n}T_n(X)$. A Hessian that changes between steps, as for a nonquadratic
function, gives ${X_i=X+\delta A_i}$. For a unit vector $v$ with $Xv=v$,
\begin{equation}\label{eq:sensitivity}
 \partial_\delta\ip{v}{\Pi_nv}\big|_{\delta=0}=\det(I-J)\textstyle\sum_id_i(J)\ip{v}{A_iv}.
\end{equation}
Indeed, $\Pi_n$ is a combination, with coefficients depending only on $J$, of products
$X_{j_1}\cdots X_{j_k}$, $j_1>\cdots>j_k$, so by $\ip{v}{X^lA_iX^{l'}v}=\ip{v}{A_iv}$ the derivative in $X_i$
is $\ip{v}{A_iv}$ times its value for $1\times1$ matrices with $X=A_i=1$, where $X_i=1+\delta$ gives
$\Pi_n=\det(I-J+\delta e_ie_i^\top)=\det(I-J)(1+\delta d_i(J))$.
Relative to the unperturbed value $\ip{v}{\Pi_nv}=\det(I-J)$, the first-order response
at the bottom of the spectrum is $\sum_id_i(J)\ip{v}{A_iv}$; its maximum under
$\sum_i\ip{v}{A_iv}^2\le1$ is $E_n(J)^{1/2}$. Under $\max_i|\ip{v}{A_iv}|\le1$ the maximum is $\tr G_J$,
the same for all $J\in\bar\cJ_n$, and under $\sum_i|\ip{v}{A_iv}|\le1$ it is $\max_id_i(J)$; the
quadratic constraint, which gives the expected size of the response to independent perturbations
of unit variance, is the one that distinguishes the recurrences. The recurrences \eqref{eq:three-term} with $J\in\bar\cJ_n$ are realizations of the Chebyshev iteration,
compared in~\cite{PTCheb} by their response to a change of the operator between
steps. For $\beta=-\frac12$, $J_n^*$ is the sine--Jacobi matrix of~\cite[Theorem~6.1]{PTCheb},
and~\cite[Theorem~6.2]{PTCheb} proves $E_n(J_n^*)/n^3\to\csin$; \cref{thm:main} shows that $\csin$ is the
optimal constant of this sensitivity for every $\beta$ and gives the rate.
The extremal problem for the zeros of $P_n^{(\alpha,\beta)}$ is studied in~\cite{PTJac}: there $n^{-3}E_n(J_n^*)$
converges to the energy $c_*(\alpha)$ of a Schr\"odinger operator with two inverse-square ends for every
$\beta$~\cite[Theorem~2.1]{PTJac}, so $c_*(-\frac12)=\csin$; a packing lower bound equals $c_*(\alpha)$ at $\alpha=\frac12$~\cite[Theorems~3.2
and~3.3]{PTJac} and $(16/15)^{1/4}=1.0162\ldots$ at $\alpha=-\frac12$; and the persymmetric matrices are asymptotically
optimal for $\alpha$ near $\frac12$~\cite[Theorems~4.1 and~4.7]{PTJac}. \Cref{thm:main} proves their asymptotic
optimality at $\alpha=-\frac12$, with rates; \cref{thm:continuum} is a stability estimate with explicit constants at this
exponent, \cref{thm:rate} is its discrete form, and \cref{thm:lvalue} identifies the constant. \Cref{prop:packing}
refines~\cite[Proposition~3.1]{PTJac}, replacing its $\ell^1$ eigenvalue estimate by $|\sqrt{\mu_j}-\sqrt{\lambda_j}|\le1/n$, which
controls each $\mu_k/\mu_1$; \cref{lem:canonical} and the comparison chain of \cref{app:finite} specialize~\cite[Proposition~2.6 and Appendix~B.3]{PTJac}.

\Cref{thm:continuum} is an extremal eigenvalue problem for a string under a constraint on its
density. Krein found the extremal eigenvalues of a string of given mass with density
between two bounds~\cite[Section~9.3, Theorems~9.3.1 and~9.3.3, pp.~149--150]{Hen06}.
Under $\int_0^1q^\gamma=1$, $\gamma>1$, Egorov and Kondrat'ev find the minimum of the
first eigenvalue $\lambda_1$ of $-y''=\lambda qy$, $y(0)=y(1)=0$~\cite[Section~1, Theorem~1, p.~444]{EK96},
\cite[Section~9.2.3, Theorem~9.2.8, p.~147]{Hen06}; for $\gamma=\frac32$ this bounds $\int q^{3/2}$
below by a multiple of $\lambda_1^{-3/2}$. \Cref{thm:continuum} bounds $E(m)=\int m^{3/2}$ on the line
through all eigenvalues of $\cK_m$.

A Jacobi matrix is determined by its eigenvalues and the squared last coordinates of its unit
eigenvectors, which range over the open probability simplex~\cite[Section~3, (3.1)--(3.5), pp.~474--477]{Mos75};
for the persymmetric matrix, unique for a given spectrum~\cite[Theorem~3, p.~440]{Hoch74}, they are
proportional to $|P_n'(\zeta_{n,k})|^{-1}$~\cite[(47) and the Remark after it, p.~443]{Hoch74}. The diagonal entries
$((J-z)^{-1})_{ii}$, as functions of $z$, are the data of the interior inverse
problem~\cite[Section~6, Theorems~6.2 and~6.3, p.~285]{GS97}; $E_n$ is the sum of their squares at $z=1$.

With the Perron eigenvector $u$ of $J\in\cJ_n$ for $\zeta_{n,1}$, $u_1=1$, and $\epsilon_J=1-\zeta_{n,1}$,
$d_i(J)$ is $u_i^2$ times the effective resistance~\cite[Section~9.4, (9.11), p.~119, and Lemma~9.6, (9.17), p.~120]{LP17}
from $i$ to ground in the path network with conductances $J_{i,i+1}u_iu_{i+1}$ and $\epsilon_Ju_i^2$ to
ground, the finite-path analogue of the ground-state representation~\cite[Section~3, Theorem~3.2, (3.5), p.~7]{FSW08};
this reading gives the upper bound (\cref{lem:ground}).
With the expansion of the alternating Madelung sum
$M_{12}(s)=\sum_{x\in\mathbb Z^{12}\setminus\{0\}}(-1)^{x_1+\dots+x_{12}}|x|^{-2s}$ through
$L(g,s)$~\cite[(1.5), p.~2, and (B\,19), p.~16]{BCS22}, continued to $s=2$, \cref{thm:lvalue} reads
$\csin=\frac13-M_{12}(2)/\pi^2$. The coefficients of $g$ are Glaisher's twelve-square function $\Omega(n)$~\cite[(vii), p.~481, and Section~7, p.~484]{Gla07}.

\section{Packing the resolvent into a string}\label{sec:packing}

\subsection{The packed density}

Let $\cH_1$ be the Sobolev space $H^1(\R)$ with the norm
$\nrm f^2=\frac12\int_\R(f'^2+f^2)\dd x$. Its reproducing kernel is
$e^{-|x-z|}$, because $\frac12(-\partial_x^2+1)e^{-|x-z|}=\delta_z$; we write
$a_x\in\cH_1$ for the evaluation vector at $x$, so
$\ip{a_x}{a_z}=e^{-|x-z|}$ and $\nrm{a_x}=1$. For a bounded Borel function
$m\ge0$ with $\int_\R m\dd x<\infty$ let $\cK_m$ be the integral operator
with kernel $e^{-|x-z|}$ on $L^2(m\dd x)$, and
\[
 \cT_m=\int_\R a_x\otimes a_x\,m(x)\dd x\quad\text{on }\cH_1,\qquad
 E(m)=\int_\R m(x)^{3/2}\dd x .
\]
With $V_mf=f$ from $\cH_1$ to $L^2(m\dd x)$ we have $\cT_m=V_m^*V_m$ and
$\cK_m=V_mV_m^*$, so the two operators have the same nonzero eigenvalues
$\mu_1(m)\ge\mu_2(m)\ge\cdots$; $\cT_m$ is trace class with
$\tr\cT_m=\int m$. For $m$ of compact support, every nonzero eigenvalue of $\cK_m$, hence of $\cT_m$, is simple: an
eigenfunction $f$ of $\cK_m$ with eigenvalue $\mu$ gives
$u=\mu f=\int e^{-|\cdot-z|}m(z)f(z)\dd z$, a
solution of $-u''+u=(2/\mu)mu$ that is a multiple of $e^{-x}$ to the right of the support.

\begin{proposition}[Packing]\label{prop:packing}
Let $J$ be an $n\times n$ Jacobi matrix with spectrum in $(-1,1)$, and let
$G_J,d_i,E_n(J)$ be as in \eqref{eq:energy}. There are points $c_1<\cdots<c_n$ and intervals
$I_i\ni c_i$ with disjoint interiors and lengths $|I_i|=1/d_i$ such that
\begin{equation}\label{eq:gram}
 (G_J)_{ij}=\sqrt{d_id_j}\,e^{-|c_i-c_j|}\qquad(1\le i,j\le n),
\end{equation}
and the density $m=\sum_i(d_i/n)^2\ind_{I_i}$ satisfies
\begin{equation}\label{eq:packing}
\begin{gathered}
 \int_\R m\dd x=\frac{\tr G_J}{n^2},\qquad \int_\R\sqrt m\dd x=1,\qquad E(m)=\frac{E_n(J)}{n^3},\\
 \bigl|\sqrt{\mu_j(m)}-\sqrt{\lambda_j(n^{-2}G_J)}\bigr|\le\frac1n\quad(j\ge1).
\end{gathered}
\end{equation}
\end{proposition}

\begin{proof}
\emph{The doubled chain.} The construction rests on the classical fact that the
inverse of a Jacobi matrix is a single-pair matrix~\cite[Chapter~II, Section~3,
statements~5 and~(zh), pp.~95--100]{GK50}, the matrix form of a string with
beads~\cite[Chapter~III, Section~2, pp.~140--148]{GK50}. Since $-I<J<I$, the matrix $(I+J)/2$ is positive
definite and its Cholesky factor $B_J$, with $(I+J)/2=B_JB_J^\top$, is lower
bidiagonal with positive entries on both diagonals. Interleaving the two
index sets of
$D=\bigl(\begin{smallmatrix}0&B_J\\B_J^\top&0\end{smallmatrix}\bigr)$
gives a Jacobi matrix on the vertices $0,\dots,2n-1$ with zero diagonal and
positive couplings $b_k$ between $k$ and $k+1$, and $\nrm{D}=\nrm{B_J}<1$.
Let $\Gamma=(I-D)^{-1}$. The vertex $i$ of $J$ is the even vertex $2i-2$
of the doubled chain, and the Schur complement of the odd vertices gives
$\Gamma_{2i-2,2j-2}=[(I-B_JB_J^\top)^{-1}]_{ij}=2(G_J)_{ij}$. The Neumann series
shows $\Gamma_{kl}>0$. Removing vertex $l$ disconnects the chain, so for
$k\le l\le k'$ the columns $k'$ and $l$ of $\Gamma$ solve on the vertices left of
$l$ the same homogeneous recursion, and $\Gamma_{kk'}\Gamma_{ll}=\Gamma_{kl}\Gamma_{lk'}$.
Put $g_k=\Gamma_{kk}$, $x_0=0$ and
$x_{k+1}-x_k=-\log\bigl(\Gamma_{k,k+1}/\sqrt{g_kg_{k+1}}\bigr)$, which is
positive because the principal $2\times2$ minors of $\Gamma$ are positive. The
product rule gives $\Gamma_{kl}=\sqrt{g_kg_l}\,e^{-|x_k-x_l|}$, which is
\eqref{eq:gram} with $c_i=x_{2i-2}$. Eliminating all vertices except $k,k+1$
leaves the coupling $-b_k$, so
$g_kg_{k+1}-\Gamma_{k,k+1}^2=\Gamma_{k,k+1}/b_k$, that is,
$\eta_k:=\coth(x_{k+1}-x_k)=1+2b_k\Gamma_{k,k+1}$. The diagonal of
$(I-D)\Gamma=I$ reads $2g_k=\eta_{k-1}+\eta_k$ with $\eta_{-1}=\eta_{2n-1}=1$.

\emph{The intervals.} For the vertex $c_i=x_{2i-2}$ write
$\eta^-=\eta_{2i-3}$, $\eta^+=\eta_{2i-2}$, so $d_i=(\eta^-+\eta^+)/4$, and let
$I_i=[c_i-4\eta^+/(\eta^-+\eta^+)^2,\,c_i+4\eta^-/(\eta^-+\eta^+)^2]$, of length $1/d_i$.
Since $4\eta^-\eta^+\le(\eta^-+\eta^+)^2$, its right part is at most
$1/\eta^+=\tanh(x_{2i-1}-c_i)\le x_{2i-1}-c_i$, and for $i>1$ its left part is
at most $c_i-x_{2i-3}$. Hence $I_i\subset[x_{2i-3},x_{2i-1}]$ with $x_{-1}=-\infty$; the interiors are disjoint.

\emph{Square-root Weyl inequality.} Let $\mathbb P$ be the measure
$\sum_i(d_i/n^2)\,\mathrm{Unif}(I_i)\otimes\delta_{c_i}$ on $\R^2$ and define
$V,V'\colon\cH_1\to L^2(\mathbb P)$ by $(Vf)(x,z)=f(x)$ and $(V'f)(x,z)=f(z)$. Then
$\nrm{Vf}^2=\int f^2m$, so $V^*V=\cT_m$, and $V'^*V'=\sum_i(d_i/n^2)a_{c_i}\otimes a_{c_i}$,
whose nonzero eigenvalues are those of the Gram matrix
$(\sqrt{d_id_j}\,e^{-|c_i-c_j|}/n^2)=n^{-2}G_J$. For an interval $I=[c-a,c+a']$ of
length $\ell$, Cauchy's inequality gives $(f(x)-f(c))^2\le|x-c|\,|\int_c^xf'^2|$, and
averaging over $x\in I$,
\[
 \frac1\ell\int_I(f(x)-f(c))^2\dd x\le\frac{a^2\int_{c-a}^cf'^2+a'^2\int_c^{c+a'}f'^2}{2\ell}\le\frac\ell2\int_If'^2 .
\]
Since $(d_i/n^2)|I_i|=n^{-2}$,
\[
 \nrm{(V-V')f}^2\le\sum_i\frac{d_i}{n^2}\,\frac{|I_i|}2\int_{I_i}f'^2\le\frac1{2n^2}\int_\R f'^2\le\frac{\nrm f^2}{n^2}.
\]
By the minimax principle the singular values satisfy
$|s_j(V)-s_j(V')|\le\nrm{V-V'}\le1/n$, which is the last claim of
\eqref{eq:packing}.
\end{proof}

\subsection{The edge spectrum}

Write $\zeta_{n,k}=\cos\vartheta_k$, $0<\vartheta_1<\cdots<\vartheta_n<\pi$, and
\[
 N=n+\tfrac12\bigl(\beta+\tfrac12\bigr),\qquad c_\beta=\tfrac14-\beta^2,\qquad
 \vartheta_k^0=\frac{(k-\frac12)\pi}N,\qquad
 \Lambda_k=\frac2{\pi^2(k-\frac12)^2}.
\]
The eigenvalues of $n^{-2}G_J$ are
$\lambda_k(n^{-2}G_J)=[n^2(1-\zeta_{n,k})]^{-1}=[2n^2\sin^2(\vartheta_k/2)]^{-1}$ for
$k\le n$, and $\sum_k\Lambda_k=1$, $\Lambda_k/\Lambda_1=(2k-1)^{-2}$.

\begin{lemma}[Zeros]\label{lem:zeros}\label{lem:far-edge}
For $1\le k\le n$ and either sign of $c_\beta$,
\[
 |\vartheta_k-\vartheta_k^0|\le\frac{|c_\beta|}{2N^2}\tan\frac{\vartheta_k}2 ,
\]
and there is $c>0$, depending only on $\beta$, such that for every $n\ge1$
\begin{equation}\label{eq:far-edge}
 \pi-\vartheta_n\ge\frac cN .
\end{equation}
\end{lemma}

\begin{proof}
The function $u(\vartheta)=\cos^{\beta+1/2}(\vartheta/2)\,P_n(\cos\vartheta)$
satisfies $u''+(N^2+V)u=0$ on $[0,\pi)$ with $V=c_\beta/(4\cos^2(\vartheta/2))$,
by the Jacobi differential equation in the form~\cite[(2.1), p.~205]{BG88} with
the exponents $(-\frac12,\beta)$; $u$ is even, so $u'(0)=0$, and $u(0)=P_n(1)>0$.
The Pr\"ufer phase $\Phi$, defined by $(u,-u'/N)\in\R_+(\cos\Phi,\sin\Phi)$ and $\Phi(0)=0$,
satisfies $\Phi'=N+(V/N)\cos^2\Phi$ for either sign of $V$. At a zero of $u$,
$\cos\Phi=0$ and $\Phi'=N>0$, so $\Phi$ crosses each level $(k-\frac12)\pi$ exactly
once and increasingly, and $\Phi(\vartheta_k)=(k-\frac12)\pi$. Since
$|\Phi(\vartheta)-N\vartheta|\le N^{-1}\int_0^\vartheta|V|=\frac{|c_\beta|}{2N}\tan\frac\vartheta2$,
evaluation at $\vartheta_k$ gives the first bound. By~\cite[(4.1.3), p.~59]{Sz75},
$\cos(\pi-\vartheta_n)$ is the largest zero of $P_n^{(\beta,-1/2)}$, so $(1-\cos(\pi-\vartheta_n))^{-1}$ is at most
the sum $n(n+\beta+\frac12)/(2(\beta+1))$ of $(1-x)^{-1}$ over its zeros~\cite[(18.9.15), Table~18.6.1]{DLMF}.
Hence $\pi-\vartheta_n\ge2\sin\frac{\pi-\vartheta_n}2\ge2\sqrt{(\beta+1)/(n(n+\beta+\frac12))}$, which is
\eqref{eq:far-edge}.
\end{proof}

For $\beta=\pm\frac12$ the zeros are exactly $\vartheta_k^0$.

\begin{lemma}[Scaled edge spectrum]\label{lem:edge}
Let $J\in\bar\cJ_n$ and $\gamma_k=\lambda_k(n^{-2}G_J)$. There is $C$, depending only on $\beta$, such that
for every $n\ge1$
\[
 \Bigl|\frac{\gamma_1}{\Lambda_1}-M_n\Bigr|\le\frac C{n^2},\qquad
 \sup_{k\ge1}\Bigl|\sqrt{\gamma_k/\gamma_1}-\frac1{2k-1}\Bigr|\le\frac Cn .
\]
\end{lemma}

\begin{proof}
By \cref{lem:zeros} and \eqref{eq:far-edge}, $|\vartheta_1-\vartheta_1^0|\le C/N$, so $\vartheta_1\le\frac{2\pi}3$ for $N\ge N_0(\beta)$, and \cref{lem:zeros} gives $\vartheta_1=\vartheta_1^0(1+O(N^{-2}))$ and
$\sin(\vartheta_1/2)=\frac{\pi}{4N}(1+O(N^{-2}))$, so
\[
 \frac{\gamma_1}{\Lambda_1}=\frac{\pi^2}{16n^2\sin^2(\vartheta_1/2)}=\Bigl(\frac Nn\Bigr)^2\bigl(1+O(n^{-2})\bigr)=M_n+O(n^{-2}).
\]
Next, $\sqrt{\gamma_k/\gamma_1}=\sin(\vartheta_1/2)/\sin(\vartheta_k/2)$ and
$1/(2k-1)=\vartheta_1^0/\vartheta_k^0$. If $\vartheta_k\le2\pi/3$, \cref{lem:zeros} gives
$\vartheta_k=\vartheta_k^0(1+O(N^{-2}))$, and $|\log(\sin x/x)|\le x^2$ on $[0,\pi/3]$ gives
\[
 \frac{\sin(\vartheta_1/2)}{\sin(\vartheta_k/2)}=\frac{\vartheta_1}{\vartheta_k}\bigl(1+O(\vartheta_k^2)\bigr)
 =\frac{\vartheta_1^0}{\vartheta_k^0}+O(\vartheta_1\vartheta_k)+O(N^{-2})=\frac1{2k-1}+O(N^{-1}).
\]
If $\vartheta_k>2\pi/3$, then $\sin(\vartheta_1/2)/\sin(\vartheta_k/2)\le\vartheta_1\le C/N$, and by
\cref{lem:zeros} and \eqref{eq:far-edge}, $|\vartheta_k-\vartheta_k^0|\le|c_\beta|/(N^2(\pi-\vartheta_k))\le C/N$,
so $\vartheta_k^0\ge1$ for $N\ge N_0(\beta)$, the finitely many smaller $n$ only enlarging $C$, and $1/(2k-1)\le\vartheta_1^0\le C/N$. For $k>n$, $\gamma_k=0$ and
$1/(2k-1)<1/(2n)$.
\end{proof}

\section{The continuum problem and its spectral parametrization}\label{sec:continuum}

Throughout this section $m\ge0$ is a bounded Borel function with compact
support and $\int m>0$, and $\mu_k=\mu_k(m)$.

\subsection{The ground state}

Let $\kappa=2/\mu_1$, and let $u_-$ and $u_+$ be the solutions of $-u''+(1-\kappa m)u=0$ equal to
$e^{x}$ to the left and to $e^{-x}$ to the right of the support of $m$.

\begin{lemma}[Ground state]\label{lem:jost}
The solutions $u_\pm$ are positive and proportional, $u_-=B_0u_+$ with $B_0>0$. With
\[
 U=u_-u_+,\qquad \mathrm dy=\frac{\mathrm dx}U,\qquad
 \varpi=\int_\R mU\dd x,\qquad \rho(y)=\frac{m(x)U(x)^2}{\varpi},
\]
the coordinate $y$ ranges over $\R$ and $\rho\dd y$ is a probability measure
with compact support.
\end{lemma}

\begin{proof}
Let $g$ be an eigenfunction of $\cK_m$ for $\mu_1$. Since the kernel of $\cK_m$ is positive, $|g|$
is a maximizer of $\ip{g}{\cK_mg}/\nrm g^2$ whenever $g$ is, and $\int e^{-|\cdot-z|}m(z)|g(z)|\dd z>0$;
by simplicity (\cref{sec:packing}) we may take $g>0$. Then $u=\mu_1g=\int e^{-|\cdot-z|}m(z)g(z)\dd z$
solves $-u''+u=\kappa mu$ and is a positive multiple of $e^x$ to the left and of $e^{-x}$ to the right
of the support of $m$. Hence $u$ is a positive multiple of both $u_-$ and $u_+$, and $u_-=B_0u_+$ with
$B_0>0$. Outside the support, $U$ is a positive multiple of $e^{2x}$ on the left and of $e^{-2x}$ on the
right, so $y\to\pm\infty$ as $x\to\pm\infty$.
\end{proof}

Put $b=\frac12\iint|y-y'|\rho(y)\rho(y')\dd y\dd y'$, $h=\kappa\varpi b$, $\hat\mu_k=\mu_k/\mu_1$ and
$\hat\lambda_k=\hat\mu_k/(1-\hat\mu_k)$ for $k\ge2$.

\subsection{The string and its probability measure}\label{ss:measure}

Let $u_0=u_-=\sqrt{B_0U}$, the ground state of $m$, so that $-u_0''+(1-\kappa m)u_0=0$ and
$\mathrm dy=B_0\dd x/u_0^2$. The substitution $u=u_0f(y)$ is the ground-state
transformation~\cite[Section~2, (2.1), p.~4]{FSW08}:
$-u''+(1-\kappa m)u=-B_0^2u_0^{-3}f_{yy}$.
If $\cK_mg=\mu g$, then $u=\mu g$ solves $-u''+(1-\kappa m)u=(2/\mu-\kappa)mu$, and with
$u_0^4/B_0^2=U^2$ and $mU^2=\varpi\rho$ this becomes
\begin{equation}\label{eq:string}
 -\frac{\mathrm d^2f}{\mathrm dy^2}=\tau\rho f,\qquad
 \tau=\varpi\Bigl(\frac2\mu-\kappa\Bigr).
\end{equation}
The function $f=u/u_0$ is bounded, hence constant to the left and to the right of the
support of $\rho$: \eqref{eq:string} is the equation of a Krein string with mass distribution $\rho\dd y$~\cite[Section~1, (1.1)--(1.4), pp.~20--21]{KK74}, \cite[Section~5.1, pp.~147--148]{DM76} and free ends, $f'=0$ outside the support, with infinite tying constant for a string of finite length and mass~\cite[Section~5.1, p.~151]{DM76}. Conversely every bounded solution of
\eqref{eq:string} gives an eigenfunction of $\cK_m$. The level
$\tau=0$ belongs to $\mu_1$ and $f=1$; the positive levels are
$\tau_j=\varpi(2/\mu_{j+1}-\kappa)$, $j\ge1$.

Let $Y(p)$, $0<p<1$, be the quantile function of $\rho\dd y$, that is, the
left-continuous inverse of $y\mapsto\int_{-\infty}^y\rho$. Put
\[
 w(p)=\sqrt{p(1-p)},\qquad \mathrm d\theta=\frac{w^2\dd Y}b,\qquad
 \theta'=\frac{\mathrm d\theta_{\rm ac}}{\mathrm dp}.
\]
Jumps of $Y$, which come from the gaps of the support of $\rho$, are atoms
of $\theta$; for the step densities of \cref{prop:packing} there are finitely many,
and $\theta$ is absolutely continuous apart from them. In general $\theta$ may
also have a singular continuous part; \cref{sec:stability,sec:normal} treat arbitrary
probability measures. Integrating $Y(v)-Y(u)=\int_{[u,v)}\mathrm dY$ over $0<u<v<1$
gives $b=\int_0^1w^2\dd Y$, so $\theta$ is a probability measure on
$(0,1)$. Almost everywhere $Y'_{\rm ac}(p)=1/\rho(Y(p))>0$, as $\rho$ is bounded, so
\begin{equation}\label{eq:rho-r}
 \rho(Y(p))=\frac{w(p)^2}{b\,\theta'(p)}\quad\text{for a.e. }p .
\end{equation}

Let $\cH$ be the reproducing-kernel Hilbert space of
\[
 K(s,t)=\frac{\min(s,t)-st}{w(s)w(t)},\qquad \ip{k_s}{k_t}=K(s,t),\qquad K(s,s)=1 ;
\]
the kernel $w(s)w(t)K(s,t)$ is the Green kernel of $-\partial_p^2$ with Dirichlet
conditions on $(0,1)$.
For a probability measure $\theta$ on $(0,1)$ let
$T_\theta=\int k_s\otimes k_s\dd\theta(s)$ on $\cH$ and let $K_\theta$ be the
integral operator with kernel $K$ on $L^2(\theta)$. Both are positive and
trace class with the same nonzero eigenvalues $\lambda_j^\theta$, and
$\tr T_\theta=\int K(s,s)\dd\theta(s)=1$.

\begin{lemma}[String and measure]\label{lem:string-measure}\label{lem:param-data}
For $j\ge1$, $\lambda_j^\theta=1/(b\tau_j)$; equivalently,
$\lambda_j^\theta=\hat\lambda_{j+1}/h$. In particular $h=\sum_{k\ge2}\hat\lambda_k$.
\end{lemma}

\begin{proof}
Let $f$ solve \eqref{eq:string} with $\tau>0$ and put
$a(p)=\int_0^pf(Y(s))\dd s$. Then $a(0)=0$ and $a(1)=\int f\rho\dd y=0$,
because $\tau\int f\rho=-\int f''=0$. The function $f'(Y(p))$ has
derivative $f''(Y)Y'=-\tau f(Y(p))$ in $p$ and vanishes at $p=0$, so
$f'(Y(p))=-\tau a(p)$; on a gap of the support $f$ is affine and
$f(Y(p))$ jumps by $f'\cdot\Delta Y$. Hence, as measures,
\[
 -\mathrm d(a')=\tau a\dd Y=\tau b\,\frac{a}{w^2}\dd\theta,
 \qquad a(0)=a(1)=0 .
\]
Inverting $-\partial_p^2$ with Dirichlet conditions, the function $a/w$
satisfies $a/w=\tau b\,K_\theta(a/w)$. Here $|a(p)|\le\nrm f_\infty\min(p,1-p)\le2\nrm f_\infty w(p)^2$, so $a/w$ is bounded and lies in
$L^2(\theta)$, and $a\ne0$ unless $f\circ Y=0$, that is, $f=0$. Conversely, let $K_\theta\psi=\lambda\psi$
with $\lambda>0$. Then $a=w\psi=\lambda^{-1}w\int K(\cdot,s)\psi(s)\dd\theta(s)$ is continuous
with $a(0)=a(1)=0$, $a'$ has bounded variation ($\psi$ is bounded as $|K|\le1$, and $Y$ is bounded), and $-\mathrm d(a')=(\lambda b)^{-1}a\dd Y$. The function
$f$ with $f(Y(p))=a'(p)$ off the atoms of $\theta$ ($Y$ is strictly increasing), affine across the gaps and constant outside the
support of $\rho$, is bounded and solves \eqref{eq:string} with $\tau=1/(\lambda b)$, and
$\int_0^pf(Y(s))\dd s=a(p)$. The two maps are linear and inverse to each other, so the
correspondence is bijective and preserves multiplicities; the level $0$ ($f=1$) has
$\int f\rho\ne0$ and no counterpart. The
second form follows from $\tau_j=\varpi(2/\mu_{j+1}-\kappa)
=\varpi\kappa(1-\hat\mu_{j+1})/\hat\mu_{j+1}$ and $h=\kappa\varpi b$. Summing over $j$ and using
$\sum_j\lambda_j^\theta=\tr T_\theta=1$ gives $h=\sum_{k\ge2}\hat\lambda_k$.
\end{proof}

\subsection{The energy as a functional of the measure}\label{ss:energy}

For $p\in(0,1)$ let $u_p(s)=(s-\ind_{s>p})/w(s)$. For $h>0$ and a
probability measure $\theta$ define
\begin{equation}\label{eq:functional}
 S_{\theta,h}(p)=1+h\ip{u_p}{(I+hK_\theta)^{-1}u_p}_{L^2(\theta)},
 \qquad
 \cE_h(\theta)=\int_0^1\frac{w(p)}{\sqrt{\theta'(p)}}\,S_{\theta,h}(p)^2\dd p ,
\end{equation}
with $1/\sqrt{\theta'}=+\infty$ where $\theta'=0$. We write $S_\theta=S_{\theta,1/4}$ and
$\cE=\cE_{1/4}$.

Let $G_\rho$ be the Green function of $-\partial_y^2+\kappa\varpi\rho$ with free ends, that
is, the reproducing kernel of the form
$\mathcal Q_\rho(f)=\int|f'|^2\dd y+\kappa\varpi\int|f|^2\rho\dd y$ on the functions that are
constant to the left and to the right of the support of $\rho$.

\begin{lemma}[Green diagonal]\label{lem:green-diag}
With $h=\kappa\varpi b$,
$\kappa\varpi\,G_\rho(Y(p),Y(p))=S_{\theta,h}(p)$ for every $p\in(0,1)$ that is not an atom of $\theta$.
\end{lemma}

\begin{proof}
Let $p$ be a point that is not an atom of $\theta$ and $y_p=Y(p)$. As a reproducing kernel,
$G_\rho(y_p,y_p)=\sup_ff(y_p)^2/\mathcal Q_\rho(f)$. For $f=c+g$ with a constant $c$ and
$\int g\rho\dd y=0$, $\mathcal Q_\rho(f)=\kappa\varpi c^2+\mathcal Q_\rho(g)$, and optimizing in $c$
by Cauchy's inequality gives $\kappa\varpi G_\rho(y_p,y_p)=1+\kappa\varpi\sup_gg(y_p)^2/\mathcal Q_\rho(g)$.
With $P_\rho(y)=\int_{-\infty}^y\rho$, integration of $g(y_p)-g(Y(q))$ over $q\in(0,1)$ gives
$g(y_p)=\int_\R g'(y)(P_\rho(y)-\ind_{y>y_p})\dd y$. The map $P_\rho$ carries $\mathrm dy$ on the
convex hull of the support of $\rho$ to $\mathrm dY=b\,w^{-2}\dd\theta$, each gap of the support to an
atom of $\theta$, and $\rho\dd y$ to $\mathrm dq$. Let $\varphi=w^{-1}g'\circ Y$ off the atoms and, at an
atom, $w^{-1}$ times the mean slope of $g$ on the gap. Since $s-\ind_{s>p}=w(s)u_p(s)$ and
$\int_0^1u_q(s)u_q(t)\dd q=K(s,t)$,
\[
 g(y_p)=b\ip{u_p}{\varphi}_\theta,\qquad
 \int g^2\rho\dd y=b^2\ip{\varphi}{K_\theta\varphi}_\theta,\qquad
 \int g'^2\dd y\ge b\nrm\varphi_\theta^2,
\]
with equality in the last relation when $g$ is affine on the gaps, and every $\varphi\in L^2(\theta)$
arises from such a $g$. With $h=\kappa\varpi b$ it follows that
\[
 \kappa\varpi\sup_g\frac{g(y_p)^2}{\mathcal Q_\rho(g)}
 =h\sup_{\varphi\ne0}\frac{\ip{u_p}{\varphi}_\theta^2}{\ip{\varphi}{(I+hK_\theta)\varphi}_\theta}
 =h\ip{u_p}{(I+hK_\theta)^{-1}u_p}_\theta .\qedhere
\]
\end{proof}

\begin{lemma}[Energy]\label{lem:param}
With $h=\kappa\varpi b$,
\[
 E(m)=\mu_1^{3/2}\sqrt{\frac2h}\;\cE_h(\theta).
\]
\end{lemma}

\begin{proof}
\emph{The Green diagonal.} The functions $f_\pm=e^{\pm x}/\sqrt U$ solve
$f''=\kappa\varpi\rho f$ in $y$, by the identity for $u_0f$ above with $e^{\pm x}$ solving
$-u''+(1-\kappa m)u=-\kappa mu$; $f_+$ is constant at $y=-\infty$, $f_-$ at
$y=+\infty$, and $f_+f_-'-f_+'f_-=-2$. Hence $G_\rho(y,y)=1/(2U)$. Since $m=\varpi\rho/U^2$ and $\mathrm dx=U\dd y$,
\[
 E(m)=\varpi^{3/2}\int\rho^{3/2}U^{-2}\dd y=4\varpi^{3/2}\int_0^1\rho(Y(p))^{1/2}G_\rho(Y(p),Y(p))^2\dd p .
\]

\emph{Conclusion.} By \cref{lem:green-diag} and \eqref{eq:rho-r},
$\rho(Y(p))^{1/2}=w/\sqrt{b\theta'}$; with $\kappa=2/\mu_1$ and $h=\kappa\varpi b$, so that $\varpi b=h\mu_1/2$,
\[
 E(m)=\frac{4\varpi^{3/2}}{(\kappa\varpi)^2\sqrt b}\,\cE_h(\theta)=\mu_1^{3/2}\sqrt{\frac2h}\;\cE_h(\theta).\qedhere
\]
\end{proof}

By the spectral theorem for $K_\theta\ge0$, the function
$h\mapsto h\ip{u_p}{(I+hK_\theta)^{-1}u_p}$ is increasing and concave and
vanishes at zero. Hence $S_{\theta,h}\ge\min(1,4h)S_{\theta,1/4}$ pointwise, and
\begin{equation}\label{eq:alpha-compare}
 \min(1,4h)^2\,\cE(\theta)\ \le\ \cE_h(\theta).
\end{equation}

\subsection{The canonical string}\label{ss:canonical}

Let $\vartheta=\pi t$ and $p=\sin^2(\vartheta/2)=(1-\cos\vartheta)/2$ for
$t\in(0,1)$, and let
\[
 \sL=-\frac{\mathrm d^2}{\mathrm dt^2}-\frac{\pi^2}{4\sin^2(\pi t)}\quad\text{on }(0,1),\qquad
 \mathsf l(t)=\sqrt{\sin\vartheta}\,F(p),\qquad \mathsf r(t)=\sqrt{\sin\vartheta}\,F(1-p).
\]
The Legendre function $\sP_{-1/2}(\cos\vartheta)$ equals
$F(p)$~\cite[(14.3.1)]{DLMF}, and $\sqrt{\sin\vartheta}\,f(\cos\vartheta)$
solves $\psi''+(\nu^2+\frac1{4\sin^2\vartheta})\psi=0$ in $\vartheta$ whenever $f$
solves Legendre's equation of degree $\nu-\frac12$; at $\nu=0$ this gives
$\sL\mathsf l=\sL\mathsf r=0$. By~\cite[(15.8.10)]{DLMF} with $a=b=\frac12$, $m=0$ in the notation there, and the digamma values
$\psi_\Gamma(\frac12)-\psi_\Gamma(1)=-2\log2$,
\begin{equation}\label{eq:F-log}
 F(1-p)=\frac1\pi\log\frac{16}p+O(p|\log p|),\qquad p\downarrow0,
\end{equation}
with a convergent expansion that may be differentiated termwise. Hence $\mathsf l$
is the principal solution at $t=0$ and $\mathsf r$ at $t=1$ (the other solutions
contain $\sqrt t\log t$), and $\mathsf l'\mathsf r-\mathsf l\mathsf r'=2$. We call $\sL$ with these principal
conditions the canonical operator; its Green kernel is
$\sG(t,s)=\frac12\mathsf l(\min(t,s))\,\mathsf r(\max(t,s))$, and
\begin{equation}\label{eq:profile}
\begin{gathered}
 \phi_{\sin}(t):=2\sG(t,t)=\sin(\pi t)\,F(p)F(1-p),\\
 \int_0^1\phi_{\sin}(t)^2\dd t=\frac4\pi\int_0^1w(p)F(p)^2F(1-p)^2\dd p=\csin ,
\end{gathered}
\end{equation}
by $\mathrm dp=\frac\pi2\sin\vartheta\dd t$ and $\sin\vartheta=2w(p)$.
The functions
\begin{equation}\label{eq:legendre-modes}
 \Upsilon_j(t)=\sqrt{\pi\nu_j\sin\vartheta}\;\sP_j(\cos\vartheta),\qquad \nu_j=j+\tfrac12,\ j\ge0,
\end{equation}
are principal at both ends and satisfy $\sL\Upsilon_j=\pi^2\nu_j^2\Upsilon_j$; the
substitution $x=\cos\vartheta$ turns their orthonormality and completeness
in $L^2(0,1)$ into those of the Legendre polynomials in $L^2(-1,1)$. Hence
$2\sL^{-1}$ is trace class with eigenvalues
$2/(\pi^2\nu_{k-1}^2)=\Lambda_k$, $\sG(t,s)=\frac12\sum_k\Lambda_k\Upsilon_{k-1}(t)\Upsilon_{k-1}(s)$,
and $\int_0^1\phi_{\sin}\dd t=\tr(2\sL^{-1})=\sum_k\Lambda_k=1$, so $\phi_{\sin}$ is a probability
density on $(0,1)$.

The density $m_*$ of the next lemma has support $\R$; its ground-state data follow
from the definitions of \cref{sec:continuum}, with $u_-e^{-x}\to1$ as $x\to-\infty$ and $u_+e^x\to1$ as $x\to\infty$.

\begin{lemma}[Canonical string]\label{lem:canonical}
Let $x(t)=\frac12\log(\mathsf l(t)/\mathsf r(t))$ and $m_*(x(t))=\phi_{\sin}(t)^2$. Then $x$ maps
$(0,1)$ onto $\R$ with $\mathrm dx/\mathrm dt=1/\phi_{\sin}$,
\[
 2\sG(t,s)=\sqrt{\phi_{\sin}(t)\phi_{\sin}(s)}\,e^{-|x(t)-x(s)|},
\]
and $f\mapsto f/\sqrt{\phi_{\sin}}$ is a unitary map $L^2(0,1)\to L^2(m_*\dd x)$
carrying $2\sL^{-1}$ to $\cK_{m_*}$; in particular $\mu_k(m_*)=\Lambda_k$ and
$E(m_*)=\csin$. The ground-state data of $m_*$ are
\begin{gather*}
 \kappa=\frac{\pi^2}4,\quad U=\frac{\sin\vartheta}{\phi_{\sin}},\quad
 y=\frac1\pi\log\tan\frac\vartheta2,\quad \varpi=\frac2\pi,\\
 \rho\dd y=\mathrm dp,\quad b=\frac1{2\pi},\quad \theta=\mathrm dp,\quad h=\frac14 .
\end{gather*}
\end{lemma}

\begin{proof}
The Wronskian gives $x'=\frac12(\mathsf l'/\mathsf l-\mathsf r'/\mathsf r)=1/(\mathsf l\mathsf r)=1/\phi_{\sin}$, and $\mathsf l/\mathsf r$
increases from $0$ to $\infty$. For $t\le s$,
$\mathsf l(t)\mathsf r(s)=\sqrt{\phi_{\sin}(t)\phi_{\sin}(s)}\sqrt{\mathsf l(t)\mathsf r(s)/(\mathsf r(t)\mathsf l(s))}$, which is the
formula for $\sG$. Since $m_*\dd x=\phi_{\sin}\dd t$, the map is unitary and
intertwines the kernels. The ground state of $\sL$ is $\Upsilon_0\propto\sqrt{\sin\vartheta}$,
so the ground state of $\cK_{m_*}$ in the $x$-picture is proportional to
$\sqrt{\sin\vartheta/\phi_{\sin}}$; its ratio to $e^{x}=\sqrt{\mathsf l/\mathsf r}$ is
$\sqrt{\sin\vartheta}/\mathsf l\to1$ as $t\to0$, and its ratio to $e^{-x}$ is
$\sqrt{\sin\vartheta}/\mathsf r\to1$ as $t\to1$. Hence $u_-=u_+=\sqrt{\sin\vartheta/\phi_{\sin}}$
and $U=\sin\vartheta/\phi_{\sin}$. Then $\mathrm dy=\mathrm dt/\sin\vartheta$,
$\varpi=\int\phi_{\sin}^2U\dd t/\phi_{\sin}=\int_0^1\sin\vartheta\dd t=2/\pi$, and
$\rho\dd y=mU\dd x/\varpi=\frac\pi2\sin\vartheta\dd t=\mathrm dp$. The
quantile is $Y(p)=\frac1{2\pi}\log\frac p{1-p}$, so $w^2\dd Y=\mathrm dp/(2\pi)$,
$b=\int w^2\dd Y=1/(2\pi)$ and $\theta=\mathrm dp$. Finally
$\kappa=2/\Lambda_1=\pi^2/4$ and $h=\kappa\varpi b=\frac14$.
\end{proof}
The formula for $\sG$ in \cref{lem:canonical} is the representation of a Green function through its diagonal~\cite[Proposition~4.1(a), (4.9), p.~175]{DH87}, and $2x$ is the variable $y$ introduced after it~\cite[p.~176]{DH87}; \eqref{eq:gram} is its discrete form.

The operator of the canonical measure is $T_{\mathrm dp}$. Its
eigenvalues are $\lambda_j=1/(j(j+1))$, $j\ge1$, in agreement with \cref{lem:string-measure} for
$\hat\lambda_k=1/(4k(k-1))$: the eigenvalue problem for $a=wv$ reads $-a''=a/(\lambda w^2)$,
$a(0)=a(1)=0$, and differentiating Legendre's equation shows that the
normalized eigenfunctions in $L^2(\mathrm dp)$ are
\begin{equation}\label{eq:modes}
 v_j(p)=\sqrt{\frac{2j+1}{j(j+1)}}\,\sqrt{1-z^2}\,\sP_j'(z),\qquad z=1-2p,
\end{equation}
by $\int_{-1}^1(1-z^2)\sP_j'(z)^2\dd z=2j(j+1)/(2j+1)$ and completeness of
the polynomials in $L^2((1-z^2)\dd z)$. The unit eigenvectors $\Psi_j$ of
$T_{\mathrm dp}$ satisfy $\ip{\Psi_j}{k_s}=\sigma_jv_j(s)$ with
$\sigma_j=\sqrt{\lambda_j}$. In particular $v_1^2=6w^2$ and
$v_2^2=30w^2(1-4w^2)$. On the canonical measure the functional
\eqref{eq:functional} is explicit. Let $\mathcal Q(f)=\int_0^1(w^2f'^2+\frac14f^2)\dd p$ for locally absolutely
continuous $f$ on $(0,1)$, and let $\dom\mathcal Q$ be the set where it is finite; by
Cauchy's inequality $|f(p)|^2\le C_f(1+|\log(p(1-p))|)$ on $\dom\mathcal Q$. For $f\in\dom\mathcal Q$ and
$\varphi=wf'$, an integration by parts and $\int_0^1u_q(s)u_q(t)\dd q=K(s,t)$ give
$\ip{u_p}{\varphi}=f(p)-\int_0^1f$ and $\ip{\varphi}{K_{\mathrm dp}\varphi}=\int_0^1f^2-\bigl(\int_0^1f\bigr)^2$,
and every $\varphi\in L^2(\mathrm dp)$ is of this form. Since
$\sup_{\varphi\ne0}\ip{u}{\varphi}^2/\ip{\varphi}{A\varphi}=\ip{u}{A^{-1}u}$ for $A\ge I$,
splitting off the constants as in the proof of \cref{lem:green-diag} gives
$S_{\mathrm dp}(p)=\frac14\sup_{f\in\dom\mathcal Q}f(p)^2/\mathcal Q(f)$, a quarter of the diagonal of
the reproducing kernel of $\mathcal Q$. The solutions of $(w^2f')'=\frac14f$ equal to one at
$p=0$ and at $p=1$ are $F(p)$ and $F(1-p)$, the first in $\dom\mathcal Q$ near $0$, the second near
$1$, and $w^2(F'(p)F(1-p)+F(p)F'(1-p))=1/\pi$ by \eqref{eq:F-log}. Integration by parts, with
boundary terms that vanish because $w^2F'(p)=O(p)$, shows that $\pi F(\min(p,q))F(1-\max(p,q))$
is this kernel, so
\begin{equation}\label{eq:S-star}
\begin{gathered}
 S_*(p):=S_{\mathrm dp}(p)=\frac\pi4F(p)F(1-p),\\
 \cE_*:=\cE(\mathrm dp)=\frac{\pi^2}{16}\int_0^1w(p)F(p)^2F(1-p)^2\dd p=\frac{\pi^3}{64}\csin .
\end{gathered}
\end{equation}
The modes give the same function as a series: an integration by parts with \eqref{eq:modes} and
$\int_{-1}^1\sP_j=0$ gives $\ip{u_p}{v_j}_{L^2(\mathrm dp)}=-\sqrt{(2j+1)/(j(j+1))}\,\sP_j(1-2p)$, and
\eqref{eq:functional} with $\lambda_j=1/(j(j+1))$ gives $S_*(p)=\sum_{j\ge0}\sP_j(1-2p)^2/(2j+1)$, half the
diagonal of the resolvent at $-\frac14$ of the Legendre operator $-\frac{\mathrm d}{\mathrm dz}(1-z^2)\frac{\mathrm d}{\mathrm dz}$.

\section{Linearization in the Hellinger distance}\label{sec:stability}

From now on $h=\frac14$ unless indicated otherwise. The \emph{Hellinger
measure} $H_\theta$ of a probability measure $\theta$ on $(0,1)$ against the
Lebesgue measure is the squared difference of the square roots of the two
densities with respect to a common dominating measure: with $\mathfrak m=\theta+\mathrm dp$,
$\varrho=(\mathrm d\theta/\mathrm d\mathfrak m)^{1/2}$ and $\varrho_0=(\mathrm dp/\mathrm d\mathfrak m)^{1/2}$,
\[
 \mathrm dH_\theta=(\varrho-\varrho_0)^2\dd\mathfrak m=(\sqrt{\theta'}-1)^2\dd p+\mathrm d\theta_{\rm s},
 \qquad H_\theta((0,1))=2-2\int_0^1\sqrt{\theta'}\dd p\le2,
\]
where $\theta_{\rm s}$ is the singular part of $\theta$. Let
$t_p=(I+\frac14K_{\mathrm dp})^{-1}u_p$; since $t_p=u_p-f$ with $f$ in $\cH$, whose
elements are bounded continuous functions, we use this representative of $t_p$
for $s\ne p$; the value at $s=p$ enters $\int t_p^2\dd\theta$ through an atom of $\theta$ at $p$, and the
atoms form a $\mathrm dp$-null set.
Put $F_1=F(p)$, $F_2=F(1-p)$, $Z_1=wS_*=\frac\pi4wF_1F_2$, and
\begin{equation}\label{eq:ZCN}
\begin{gathered}
 Z=wS_*^2,\qquad B(s)=\int_0^1w(p)S_*(p)\,t_p(s)^2\dd p,\\
 \cN=\frac Z2-\frac B2,\qquad c_\theta=\bigl(\sqrt{\lambda_1^\theta}+\sigma_1\bigr)^2 .
\end{gathered}
\end{equation}
For the canonical measure $c_{\mathrm dp}=2$. We call $\cN$ the normal: by \eqref{eq:linear},
$-\int\cN\dd(\theta-\mathrm dp)$ is the linear part of $\cE(\theta)-\cE_*$.

\begin{proposition}[Linearization]\label{prop:linear}
For every probability measure $\theta$ on $(0,1)$,
\begin{equation}\label{eq:linear}
 \cE(\theta)-\cE_*\ \ge\ -\int_0^1\cN\dd(\theta-\mathrm dp)
 +\int_0^1\Bigl(\frac Z2-\frac{c_\theta}8\,B\Bigr)\dd H_\theta .
\end{equation}
\end{proposition}

\begin{proof}
For $f\in\cH$ write $f(s)=\ip f{k_s}$. Minimizing
$\int(u_p-f)^2\dd\theta+h^{-1}\nrm f^2$ over $f\in\cH$ with the
evaluation map $V_\theta\colon\cH\to L^2(\theta)$, $V_\theta V_\theta^*=K_\theta$,
gives the value $\ip{u_p}{(I+hK_\theta)^{-1}u_p}_\theta$, so
\[
 \frac{S_\theta(p)-1}h=\min_{f\in\cH}\Bigl\{\int(u_p-f)^2\dd\theta+\frac{\nrm f^2}h\Bigr\}.
\]
Let $f_*$ be the minimizer for $\theta=\mathrm dp$; then $u_p-f_*=t_p$ and
$\int t_pg\dd p=h^{-1}\ip{f_*}g$ for $g\in\cH$. Expanding the quadratic
functional at $f_*+g$ and minimizing in $g$ gives
\[
 S_\theta(p)-S_*(p)=h\int t_p^2\dd(\theta-\mathrm dp)
 -h^2\bigl\langle\phi_p,(I+hT_\theta)^{-1}\phi_p\bigr\rangle,
 \qquad \phi_p=\int k_st_p(s)\dd(\theta-\mathrm dp)(s).
\]
Write $\mathrm d\theta-\mathrm dp=(\varrho-\varrho_0)(\varrho+\varrho_0)\dd\mathfrak m$.
The maps $f\mapsto\varrho f$ and $f\mapsto\varrho_0f$ from $\cH$ to
$L^2(\mathfrak m)$ have norms $\sqrt{\lambda_1^\theta}$ and $\sigma_1$, so
$\nrm{\phi_p}^2\le c_\theta\int t_p^2\dd H_\theta$, and
$S_\theta-S_*\ge h\int t_p^2\dd(\theta-\mathrm dp)-h^2c_\theta\int t_p^2\dd H_\theta$.
Where $\theta'>0$, $S_\theta^2/\sqrt{\theta'}\ge2S_*S_\theta-S_*^2\sqrt{\theta'}$. Hence $\cE(\theta)-\cE_*\ge\int_0^1Z(1-\sqrt{\theta'})\dd p+2\int_0^1wS_*(S_\theta-S_*)\dd p$.
Since $1-\sqrt{\theta'}=-\frac12(\theta'-1)+\frac12(\sqrt{\theta'}-1)^2$, the first integral is
$-\frac12\int Z\dd(\theta-\mathrm dp)+\frac12\int Z\dd H_\theta$ (the singular
parts cancel). By Fubini's theorem the second integral is at least
$2h\int B\dd(\theta-\mathrm dp)-2h^2c_\theta\int B\dd H_\theta$.
With $h=\frac14$ this is \eqref{eq:linear}, the integrals converging by \cref{lem:spatial}.
\end{proof}

\begin{lemma}[Spatial sign]\label{lem:spatial}
$0\le B\le wS_*\le Z$ on $(0,1)$, and $Z\ge\Gamma(\frac14)^8(256\pi^4)^{-1}w\ge\frac76w$.
\end{lemma}

\begin{proof}
Let $G(s,p)$ be the Green kernel of $-\partial^2+h/w^2$ on
$(0,1)$ with Dirichlet conditions; the potential $h/w^2$ has the
indicial exponents $0$ and $1$ at both ends, and the Dirichlet condition
selects the second. The function $\psi_p=wu_p$ has
$-\psi_p''=\delta_p'$, and $wt_p=\psi_p-hw\int K(\cdot,s)t_p(s)\dd s$
vanishes at $0$ and $1$ and satisfies
$-(wt_p)''+ht_p/w=\delta_p'$. The solution of this Dirichlet problem is
unique, so $t_p(s)=-\partial_pG(s,p)/w(s)$ for $s\ne p$.

Both $F_i$ solve $(w^2F_i')'=\frac14F_i$,
that is, $F_i''=F_i/(4w^2)-2w'F_i'/w$, and $w''=-1/(4w^3)$. In
$(wF_1F_2)''$ the terms with $w'(F_1F_2)'$ cancel, and
\[
 Z_1''=\frac\pi4\Bigl[F_1F_2\Bigl(\frac1{2w}-\frac1{4w^3}\Bigr)+2wF_1'F_2'\Bigr],\qquad
 \tfrac12Z_1''-\frac{hZ_1}{w^2}=-\frac{Z_1}{8w^4}-\frac\pi4\,wF'(p)F'(1-p)<0 ,
\]
since $F_2'=-F'(1-p)$ and $F'>0$.
Fix $s$ and let $G_s=G(s,\cdot)$, so $-G_s''+hG_s/w^2=\delta_s$ and
$G_s'$ jumps by $-1$ at $s$. Then $w(s)^2B(s)=\int Z_1G_s'^2\dd p$, and
integration by parts gives
\[
 \int_0^1Z_1G_s'^2\dd p=Z_1(s)G_s(s)+\int_0^1\Bigl(\tfrac12Z_1''-\frac{hZ_1}{w^2}\Bigr)G_s^2\dd p\le Z_1(s)G_s(s)\le Z_1(s)w(s)^2 ;
\]
the boundary terms vanish because $G_s=O(p)$, $G_s'=O(1)$ and
$Z_1=O(\sqrt p\,|\log p|)$ at $p=0$, and symmetrically at $1$, and
$G_s(s)\le w(s)^2K(s,s)=w(s)^2$ by the maximum principle. Hence $B\le Z_1$, and
$Z_1\le Z$ because $S_*\ge1$ by \eqref{eq:functional}.

For the last claim, $F(p)=\frac2\pi\int_0^{\pi/2}(1-p\sin^2\phi)^{-1/2}\dd\phi$.
Each integrand is log-convex in $p$, and by H\"older's inequality so is
$F$. Hence $F(p)F(1-p)\ge F(\frac12)^2=\pi/\Gamma(\frac34)^4$ by~\cite[(15.4.28)]{DLMF},
and $S_*^2\ge\pi^4/(16\Gamma(\frac34)^8)=\Gamma(\frac14)^8/(256\pi^4)$
by $\Gamma(\frac14)\Gamma(\frac34)=\pi\sqrt2$. Since
$F(\frac12)\ge\sum_{k\le4}\binom{2k}k^22^{-5k}=\frac{308553}{262144}$ and $\pi^2>\frac{49}5$, this is at
least $\frac{49}{80}F(\frac12)^4>\frac76$.
\end{proof}

\section{The normal and the two lowest modes}\label{sec:normal}

\Cref{sec:signs} proves, from the definitions below, the continuity of
$f$ (\cref{lem:representation}), the bound $|\xi_j|\le C(1+\log\nu_j)^2/\nu_j$
(\cref{ss:limits}), and the signs \eqref{eq:slopes} (\cref{thm:signs}).

\subsection{The profile coefficients}

The
canonical profile is symmetric, $\phi_{\sin}(t)=\phi_{\sin}(1-t)$, so
$\Phi(\sin^2\vartheta)=\phi_{\sin}(t)^2/\sin\vartheta$ defines a function of the Abel
variable $\varsigma=\sin^2\vartheta\in(0,1]$. Put
\begin{gather*}
 \cA u(\varsigma)=\frac1\pi\int_0^\varsigma\frac{u(s)\dd s}{\sqrt{s(\varsigma-s)}},\qquad
 f(\varsigma)=\sqrt\varsigma\,\frac{\mathrm d}{\mathrm d\varsigma}\int_0^\varsigma\frac{\Phi(s)\dd s}{\sqrt{\varsigma-s}},\\
 \xi_j=\pi\nu_j^2\int_0^1f(\varsigma)\sP_j(1-2\varsigma)\dd\varsigma .
\end{gather*}

\begin{lemma}[Profile coefficients]\label{lem:profile}
The function $f$ is continuous on $[0,1]$, $\cA f=\Phi$, $\sum_j|\xi_j|/\nu_j<\infty$, and
\begin{equation}\label{eq:profile-expansion}
 \phi_{\sin}(t)^2=\sum_{j\ge0}\xi_j\Lambda_{j+1}\Upsilon_j(t)^2
 =\sin\vartheta\sum_{j\ge0}\frac{2\xi_j}{\pi\nu_j}\sP_j(\cos\vartheta)^2 ,
\end{equation}
with uniform convergence.
\end{lemma}

\begin{proof}
In the product formula~\cite[(18.17.6)]{DLMF} with both angles equal to $\vartheta$,
$\cos^2\vartheta+\sin^2\vartheta\cos\phi=1-2\varsigma\sin^2(\phi/2)$; the arcsine law of
$\sin^2(\phi/2)$ gives $\cA[\sP_j(1-2\,\cdot)](\sin^2\vartheta)=\sP_j(\cos\vartheta)^2$. The
identity $\cA f=\Phi$ follows by Fubini's theorem from
$\int_s^\varsigma((\tau-s)(\varsigma-\tau))^{-1/2}\dd\tau=\pi$ and the injectivity on $L^1(0,1)$ of $g\mapsto\int_0^\varsigma g(\tau)(\varsigma-\tau)^{-1/2}\dd\tau$, which applied twice gives $\pi\int_0^\varsigma g$. By the continuity of $f$ and the bound on $|\xi_j|$ from \cref{sec:signs}, the Legendre series of $f$ with coefficients $2\xi_j/(\pi\nu_j)$
converges uniformly to $f$, by completeness of the polynomials. Applying
$\cA$ termwise gives \eqref{eq:profile-expansion}.
\end{proof}

\subsection{The normal on the measure side}

Put
\begin{equation}\label{eq:omega}
 \omega_j=-\frac{3\pi}{64}\varkappa_j\xi_j,\qquad\varkappa_j=\Bigl(1+\frac{\lambda_j}4\Bigr)^{-2}=\Bigl(1-\frac1{4\nu_j^2}\Bigr)^2,
\end{equation}
and $\Delta_j=\omega_j-\omega_{j+1}$ ($j\ge1$). Since $\xi_j\to0$, $\omega_j\to0$. Since $T_{\mathrm dp}$ has trivial
kernel, the $\Psi_j$ form a basis of $\cH$ and $\sum_j\lambda_jv_j(s)^2=\nrm{k_s}^2=1$.

\begin{lemma}[Normal]\label{lem:normal}
For $0<s<1$,
\[
 \cN(s)=\sum_{j\ge1}\omega_j\lambda_jv_j(s)^2 ,
\]
and the series converges absolutely and uniformly on $(0,1)$.
\end{lemma}

\begin{proof}
Write $L_j(p)=\sP_j(1-2p)$, and let primes denote derivatives in $p$. Then
$F_i\ge1$, the Wronskian of \cref{ss:canonical} reads $w^2(F_1'F_2-F_1F_2')=1/\pi$, and,
for functions $x$ on $(0,1)$,
\[
 Mx(s)=F_1'(s)^2\int_s^1xF_2^2\dd p+F_2'(s)^2\int_0^sxF_1^2\dd p .
\]

\emph{The kernel.} The functions $w^2F_1'$ and $w^2F_2'$ solve
$y''=y/(4w^2)$, vanish at $0$ and at $1$, respectively, and have the Wronskian
$\frac14w^2(F_1'F_2-F_1F_2')=\frac1{4\pi}$. Hence the Green kernel in the
proof of \cref{lem:spatial} is
$G(s,p)=-4\pi w(s)^2w(p)^2F_1'(\min(s,p))\,F_2'(\max(s,p))$, and
$t_p(s)=-\partial_pG(s,p)/w(s)$ equals $\pi w(s)F_1'(s)F_2(p)$ for
$s<p$ and $\pi w(s)F_2'(s)F_1(p)$ for $s>p$. Therefore $B=\pi^2w^2\,MZ_1$ and $Z=\frac{\pi^2}{16}w(F_1F_2)^2$.

\emph{One mode.} Fix $j\ge0$. Legendre's equation reads
$(w^2L_j')'=(\frac14-\nu_j^2)L_j$. Put
$W_i=F_iL_j'-F_i'L_j$ and
\[
 g_j=\frac{\nu_j^2L_j^2}{F_1F_2}-\frac{w^2W_1W_2}{(F_1F_2)^2}.
\]
Since $(w^2W_i)'=-\nu_j^2F_iL_j$ and
$(L_j/F_i)'=W_i/F_i^2$,
\begin{gather*}
 \Bigl(\frac{w^2L_jW_1}{F_2}\Bigr)'=-g_jF_1^2,\qquad
 \Bigl(\frac{w^2L_jW_2}{F_1}\Bigr)'=-g_jF_2^2,\\
 (w^4W_1W_2)'=-\nu_j^2w^2L_j(F_1W_2+F_2W_1)
 =-\nu_j^2w^2(F_1F_2)^2\Bigl(\frac{L_j^2}{F_1F_2}\Bigr)'.
\end{gather*}
By \eqref{eq:F-log}, $W_1=O(1)$ and $W_2=O(1/p)$ as $p\to0$, symmetrically
as $p\to1$; so the first and third functions on the left vanish at $0$, the
second and third at $1$. Integrating the first two identities over $(0,s)$ and $(s,1)$ gives
$Mg_j=w^2L_j(F_1'^2F_2W_2-F_2'^2F_1W_1)/(F_1F_2)$. Expanding $W_1,W_2$,
\[
 F_1'^2F_2W_2-F_2'^2F_1W_1=(F_1'F_2-F_1F_2')\bigl(L_j'(F_1F_2)'-L_jF_1'F_2'\bigr),
\]
and with the Wronskian $w^2(F_1'F_2-F_1F_2')=1/\pi$ we obtain
\begin{equation}\label{eq:mode-identity}
 \pi\,Mg_j=L_j'^2-\frac{W_1W_2}{F_1F_2},
\end{equation}
the Hellmann--Feynman formula for the canonical string, written in the variable $p$.

\emph{Summation.} With $\sin\vartheta=2w$ and $\cos\vartheta=1-2p$,
\eqref{eq:profile-expansion} reads
\begin{equation}\label{eq:profile-p}
 \sum_{j\ge0}\frac{\xi_j}{\nu_j}\,L_j^2=\pi w(F_1F_2)^2 ,
\end{equation}
with absolute and uniform convergence, since $|L_j|\le1$ and
$\sum_j|\xi_j|/\nu_j<\infty$. By \eqref{eq:F-log},
$(w^2F_1^2F_2^2)'/(F_1F_2)$ is integrable on $(0,1)$, and integrating the
third identity by parts from $0$ gives
$w^4W_1W_2=-\nu_j^2\bigl(w^2F_1F_2L_j^2-\int_0^p(w^2F_1^2F_2^2)'L_j^2(F_1F_2)^{-1}\dd q\bigr)$.
Multiplying by $\xi_j/\nu_j^3$ and summing with \eqref{eq:profile-p},
\[
 \sum_{j\ge0}\frac{\xi_j}{\nu_j^3}\,w^4W_1W_2
 =-\pi\Bigl(w^3(F_1F_2)^3-\int_0^p(w^2F_1^2F_2^2)'\,wF_1F_2\dd q\Bigr)
 =-\frac\pi3\,(wF_1F_2)^3 ,
\]
and therefore
$\sum_j\nu_j^{-3}\xi_jg_j=\pi wF_1F_2+\frac\pi3wF_1F_2=\frac{16}3Z_1$.
This convergence is uniform on $(0,1)$. By the formula for $Z_1''$ in the
proof of \cref{lem:spatial},
$\frac12Z_1''=-(1-2w^2)Z_1/(8w^4)-\frac\pi4wF'(p)F'(1-p)<0$, so the
symmetric function $Z_1$ is concave and $w^2F_1^2F_2^2=16Z_1^2/\pi^2$
increases on $(0,\frac12]$. There both terms in the bracket of the representation of
$w^4W_1W_2$ lie in $[0,w^2(F_1F_2)^2]$, because $L_j^2\le1$ and $F_1F_2\ge1$; hence
$|w^4W_1W_2|\le\nu_j^2w^2(F_1F_2)^2$ and $|g_j|\le2\nu_j^2$, and by symmetry the same holds on
$[\frac12,1)$. The tail of each series beyond $j=k$ is therefore at most $2\sum_{j>k}|\xi_j|/\nu_j$. Since $F_1^2$ and $F_2^2$ are integrable, $M$ may be
applied termwise, and \eqref{eq:mode-identity} with $L_0'=0$ gives
\[
 \sum_{j\ge1}\frac{\xi_j}{\nu_j^3}\,L_j'^2
 =\frac{16\pi}3\,MZ_1-\frac\pi3\,\frac{(F_1F_2)^2}w
 =\frac{16}{3\pi w^2}\,(B-Z)=-\frac{32}{3\pi w^2}\,\cN .
\]
By \eqref{eq:modes},
$\lambda_jv_j^2=2\nu_jw^2L_j'^2/(\nu_j^2-\frac14)^2$, so
$\varkappa_j\lambda_jv_j^2=2w^2L_j'^2/\nu_j^3$, and by \eqref{eq:omega} the
last display reads $\cN=\sum_{j\ge1}\omega_j\lambda_jv_j^2$.
The convergence is absolute and uniform, because $\omega_j\to0$,
$\lambda_jv_j^2\ge0$ and $\sum_j\lambda_jv_j^2=1$.
\end{proof}

\subsection{Stability}

By \cref{thm:signs},
\begin{equation}\label{eq:slopes}
 0<\omega_2-\omega_1\le\frac{19}{500},\qquad 0<\omega_3-\omega_2\le\frac1{250},\qquad
 \omega_{j+1}<\omega_j\quad(j\ge3),
\end{equation}
in particular $\omega_j>0$ for $j\ge3$.

\begin{lemma}[Gap inequality]\label{lem:gap}
Let $\theta$ be a probability measure on $(0,1)$,
$\epsilon_\sigma=\max_{i\le3}|\sqrt{\lambda_i^\theta}-\sigma_i|$ and
$e_i=\lambda_i-\ip{\Psi_i}{T_\theta \Psi_i}$. For $i=1,2$,
\[
 e_i\le c_i\int v_i^2\dd H_\theta+2\sigma_i\epsilon_\sigma,\qquad
 c_i=\frac{\sigma_i(\lambda_1+\lambda_i)}{\sigma_i-\sigma_{i+1}}-\lambda_i,\qquad
 c_1=1+\tfrac{\sqrt3}2,\quad c_2=\tfrac{7+4\sqrt2}6 .
\]
\end{lemma}

\begin{proof}
With $\varrho,\varrho_0$ as above let $V_\theta g=\varrho g$ and
$V_0g=\varrho_0g$ map $\cH$ to $L^2(\mathfrak m)$, and let $Q$ be the
self-adjoint operator on $\cH\oplus L^2(\mathfrak m)$ with off-diagonal blocks
$V_\theta^*$, $V_\theta$. Its spectrum consists of $0$ and
$\pm\sqrt{\lambda_j^\theta}$. Since $V_0\Psi_i=\sigma_iv_i\varrho_0$ and
$V_0^*(v_i\varrho_0)=\sigma_i\Psi_i$, the vector $z=(\Psi_i,v_i\varrho_0)/\sqrt2$
satisfies $\ip z{(\sigma_i-Q)z}=\sigma_i(1-\int v_i^2\sqrt{\theta'}\dd p)$
and
\[
 \nrm{(\sigma_i-Q)z}^2
 =\tfrac12\bigl\|V_0^*\bigl((\varrho_0-\varrho)v_i\bigr)\bigr\|^2+\tfrac12\lambda_i\!\int v_i^2\dd H_\theta
 \le\tfrac12(\lambda_1+\lambda_i)\int v_i^2\dd H_\theta .
\]
On the spectrum of $Q$, $\sigma_i-t\le(\sigma_i-t)^2/s_i+\epsilon_\sigma$
with $s_i=\sigma_i-\sigma_{i+1}$: this holds if $t\ge\sigma_i$ or
$t\le\sigma_{i+1}$; a point $t=\sqrt{\lambda_j^\theta}$ of
$(\sigma_{i+1},\sigma_i)$ has $\sigma_i-t\le\epsilon_\sigma$ if $j\le i$ and
$t-\sigma_{i+1}\le\epsilon_\sigma$ if $j>i$, and in the second case
$(\sigma_i-t)^2/s_i\ge(\sigma_i-t)-\epsilon_\sigma$. The spectral theorem
gives $\sigma_i(1-\int v_i^2\sqrt{\theta'})\le(\lambda_1+\lambda_i)\int v_i^2\dd H_\theta/(2s_i)+\epsilon_\sigma$.
Finally,
$e_i=2\lambda_i(1-\int v_i^2\sqrt{\theta'}\dd p)-\lambda_i\int v_i^2\dd H_\theta$,
which follows from $\ip{\Psi_i}{T_\theta \Psi_i}=\lambda_i\int v_i^2\dd\theta$ and
$\int v_i^2\dd p=1$. The values of $c_i$ follow from $\sigma_1^2=\frac12$,
$\sigma_2^2=\frac16$, $\sigma_3^2=\frac1{12}$.
\end{proof}

\begin{theorem}[Stability]\label{thm:stability}
Let $\theta$ be a probability measure on $(0,1)$, let
$\delta_j=\sum_{i\le j}(\lambda_i^\theta-\lambda_i)$, let $\epsilon_\sigma$ be as in
\cref{lem:gap}, and let $c_\theta$ and $Z$ be as in \eqref{eq:ZCN}. Then, with
$c_H=\frac1{20}$ and $c_\sigma=\frac{21}{500}\sigma_1+\frac1{250}\sigma_2$,
\[
 \cE(\theta)-\cE_*\ \ge\ c_H\int_0^1w\dd H_\theta-\mathfrak D(\theta),\qquad
 \mathfrak D(\theta)=\sum_{j\ge3}\Delta_j\delta_j^++2c_\sigma\epsilon_\sigma+\frac{(c_\theta-2)^+}4\sup_{(0,1)}Z .
\]
\end{theorem}

\begin{proof}
Since $\ip{\Psi_j}{T_\theta \Psi_j}=\lambda_j\int v_j^2\dd\theta$, \cref{lem:normal} gives
$-\int\cN\dd(\theta-\mathrm dp)=\sum_j\omega_je_j$, the series converging
absolutely. Abel summation with $E_j=\sum_{i\le j}e_i$,
$|E_j|\le1$, gives $\sum_j\omega_je_j=\sum_j\Delta_jE_j$. Ky
Fan's principle, $\sum_{i\le j}\ip{\Psi_i}{T_\theta \Psi_i}=\tr(PT_\theta P)\le\sum_{i\le j}\lambda_i^\theta$
for the projection $P$ onto $\mathrm{span}\{\Psi_1,\dots,\Psi_j\}$~\cite[Problem~I.6.15, p.~24]{Bha97}, which extends to the compact operator $T_\theta$ by the minimax principle, gives $E_j\ge-\delta_j^+$, and $\Delta_j>0$ for $j\ge3$ by
\eqref{eq:slopes}. The terms $j=1,2$ equal
$-(\omega_3-\omega_1)e_1-(\omega_3-\omega_2)e_2$ with
$0<\omega_3-\omega_1\le\frac{21}{500}$ and $0<\omega_3-\omega_2\le\frac1{250}$. By \cref{lem:gap},
$v_1^2=6w^2$, $v_2^2=30w^2(1-4w^2)$, $c_1<\frac{15}8$ and $c_2<\frac{19}9$, they are at least
$-2c_\sigma\epsilon_\sigma$ minus the integral against $H_\theta$ of
\[
 \frac{21}{500}\cdot\frac{15}8\cdot6w^2+\frac1{250}\cdot\frac{19}9\cdot30w^2(1-4w^2)
 \le w^2\Bigl(\frac8{11}-w^2\Bigr)\le\frac6{25}\,w,
\]
since $\max_{0\le z\le1/4}(\frac8{11}-z)\sqrt z<\frac6{25}$. By
\cref{prop:linear} and $B\le Z$, the second-order term is at least
$\int(\frac Z2-\frac{c_\theta}8Z)\dd H_\theta\ge\int(\frac14Z-\frac18(c_\theta-2)^+Z)\dd H_\theta\ge\frac7{24}\int w\dd H_\theta-\frac14(c_\theta-2)^+\sup Z$,
by \cref{lem:spatial} and $H_\theta((0,1))\le2$. Since $\frac7{24}-\frac6{25}>\frac1{20}$, the
theorem follows.
\end{proof}

\section{Signs of the spectral coefficients}\label{sec:signs}

\begin{theorem}\label{thm:signs}
The coefficients $\omega_j$ of \eqref{eq:omega} satisfy \eqref{eq:slopes},
$\omega_j\to0$, and $|\xi_j|\le C(1+\log\nu_j)^2/\nu_j$.
\end{theorem}

The mode index of \cref{sec:normal} is written $n$ in this section. The functions $\Theta_2,\Theta_3,\Theta_4$ are Jacobi's theta
functions of zero argument as functions of the nome $q$~\cite[Section~20.1,
(20.2.2)--(20.2.4)]{DLMF}.
Primes on functions of $u$ denote $\mathrm d/\mathrm du$. The main objects of the section are
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
$W_n=\sinh u\,Q_n(\cosh u)^2$, $D_n=W_n-W_{n+1}$ & weights (\cref{lem:representation,lem:legendre})\\
$R$, $\Xi_0=-V R$, $\Xi_1=\Xi_0+2R'$, $\Xi=\Xi_0+2R'_+$ & kernels; one sign change (\cref{prop:kernel})\\
$q=e^{-\ell}$, $\rho=e^{-\pi s}$, $s=\pi/\ell$ & nomes (\cref{ss:kernel})\\
$T_n=\int_0^\infty\Xi\,D_n\dd u$ & $\ge-\frac12(\tilde\xi_{n+1}-\tilde\xi_n)$ (\cref{ss:karlin})\\
\bottomrule
\end{tabular}
\end{center}
On the imaginary axis of the angle, $\xi_n$ and
$\tilde\xi_{n+1}-\tilde\xi_n$ are integrals of explicit kernels against $W_n$ and $D_n$
(\cref{lem:representation}); $\Xi$ changes sign once (\cref{prop:kernel}) and
the ratios $D_{n+1}/D_n$ decrease (\cref{lem:legendre}), so $T_{n+1}\le x_nT_n$
with $x_n>0$ (\cref{ss:karlin}); the four integrals $\pi\xi_1,\dots,\pi\xi_4$ give $T_3<0$ and the first two
increments, which are positive: $\omega_1<\omega_2<\omega_3$ (\cref{ss:periods}). \Cref{fig:sign} shows $\Xi$ and the
ratios.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{sign_figure.pdf}
\caption{(a) The kernel $\Xi$ of \cref{prop:kernel} (solid) and $R'$ (dashed) on a logarithmic $u$-axis and an $\operatorname{arsinh}$ scale: $\Xi$
changes sign once, at $u_1=0.0378$, and $R'\ge0$ on $(0,u_B]$, $u_B=0.950$. (b) The ratios
$D_{n+1}/D_n$, $3\le n\le6$ (logarithmic $u$-axis), which decrease in $u$ (\cref{lem:legendre}).}\label{fig:sign}
\end{figure}

\subsection{A representation on the imaginary axis}\label{ss:cut}

For $u>0$ let $\lambda=\tanh^2(u/2)$ and
\begin{gather*}
 \psi_1=\sqrt2\,\lambda^{1/4}F(\lambda),\qquad
 \psi_2=\sqrt2\,\lambda^{1/4}F(1-\lambda),\qquad
 a_1=\psi_1^2,\qquad a_2=\psi_2^2,\\
 R=\frac{a_1a_2-a_1^2}4=\lambda F(\lambda)^2\bigl(F(1-\lambda)^2-F(\lambda)^2\bigr).
\end{gather*}
The functions $F(\lambda)$, $F(1-\lambda)$ solve
$\lambda(1-\lambda)G''+(1-2\lambda)G'-\frac14G=0$, and by \cref{app:kernel-u} the
substitution $\psi=\sqrt2\lambda^{1/4}G$ turns this equation into
\begin{equation}\label{eq:zero-mode}
 \psi''=-\frac{\psi}{4\sinh^2u}.
\end{equation}
As $u\to0$, $\lambda=u^2/4+O(u^4)$, $\psi_1=\sqrt u(1+O(u^2))$ and
$\psi_2=\pi^{-1}\sqrt u\,(\log(64/u^2)+O(u^2|\log u|))$ by \eqref{eq:F-log},
so $\psi_1\psi_2'-\psi_1'\psi_2=-2/\pi$. Let $Q_n$ be the Legendre function
of the second kind and
\[
 W_n(u)=\sinh u\;Q_n(\cosh u)^2,\quad D_n=W_n-W_{n+1},\quad
 V=\partial_u^3+\frac1{\sinh^2u}\partial_u-\frac{\cosh u}{\sinh^3u},
\]
\[
 \Xi_0=-V R,\qquad \Xi_1=\Xi_0+2R',\qquad \tilde\xi_n=\Bigl(1-\frac1{2\nu_n^2}\Bigr)\xi_n .
\]

\begin{lemma}[Representation]\label{lem:representation}
For every $n\ge0$, with absolutely convergent integrals,
\begin{equation}\label{eq:cut}
 \xi_n=8\nu_n^2\int_0^\infty RW_n'\dd u=-8\nu_n^2\int_0^\infty R'W_n\dd u=2\int_0^\infty\Xi_0 W_n\dd u ,
\end{equation}
\begin{equation}\label{eq:tilde-eta}
 \tilde\xi_n=2\int_0^\infty\Xi_1 W_n\dd u,\qquad
 \tilde\xi_{n+1}-\tilde\xi_n=-2\int_0^\infty\Xi_1\,D_n\dd u .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Functions of the second kind.} By Neumann's
integral~\cite[(14.12.13), (14.3.10)]{DLMF}, stated there for $\boldsymbol Q_n=Q_n/n!$,
$Q_n(\zeta)=\frac12\int_{-1}^1\sP_n(t)\dd t/(\zeta-t)$, so $Q_n(\zeta)=\frac12\sP_n(\zeta)\log\frac{\zeta+1}{\zeta-1}-w_n(\zeta)$
with a polynomial $w_n$. The function $Q_n$ is analytic off $[-1,1]$,
$Q_n(-\zeta)=(-1)^{n+1}Q_n(\zeta)$, and $Q_n(\zeta)=O(|\zeta|^{-n-1})$, $Q_n'(\zeta)=O(|\zeta|^{-n-2})$
at infinity by orthogonality. On $(-1,1)$,
$Q_n(x\mp i0)=\sQ_n(x)\pm\frac{i\pi}2\sP_n(x)$ with the Ferrers function
$\sQ_n=\frac12\sP_n\log\frac{1+x}{1-x}-w_n$~\cite[(14.23.2), (14.3.10)]{DLMF}; $Q_n$ and $\sQ_n$
solve Legendre's equation, and the Wronskian of $\sP_n,\sQ_n$ is
$1/(1-x^2)$~\cite[(14.2.1), (14.2.4)]{DLMF}. Hence $y_n=\sqrt{\sin\vartheta}\,\sP_n(\cos\vartheta)$
and $z_n=\sqrt{\sin\vartheta}\,\sQ_n(\cos\vartheta)$ solve
$y''+(\nu_n^2+\frac1{4\sin^2\vartheta})y=0$ on $(0,\pi)$,
$\sqrt{\sinh u}\,Q_n(\cosh u)$ solves $\psi''=(\nu_n^2-\frac1{4\sinh^2u})\psi$, and
$y_nz_n'-y_n'z_n=-\sin^2\vartheta/(1-\cos^2\vartheta)=-1$.

\emph{Biorthogonality.} For $k,n\ge0$,
\begin{equation}\label{eq:biorth}
 \int_0^\pi y_k^2\,(y_nz_n)'\dd\vartheta=-\frac{\delta_{kn}}{2n+1}.
\end{equation}
The Wronskians $[a,b]=ab'-a'b$ satisfy
$[y_k,y_n]'=(\nu_k^2-\nu_n^2)y_ky_n$ and
$[y_k,z_n]'=(\nu_k^2-\nu_n^2)y_kz_n$, so
$\frac{\mathrm d}{\mathrm d\vartheta}([y_k,y_n][y_k,z_n])
=(\nu_k^2-\nu_n^2)(y_k^2(y_nz_n)'-(y_k^2)'y_nz_n)$.
At the ends $y_k=\sqrt\vartheta(1+O(\vartheta^2))$ and
$z_n=\sqrt\vartheta(\log(2/\vartheta)+O(1))$, and symmetrically at $\pi$;
hence this product vanishes at both ends, as does $y_k^2y_nz_n$, and for
$k\ne n$ integration gives $2\int y_k^2(y_nz_n)'=0$. For $k=n$,
$y_n^2(y_nz_n)'=\frac12(y_n^3z_n)'-\frac12y_n^2$, and
$\int_0^\pi\sin\vartheta\,\sP_n(\cos\vartheta)^2\dd\vartheta=2/(2n+1)$.

\emph{The real side.} We show
\begin{equation}\label{eq:real-side}
 \int_0^1f(\varsigma)\sP_n(1-2\varsigma)\dd\varsigma=-\int_0^\pi\phi_{\sin}^2\,(y_nz_n)'\dd\vartheta ,
\end{equation}
where $\phi_{\sin}$ is regarded as a function of $\vartheta=\pi t$. Since
$y_nz_n$ is odd about $\pi/2$, the substitution $\varsigma=\sin^2\vartheta$ gives
$\int_0^\pi \Phi(\sin^2\vartheta)\sin\vartheta\,(y_nz_n)'\dd\vartheta=\int_0^1\Phi K_n\dd\varsigma$
with $K_n(\varsigma)=(y_nz_n)'(\vartheta)/\cos\vartheta$, $\vartheta\in(0,\pi/2)$,
and $K_n\in L^1(0,1)$. Let
$\cA^*K(s)=\pi^{-1}\int_s^1K(\varsigma)\dd\varsigma/\sqrt{s(\varsigma-s)}$. Since $\cA1=1$,
Fubini's theorem gives $\int_0^1g\,\cA^*K_n=\int_0^1(\cA g)K_n$ for bounded
$g$; with $g=\sP_k(1-2\,\cdot)$ and \eqref{eq:biorth},
$\int_0^1\sP_k(1-2\varsigma)\cA^*K_n(\varsigma)\dd\varsigma=-\delta_{kn}/(2n+1)$. The integrable function
$\cA^*K_n+\sP_n(1-2\,\cdot)$ is orthogonal to all polynomials and vanishes.
The function $f$ is continuous on $[0,1]$: near $0$,
$\Phi(\varsigma)=\sqrt\varsigma(b_0+b_1\log\varsigma+b_2\log^2\varsigma)+O(\varsigma^{3/2}\log^2\varsigma)$ with a termwise
differentiable remainder by~\cite[(15.8.10)]{DLMF}, so
$f=O(\sqrt\varsigma\log^2\varsigma)$, and $\Phi$ is analytic near $1$. Hence
$\int_0^1f\sP_n(1-2\varsigma)\dd\varsigma=-\int_0^1f\,\cA^*K_n=-\int_0^1\Phi K_n$, which is
\eqref{eq:real-side}.

\emph{Rotation of the contour.} In the half-strip
$S^+=\{0<\Re\vartheta<\pi,\ \Im\vartheta>0\}$ we have $\Im\cos\vartheta<0$ and
$\Im p>0$ for $p=(1-\cos\vartheta)/2$, so
$Z_n(\vartheta)=\sin\vartheta\,Q_n(\cos\vartheta)^2$ and
$\phi_{\sin}(\vartheta)=\sin\vartheta\,F(p)F(1-p)$ are analytic in $S^+$ and
continuous up to the boundary away from the corners. On the lower side
$\Im Z_n(\vartheta+i0)=\pi y_nz_n$ and $\phi_{\sin}$ is real; on the vertical
sides $Z_n(iu)=iW_n(u)$ and $Z_n(\pi+iu)=-iW_n(u)$, and
$\phi_{\sin}(\pi+iu)^2=\overline{\phi_{\sin}(iu)^2}$ by $\phi_{\sin}(\pi-\vartheta)=\phi_{\sin}(\vartheta)$ and
$\phi_{\sin}(\bar\vartheta)=\overline{\phi_{\sin}(\vartheta)}$. The solutions
$\sqrt{\sin\vartheta}F(p)$ and $\sqrt{\sin\vartheta}F(1-p)$ of
$Y''=-Y/(4\sin^2\vartheta)$ continue from $(0,\pi)$ through $S^+$ to the line
$\vartheta=iu$, where they solve \eqref{eq:zero-mode}; as $u\to0$ they equal
$e^{i\pi/4}\sqrt u(1+o(1))$ and
$e^{i\pi/4}\sqrt u(\pi^{-1}\log(64/u^2)-i+o(1))$, because
$p=-\sinh^2(u/2)+i0$. Solutions of \eqref{eq:zero-mode} that are
$o(\sqrt u)$ vanish, so they equal $e^{i\pi/4}\psi_1$ and
$e^{i\pi/4}(\psi_2-i\psi_1)$, and $\phi_{\sin}(iu)=a_1+i\psi_1\psi_2$, so $\Re\phi_{\sin}(iu)^2=a_1^2-a_1a_2=-4R(u)$.
Near the corners $|\phi_{\sin}^2Z_n'|=O(|\vartheta|^2\log^4|\vartheta|)$, and as
$\Im\vartheta\to\infty$, uniformly in $\Re\vartheta$, $|\phi_{\sin}|=O(\Im\vartheta^2)$, because
$|\sin\vartheta|$ and $|p|,|1-p|$ are comparable to $e^{\Im\vartheta}$ and $|F(\zeta)|=O(|\zeta|^{-1/2}\log|\zeta|)$ as
$|\zeta|\to\infty$~\cite[(15.8.8)]{DLMF} with $a=b=\frac12$, $m=0$, also for the boundary values on either side of the cut
$[1,\infty)$, which $p$ reaches on $\Re\vartheta=\pi$ and $1-p$ on $\Re\vartheta=0$, while
$|Z_n'|=O(e^{-(2n+1)\Im\vartheta})$. Cauchy's theorem for $\phi_{\sin}^2\dd Z_n$, on $S^+$ cut at $\Im\vartheta=T$ and by arcs of radius $\epsilon$ at $0$ and $\pi$, with $T\to\infty$ and $\epsilon\to0$,
on the boundary of $S^+$ gives
\[
 \int_0^\pi\phi_{\sin}^2\dd Z_n(\vartheta+i0)-i\int_0^\infty(\phi_{\sin}(iu)^2+\overline{\phi_{\sin}(iu)^2})W_n'\dd u=0,
\]
with imaginary part
$\pi\int_0^\pi\phi_{\sin}^2(y_nz_n)'\dd\vartheta+8\int_0^\infty RW_n'\dd u=0$, which by
\eqref{eq:real-side} is the first identity of \eqref{eq:cut}.

\emph{Third order.} By Appell's equation \eqref{eq:appell}, the product $W_n$ of two
solutions of $\psi''=(\nu_n^2-\frac1{4\sinh^2u})\psi$ satisfies $V W_n=4\nu_n^2W_n'$,
and $V a_1=V a_2=0$. The
operator $V$ is skew-symmetric. As $u\to0$,
$R^{(i)}=O(u^{2-i}\log^2u^{-1})$ for $i\le3$, $W_n=O(u\log^2u^{-1})$,
$W_n'=O(\log^2u^{-1})$ and $W_n''=O(u^{-1}\log u^{-1})$; as $u\to\infty$, $a_1=2\pi^{-2}(u+\log4)^2(1+o(1))$ and $a_2\to2$, so the
derivatives of $R$ grow at most like $u^4$ and those of $W_n$ decay like
$e^{-(2n+1)u}$. These follow from the formula for $Q_n$ and the termwise
differentiable expansion~\cite[(15.8.10)]{DLMF}. All boundary terms
vanish, and
$8\nu_n^2\int RW_n'=-8\nu_n^2\int R'W_n=2\int R\,V W_n=2\int\Xi_0 W_n$.
Finally $\tilde\xi_n=\xi_n-\xi_n/(2\nu_n^2)=2\int\Xi_0 W_n+4\int R'W_n$.
\end{proof}

\subsection{The Legendre lemma}\label{ss:legendre}

Ratio bounds and Tur\'an-type inequalities for the Legendre functions $Q_n^m(ix)$ of imaginary
argument are known~\cite[Section~4.1.3, Theorem~16, (45)--(47), pp.~18--19]{Seg12}. The following
lemma, on the differences $Q_n^2-Q_{n+1}^2$ on $(1,\infty)$ and the monotonicity of their ratios
in the argument, is new; it makes the kernel $(n,u)\mapsto D_n(u)$ sign-regular of order two,
which \cref{ss:karlin} uses.

\begin{lemma}[Legendre lemma]\label{lem:legendre}
For every $n\ge0$, $D_n>0$ on $(0,\infty)$ and $D_{n+1}/D_n$ is
strictly decreasing.
\end{lemma}

\begin{proof}
For $s>u$ let $k(u,s)=(2\cosh s-2\cosh u)^{-1/2}$ and
$H[g](u)=\int_u^\infty g(s)k(u,s)\dd s$ for continuous $g$ with
$g(s)=O(e^{-as})$, $a>-\frac12$; the integral converges because
$k(u,s)\sim(2\sinh u\,(s-u))^{-1/2}$ as $s\downarrow u$. The integral
representation~\cite[Section~3.7, (4), p.~155]{EMOT53} with $\mu=0$, which is Heine's
integral~\cite[(14.12.14)]{DLMF} after the substitution $e^s=\cosh u+\sinh u\cosh\zeta$, gives
\begin{equation}\label{eq:heine}
\begin{gathered}
 Q_n(\cosh u)=H\bigl[e^{-\nu_ns}\bigr](u),\qquad
 Q_n+Q_{n+1}=H[g_n],\\
 g_n(s)=G_n(s)\sinh s,\qquad G_n(s)=\frac{e^{-(n+1)s}}{\sinh(s/2)} .
\end{gathered}
\end{equation}
Put $h_n=-G_n'=2\sum_{j\ge0}(n+j+\frac32)e^{-(n+j+3/2)s}>0$. The
substitution $v=\cosh s-\cosh u$ writes
$Q_n+Q_{n+1}=\int_0^\infty(2v)^{-1/2}G_n(\arccosh(x+v))\dd v$ with $x=\cosh u$; the
$x$-derivative of the integrand is $G_n'(s)/\sinh s$ and, for
$x\ge x_0=\cosh u_0>1$, is dominated by a function with integral
$H[h_n](u_0)<\infty$, since $h_n$ and $1/\sinh$ decrease. Hence
$\frac{\mathrm d}{\mathrm dx}(Q_n+Q_{n+1})=-H[h_n]$. The relations
of~\cite[(14.10.4), (14.10.5), Section~14.10(ii)]{DLMF} at $\mu=0$ give
$(x-1)(Q_n'+Q_{n+1}')=(n+1)(Q_{n+1}-Q_n)$, so
\begin{equation}\label{eq:minus}
 Q_n(\cosh u)-Q_{n+1}(\cosh u)=\frac{\cosh u-1}{n+1}\,H[h_n](u)>0 .
\end{equation}
With \eqref{eq:heine}, $Q_n\pm Q_{n+1}>0$, so
$D_n=\sinh u\,(Q_n-Q_{n+1})(Q_n+Q_{n+1})>0$, and
\[
 \frac{D_{n+1}}{D_n}=\frac{H[g_{n+1}]}{H[g_n]}\cdot
 \frac{n+1}{n+2}\,\frac{H[h_{n+1}]}{H[h_n]} .
\]
Both factors are strictly decreasing by the following comparison rule: if
$r_1,r_2>0$ are continuous with finite $H[r_1]$,
$H[r_2]$, $\log r_1$ is convex and $r_2/r_1$
strictly decreases, then $H[r_2]/H[r_1]$ strictly
decreases. It applies to $g_n,g_{n+1}$, since
$\log g_n=-(n+1)s+\log(2\cosh\frac s2)$ is convex and $g_{n+1}/g_n=e^{-s}$; and to
$h_n,h_{n+1}$, since $\log h_n$ is convex as the logarithm of a sum of
exponentials with positive coefficients, and with $c=\coth\frac s2>1$
\begin{gather*}
 \frac{h_{n+1}}{h_n}=e^{-s}\frac{n+2+c/2}{n+1+c/2},\\
 \frac{\mathrm d}{\mathrm ds}\log\frac{h_{n+1}}{h_n}=-1+\frac{c^2-1}{4(n+1+c/2)(n+2+c/2)}<-1+\frac{c^2-1}{c^2}<0 .
\end{gather*}

To prove the rule, substitute $s=u+t$ and
$2\cosh(u+t)-2\cosh u=4\sinh(u+\frac t2)\sinh\frac t2$, so that
$H[g](u)=\int_0^\infty g(u+t)\,k_u(t)\dd t$ with
$k_u(t)=(4\sinh(u+\frac t2)\sinh\frac t2)^{-1/2}$. Fix $u_1<u_2$ and the
probability densities $l_i(t)=r_1(u_i+t)k_{u_i}(t)/H[r_1](u_i)$.
Their ratio
$l_2/l_1={\rm const}\cdot\frac{r_1(u_2+t)}{r_1(u_1+t)}\bigl(\frac{\sinh(u_1+t/2)}{\sinh(u_2+t/2)}\bigr)^{1/2}$
strictly increases: the first factor is nondecreasing by convexity of
$\log r_1$, and the logarithmic derivative of the second is
$\frac14(\coth(u_1+\frac t2)-\coth(u_2+\frac t2))>0$. With
$\varphi(t)=r_2(u_1+t)/r_1(u_1+t)$, bounded and strictly decreasing,
\[
 \frac{H[r_2]}{H[r_1]}(u_2)=\int\frac{r_2}{r_1}(u_2+t)\,l_2\dd t
 <\int \varphi l_2\dd t\le\int \varphi l_1\dd t=\frac{H[r_2]}{H[r_1]}(u_1),
\]
where the last inequality is Chebyshev's inequality: under $l_1\dd t$ the decreasing $\varphi$ and the increasing likelihood ratio $l_2/l_1$ have nonpositive covariance~\cite[Chapter~1, Theorem~3.1(a), p.~21, and Proposition~3.1, pp.~22--23]{Kar68}.
\end{proof}

\subsection{A kernel with one sign change}\label{ss:kernel}

Let $R'_\pm=\max(\pm R',0)$ and $\Xi=\Xi_0+2R'_+=\max(\Xi_1,\Xi_0)$.

\begin{proposition}[Kernel]\label{prop:kernel}
There is $u_1>0$ such that $\Xi<0$ on $(0,u_1)$ and $\Xi>0$ on
$(u_1,\infty)$. Moreover $R'\ge0$ on $(0,u_B]$, with $u_B$ defined below, and
\begin{equation}\label{eq:tail-A}
 I_3:=\int_0^\infty R'_-\,D_3\dd u<\frac1{500}.
\end{equation}
\end{proposition}

\emph{Nome coordinates.} Let $\ell=\pi F(1-\lambda)/F(\lambda)=\pi\psi_2/\psi_1$.
By the Wronskian, $\mathrm d\ell/\mathrm du=-2/a_1<0$, and $\ell$ decreases from
$+\infty$ to $0$. Put $q=e^{-\ell}$, $s=\pi/\ell$, $\rho=e^{-\pi s}$,
$\delta_q=q\,\mathrm d/\mathrm dq$ and
$\delta_\rho=\rho\,\mathrm d/\mathrm d\rho$; write $\Theta_2(q)=2q^{1/4}\sigma(q)$ with
$\sigma(q)=\sum_{n\ge0}q^{n(n+1)}$, and let
\begin{gather*}
 \tau=\sigma^2\Theta_3^2,\qquad \chi_q=\tau+2\delta_q\tau\qquad(\text{argument }q),\\
 \Pi=\Theta_3\Theta_4,\qquad \Pi_1=-4\delta_\rho\Pi,\qquad
 \Pi_2=\tfrac14(\Pi_1^2-\Pi^2\Theta_2^8)\qquad(\text{argument }\rho).
\end{gather*}
The nomes of the parameters $\lambda$ and $1-\lambda$ are $q$ and $\rho$, and
$a_1=8q^{1/2}\tau$, $a_2=2\Pi^2$ (\cref{app:kernel-nome}).
Let $\ell_B=1+\sqrt{1+\pi^2}>4.29$, the root of $\ell^2-2\ell-\pi^2=0$, and
$u_B=u(\ell_B)$. Then $u\le u_B$ is equivalent to $q\le e^{-\ell_B}<\frac1{72}$, and $u\ge u_B$ to
$\pi s\ge\pi^2/\ell_B=\ell_B-2>2.29$, $\rho\le e^{2-\ell_B}<0.102$ and
$s\ge s_B=\pi/\ell_B>1/\sqrt2$.

\emph{The side $u\le u_B$.} By \cref{app:kernel-q},
$a_1'=\chi_q/\tau=1+2\delta_q\tau/\tau$, $2\pi^2R'=a_1\bigl(a_1'(\ell^2-\pi^2)-2\ell\bigr)$ and
\begin{equation}\label{eq:phi-hat}
 \Xi_q(\ell):=-4\pi^2a_1\tau^3\,\Xi_1=(\ell^2-\pi^2)C_q-\ell E_q+24P_q ,
\end{equation}
\begin{gather*}
 C_q=\tau^3(\Theta_3^4+\Theta_2^4)\Theta_4^8+3\chi_q(\chi_q^2-\tau^2\Theta_4^8)-256\,q\,\tau^4\chi_q,\\
 E_q=6\tau(3\chi_q^2-\tau^2\Theta_4^8)-512\,q\,\tau^5,\qquad
 P_q=\tau^2\chi_q ,
\end{gather*}
power series in $q$ with integer coefficients ($\Theta_2^4=16q\sigma^4$). The series
$\tau$ has nonnegative coefficients, so $a_1'\ge1$ and
$R'\ge\frac{a_1}{2\pi^2}(\ell^2-\pi^2-2\ell)\ge0$ for $\ell\ge\ell_B$. Hence
$\Xi=\Xi_1$ for $u\le u_B$, with the sign opposite to that of $\Xi_q$. The coefficients of
$1,q,q^2$ in \cref{tab:coef} and comparison with coefficientwise majorants at $q_0=\frac1{72}$
(\cref{app:kernel-bounds}) give
\begin{gather}
 C_q\le1-140q,\qquad E_q\ge12-120q,\qquad P_q\le1+25q,\qquad 0<q\le q_0,\label{eq:hat-bounds}\\
 |C_q-1|,\ |E_q-12|,\ |\delta_qC_q|,\ |\delta_qE_q|,\ |\delta_qP_q|\ \le\ 1600\,q,
 \qquad 0<q\le q_0/2 .\label{eq:hat-deriv}
\end{gather}

\emph{One zero.} Let $\Xi_q^0(\ell)=(\ell-6)^2-12-\pi^2$, the constant term of $\Xi_q$ in $q$,
and $\ell_*=6+\sqrt{12+\pi^2}>\frac{21}2$, its larger root. For $\ell\ge\ell_B$,
$\ell^2-\pi^2\ge2\ell$ and \eqref{eq:hat-bounds} give
\[
 \Xi_q-\Xi_q^0\le q\,(-280\ell+120\ell+600)=40\,q\,(15-4\ell)<0 .
\]
Since $\Xi_q^0$ is convex, $\Xi_q^0(\ell_B)=24-10\ell_B<0$ and $\Xi_q^0(\ell_*)=0$, it follows
that $\Xi_q<0$ on $[\ell_B,\ell_*]$. For $\ell\ge\ell_*$, $q<e^{-21/2}<q_0/2$, and
\eqref{eq:hat-deriv} with $\mathrm d/\mathrm d\ell=-\delta_q$ gives
\[
 \frac{\mathrm d\Xi_q}{\mathrm d\ell}=2\ell C_q-(\ell^2-\pi^2)\delta_qC_q-E_q+\ell\,\delta_qE_q-24\,\delta_qP_q
 \ge2\ell-12-1600\,q\,(\ell^2+3\ell+25)>1,
\]
since $e^{-\ell}(\ell^2+3\ell+25)$ decreases, the middle expression increases with $\ell$ and equals $9-266800\,e^{-21/2}>1$
at $\ell=\frac{21}2<\ell_*$. Hence $\Xi_q$ increases from $\Xi_q(\ell_*)<0$ to $+\infty$ on
$[\ell_*,\infty)$, and $\ell_1$, its only zero there, is its only zero on
$[\ell_B,\infty)$. Put $u_1=u(\ell_1)$; since $\ell$ decreases in $u$, $\Xi<0$
on $(0,u_1)$ and $\Xi>0$ on $(u_1,u_B]$.

\emph{The side $u\ge u_B$.} Let $y=\rho^2=e^{-2\pi s}$, so that $y<\frac1{96}$ for $u\ge u_B$.
\Cref{app:kernel-qc} writes $\Pi^3a_2\Xi_0$ as an explicit polynomial in $\Pi$, $\Pi_1$,
$\Pi_2$, $(\Theta_3^4+\Theta_4^4)\Theta_2^8$, $s$ and $1/\pi$, in which every term except
$48\Pi^3s/\pi^3$ contains $\Pi_1$, $\Pi_2$ or $\Theta_2^8$, and \cref{app:kernel-bounds}
proves, in the argument $\rho$,
\begin{equation}\label{eq:check-bounds}
 \frac{19}{20}\le\Pi\le1,\quad 0<\Pi_1\le32y,\quad 0<-\Pi_2\le72y,\quad
 (\Theta_3^4+\Theta_4^4)\Theta_2^8\le750y .
\end{equation}
With these bounds, \cref{app:kernel-bounds} gives $\Pi^3a_2\Xi_0>0$ for $s\ge s_B$,
so $\Xi_0>0$ and $\Xi\ge\Xi_0>0$ on $[u_B,\infty)$.

\emph{The estimate \eqref{eq:tail-A}.} By the above, $R'_-=0$ on $(0,u_B]$. On
$[u_B,\infty)$, \cref{app:kernel-bounds} bounds $-R'$ through \eqref{eq:check-bounds} and
$D_3$ through Heine's integral, which gives \eqref{eq:tail-A}.
This proves \cref{prop:kernel}.

\subsection{Estimates and limits}\label{ss:limits}

From \eqref{eq:heine} and the inequalities
$2\cosh s-2\cosh u\ge2\sinh u\,(s-u)$ and $2\cosh s-2\cosh u\ge s^2-u^2$ for $s\ge u$,
\[
 Q_n(\cosh u)\le e^{-\nu_nu}\sqrt{\frac\pi{2\nu_n\sinh u}},\qquad
 Q_n(\cosh u)\le2\Bigl(1+\log^+\frac1{\nu_nu}\Bigr),
\]
where $\log^+=\max(\log,0)$. For the second, the part of \eqref{eq:heine} over $(u,2u)$ is
at most $\sqrt2$, since $s^2-u^2\ge2u(s-u)$, and the rest is at most
$\frac2{\sqrt3}\int_{2u}^\infty e^{-\nu_ns}\frac{\mathrm ds}s\le\frac2{\sqrt3}(e^{-1}+\log^+\frac1{2\nu_nu})$,
since $s^2-u^2\ge\frac34s^2$. Hence $W_n\le\frac\pi{2\nu_n}e^{-2\nu_nu}$ and
$W_n\le4\sinh u\,(1+\log^+\frac1{\nu_nu})^2$. The asymptotics in the proof of
\cref{lem:representation} give $|\Xi_0|+|R'|\le C(1+\log u^{-1})^2/u$ for
$u\le1$ and $\le C(1+u)^4$ for $u\ge1$. Splitting $2\int|\Xi_0|W_n$ at $1/\nu_n$
and at $1$, and substituting $u=v/\nu_n$ on $(0,1/\nu_n)$, gives
\[
 |\xi_n|\le C\frac{(1+\log n)^2}n\quad(n\ge1),\qquad \xi_n,\ \tilde\xi_n,\ \omega_n\longrightarrow0 ;
\]
with $\xi_0$ finite by \cref{lem:representation}, this gives the bound of \cref{thm:signs} for all $j\ge0$.

\subsection{Reduction to one integral}\label{ss:karlin}

\begin{lemma}[Factorization]\label{lem:factor}
If $(\tilde\xi_n)_{n\ge3}$ is strictly increasing, then $\omega_{n+1}<\omega_n$
for all $n\ge3$.
\end{lemma}

\begin{proof}
We have $\varkappa_n=\eta_n(1-\frac1{2\nu_n^2})$ with
$\eta_n=1+\frac1{8\nu_n^2(2\nu_n^2-1)}$ decreasing for $n\ge1$. Since
$\tilde\xi_n\to0$, an increasing sequence is negative: $\tilde\xi_n<0$ for
$n\ge3$. Then
$\varkappa_{n+1}\xi_{n+1}-\varkappa_n\xi_n=\eta_{n+1}(\tilde\xi_{n+1}-\tilde\xi_n)+(\eta_{n+1}-\eta_n)\tilde\xi_n>0$.
\end{proof}

For $n\ge0$ let $T_n=\int_0^\infty\Xi\,D_n\dd u$, which converges by
\cref{ss:limits}. Since $\Xi\ge\Xi_1$ and $D_n>0$, \eqref{eq:tilde-eta} gives
\begin{equation}\label{eq:tau-bound}
 \tilde\xi_{n+1}-\tilde\xi_n=-2\int_0^\infty\Xi_1 D_n\dd u\ \ge\ -2T_n .
\end{equation}
\emph{Variation-diminishing step.} $T_{n+1}\le x_nT_n$ with
$x_n=D_{n+1}(u_1)/D_n(u_1)>0$: by \cref{lem:legendre},
$D_{n+1}/D_n-x_n$ is positive on $(0,u_1)$ and negative on
$(u_1,\infty)$, while $\Xi$ has the opposite signs by \cref{prop:kernel},
so $\Xi(D_{n+1}-x_nD_n)\le0$ everywhere. This is the variation-diminishing
property of the sign-regular kernel $(n,u)\mapsto D_n(u)$~\cite[Chapter~5, Theorem~3.1, pp.~233--234]{Kar68}
in its simplest case, a single sign change.

\emph{Initial value.} Since $\Xi-\Xi_1=2R'_-$, \eqref{eq:tilde-eta} and
\eqref{eq:tail-A} give
\[
 T_3=-\tfrac12(\tilde\xi_4-\tilde\xi_3)+2I_3,\qquad
 \tilde\xi_4-\tilde\xi_3=\frac{79}{81}\xi_4-\frac{47}{49}\xi_3>\frac1{50}
\]
by the values of $\pi\xi_3$ and $\pi\xi_4$ in \cref{ss:periods}, so $T_3<-\frac1{100}+\frac1{250}<0$.

\emph{Conclusion.} By induction $T_n<0$ for all $n\ge3$; by
\eqref{eq:tau-bound} $\tilde\xi_n$ increases strictly for $n\ge3$, and
\cref{lem:factor} gives $\omega_{j+1}<\omega_j$ for $j\ge3$.

\subsection{Four integrals}\label{ss:periods}

Let $c_{ni}=(-1)^i\binom ni\binom{n+i}i$, so that
$\sP_n(1-2\varsigma)=\sum_ic_{ni}\varsigma^i$. For $z=2p\in(0,1]$ let
$L_z=-\log z$, $X_z=1-z$, $Y_z=2z-z^2$, and
\[
 J_0=\log2+L_z+\log(1-z/2),\qquad
 J_i=\frac{X_z}i+\Bigl(1-\frac1{2i}\Bigr)Y_zJ_{i-1}\quad(i\ge1).
\]
Then
\begin{multline}\label{eq:periods}
 \pi\xi_n=\sqrt2\,\nu_n^2\int_0^1\sqrt z\,\sqrt{1-z/2}\;F(p)^2\bigl(\pi F(1-p)\bigr)^2
 \Bigl[2(-1)^n\\
 -2X_z\sum_{i=0}^nc_{ni}\bigl(i+\tfrac12\bigr)J_i\Bigr]\dd z .
\end{multline}
Here $\pi\xi_n=\pi^2\nu_n^2\sum_ic_{ni}\int_0^1\varsigma^if\dd\varsigma$. With
$\Upsilon(\varsigma)=\int_0^\varsigma \Phi(v)(\varsigma-v)^{-1/2}\dd v=O(\varsigma\log^2\varsigma)$, integration by parts in
$\int_0^1\varsigma^{i+1/2}\Upsilon'(\varsigma)\dd\varsigma$ gives
\[
 \int_0^1\varsigma^if=\int_0^1\Phi(v)\Bigl[(1-v)^{-1/2}-\bigl(i+\tfrac12\bigr)\int_v^1\varsigma^{i-1/2}(\varsigma-v)^{-1/2}\dd\varsigma\Bigr]\dd v .
\]
The substitution $v=Y_z$ corresponds to $\varsigma=\sin^2\vartheta=4p(1-p)$:
$1-v=X_z^2$, $\Phi(Y_z)=\sqrt{Y_z}F(p)^2F(1-p)^2$, $\sum_ic_{ni}=(-1)^n$. Finally
$J_i=\int_{Y_z}^1\varsigma^{i-1/2}(\varsigma-Y_z)^{-1/2}\dd\varsigma$: for $i=0$ this is
$2\log\frac{1+X_z}{\sqrt{Y_z}}=J_0$, and the recursion follows by integrating
$\mathrm d\bigl[v^{i-1/2}(v-Y_z)^{1/2}\bigr]=v^{i-3/2}(v-Y_z)^{-1/2}(iv-(i-\frac12)Y_z)\dd v$ over $(Y_z,1)$;
also $0\le J_i\le J_0\le\log2+L_z$.

By~\cite[(15.8.10)]{DLMF}, for $0<z\le1$,
\[
 F(p)=\sum_{k\ge0}d_kz^k,\qquad \pi F(1-p)=\sum_{k\ge0}d_k(5\log2+L_z-e_k)z^k,
\]
\[
 d_0=1,\quad d_{k+1}=d_k\frac{(2k+1)^2}{8(k+1)^2},\qquad
 e_0=0,\quad e_{k+1}=e_k+\frac2{(k+1)(2k+1)},
\]
with $d_{k+1}\le d_k/2$ and $0\le e_k<4\log2$. Truncating the four series for
$F(p)$, $\pi F(1-p)$, $\sqrt{1-z/2}$ and $\log(1-z/2)$ after $z^{30}$ leaves remainders of constant sign bounded by $2d_{31}$, $2d_{31}(5\log2+L_z)$,
$|\binom{1/2}{31}|2^{-30}$ and $2^{-30}/31$; \cref{ss:verify} integrates the
truncated product and a bound of the error exactly and gives, correctly rounded,
\begin{align*}
 \pi\xi_1&=-2.64,&\pi\xi_2&=-3.11,&\pi\xi_3&=-3.06,&\pi\xi_4&=-2.92 .
\end{align*}
Since $\varkappa_1=(\frac89)^2$, $\varkappa_2=(\frac{24}{25})^2$,
$\varkappa_3=(\frac{48}{49})^2$, these values give
\begin{gather*}
 \omega_2-\omega_1=\pi\Bigl(\frac{\xi_1}{27}-\frac{27\xi_2}{625}\Bigr)\in\Bigl(\frac1{30},\,\frac{19}{500}\Bigr),\\
 \omega_3-\omega_2=\pi\Bigl(\frac{27\xi_2}{625}-\frac{108\xi_3}{2401}\Bigr)\in\Bigl(\frac1{400},\,\frac1{250}\Bigr),
\end{gather*}
and with \cref{ss:karlin} this proves
\eqref{eq:slopes} and \cref{thm:signs}.

\subsection{Verification}\label{ss:verify}

\Cref{app:kernel} derives the identities of \cref{ss:cut,ss:kernel} by hand. The four
integrals $\pi\xi_1,\dots,\pi\xi_4$ of \eqref{eq:periods} are
certified in interval arithmetic with rational endpoints and outward rounding~\cite[Section~3.2, Definition~3.1, p.~22]{MKC09}, so that each evaluated expression lies in its computed interval~\cite[Theorem~5.1 and Corollary~5.1, p.~47]{MKC09}. The rational enclosures of $\pi$, $\log2$ and
$\sqrt2$ come from Machin's formula, the series of $2\operatorname{artanh}\frac13$ and integer
square roots, respectively. Every operation is exact in rational numbers; $\pi$ and $\log2$ enter only through these
enclosures, and the value of each monomial in $\log2$ is taken at the endpoint that makes the
enclosure valid. Let $S=\sqrt{1-z/2}$, $A=F(p)$, $B=\pi F(1-p)$ and $M$ be the bracket of
\eqref{eq:periods}, and $S_t,A_t,B_t$ their truncations after $z^{30}$, and $M_t$ the bracket with
$\log(1-z/2)$ in $J_0$ truncated after $z^{30}$ and $J_{i,t}$ obtained from it by the recursion. The truncation changes $J_0$ by at most
$\epsilon_L=2^{-30}/31$, and since $0\le(1-\frac1{2i})Y_z\le1$ the recursion keeps
$|J_i-J_{i,t}|\le\epsilon_L$. With $d^+=\sum_{k\le30}d_k+2d_{31}$,
$\Lambda_z=5\log2+L_z$, $m_n=\sum_i|c_{ni}|(i+\frac12)$, the bounds $0\le A_t\le A\le d^+$,
$0\le B_t,B\le d^+\Lambda_z$, $0<S\le S_t\le1$ and
$|M|,|M_t|\le M^{+}=2+2m_n(\log2+\epsilon_L+L_z)$ give, by the telescoping
$SA^2B^2M-S_tA_t^2B_t^2M_t=(S-S_t)A^2B^2M+S_t(A^2-A_t^2)B^2M+S_tA_t^2(B^2-B_t^2)M+S_tA_t^2B_t^2(M-M_t)$,
\[
 |SA^2B^2M-S_tA_t^2B_t^2M_t|\le(d^+)^4\Lambda_z^2\Bigl[\Bigl(\epsilon_S+\frac{2\epsilon_A}{d^+}(1+\Lambda_z)\Bigr)M^{+}+2m_n\epsilon_L\Bigr],
\]
with $\epsilon_S=|\binom{1/2}{31}|2^{-30}$, $\epsilon_A=2d_{31}$, $|A^2-A_t^2|\le2d^+\epsilon_A$, and $|B^2-B_t^2|\le2d^+\Lambda_z^2\epsilon_A$; the changes of $A^2$ and $B^2$ contribute $4\epsilon_A/d^+$ to the bracket, at most $\frac{2\epsilon_A}{d^+}(1+\Lambda_z)$ as $\Lambda_z\ge5\log2>1$. The truncated product and this
bound are polynomials in $z$, $L_z$ and $\log2$, integrated against $\sqrt z$ exactly by
$\int_0^1z^{k+1/2}L_z^a\dd z=a!/(k+\frac32)^{a+1}$; the resulting enclosures have width below
$10^{-3}$ and lie in the rounding intervals of the values in \cref{ss:periods}.

\section{Proof of the main theorems}\label{sec:proof}

\begin{proof}[Proof of \cref{thm:continuum}]
By \cref{lem:param} and \eqref{eq:alpha-compare},
\[
 E(m)=\mu_1^{3/2}\sqrt{2/h}\,\cE_h(\theta)\ge\mu_1^{3/2}\sqrt8\,\min(1,4h)^2(4h)^{-1/2}\cE(\theta),
\]
and \cref{thm:stability} gives the bound, since $\mu_1^{3/2}\sqrt8\,\cE_*=r^{3/2}\Lambda_1^{3/2}\sqrt8\,\cE_*=\csin r^{3/2}$;
by \cref{lem:string-measure}, $\mathfrak D(\theta)$ depends only on $\lambda_j^\theta=\hat\lambda_{j+1}/h$. If
$\mu_k=r\Lambda_k$, then $\hat\mu_k=(2k-1)^{-2}$, so $h=\frac14$, $\Omega(h)=1$ and
$\lambda_j^\theta=1/(j(j+1))=\lambda_j$; hence $\delta_j=\epsilon_\sigma=0$, $c_\theta=4\lambda_1=2$ and
$\mathfrak D(\theta)=0$. The last statement is \cref{lem:canonical}.
\end{proof}

\begin{proof}[Proof of \cref{thm:rate}]
Constants $C$ below depend only on $C_0$. It suffices to prove the bound
for $n\ge n_0(C_0)$, since for $n<n_0$ and $A\ge n_0$ the right side is nonpositive, and for positive
couplings: a matrix with zero couplings is a limit of Jacobi matrices whose spectra have a
Chebyshev-type edge with constant $2C_0$, as the left sides of \eqref{eq:edge-hyp} are continuous in the eigenvalues, and $E_n$ and $\tr G_J$ are continuous. Let
$J$ be as in the theorem, $M=n^{-2}\tr G_J$ and $\gamma_k=\lambda_k(n^{-2}G_J)$, so that
$\gamma_k=[n^2(1-\zeta_k)]^{-1}$ for $k\le n$, $\gamma_k=0$ for $k>n$, and $\sum_k\gamma_k=M$. By
\eqref{eq:edge-hyp}, $C_0^{-1}\le M\le C_0$,
\[
 \Bigl|\frac{\gamma_1}{\Lambda_1M}-1\Bigr|\le\frac Cn,\qquad
 \sup_{k\ge1}\Bigl|\sqrt{\gamma_k/\gamma_1}-\frac1{2k-1}\Bigr|\le\frac Cn ;
\]
the first because $\gamma_1/(\Lambda_1M)=(\pi^2/8)/((1-\zeta_1)\Sigma_J)$, the second for
$k>n$ because $1/(2k-1)<1/(2n)$. By \cref{prop:packing}
there is a compactly supported density $m$ with $E(m)=E_n(J)/n^3$,
$\int m=M$ and $|\sqrt{\mu_k}-\sqrt{\gamma_k}|\le1/n$ for all $k$, where
$\mu_k=\mu_k(m)$. Let $s_k=1/(2k-1)$, $\hat\Lambda_k=\Lambda_k/\Lambda_1=s_k^2$, $L_k=\hat\Lambda_k/(1-\hat\Lambda_k)$, and
$\hat\mu_k=\mu_k/\mu_1$, $\hat\lambda_k=\hat\mu_k/(1-\hat\mu_k)$; then $\sum_{k\ge1}\hat\Lambda_k=\pi^2/8$ and
$\sum_{k\ge2}L_k=\frac14$.

\emph{Top eigenvalue and shape.} Since $\gamma_1=\Lambda_1M(1+O(1/n))\ge C^{-1}$ and
$|\sqrt{\mu_1}-\sqrt{\gamma_1}|\le1/n$, we have $\mu_1=\gamma_1(1+O(1/n))$, $\mu_1\ge C^{-1}$, and
$(\mu_1/\Lambda_1)^{3/2}\ge M^{3/2}(1-C/n)$. Writing
$\sqrt{\hat\mu_k}-s_k=(\sqrt{\mu_k}-\sqrt{\gamma_k})/\sqrt{\mu_1}+\sqrt{\gamma_k}(\mu_1^{-1/2}-\gamma_1^{-1/2})
+(\sqrt{\gamma_k/\gamma_1}-s_k)$ gives $\epsilon_n:=\sup_k|\sqrt{\hat\mu_k}-s_k|\le C/n$. For large $n$, $\hat\mu_2\le\frac18$. Since
$\sum_k\mu_k=\tr\cK_m=\int m=M$ and $M/\gamma_1=(\pi^2/8)(1+O(1/n))$,
$\tau:=\sum_{k\ge1}(\hat\mu_k-\hat\Lambda_k)=M/\mu_1-\pi^2/8$ satisfies $|\tau|\le C/n$.

\emph{The parameter $h$.} By \cref{lem:param-data},
$h-\frac14=\sum_{k\ge2}(\hat\lambda_k-L_k)=\tau+\sum_{k\ge2}\bigl(\frac{\hat\mu_k^2}{1-\hat\mu_k}-\frac{\hat\Lambda_k^2}{1-\hat\Lambda_k}\bigr)$.
The derivative of $z^2/(1-z)$ is at most $2z/(1-\frac18)^2$ on
$[0,\frac18]$, and $|\hat\mu_k-\hat\Lambda_k|\le\epsilon_n(\sqrt{\hat\mu_k}+s_k)$, so the last sum is at
most $C\epsilon_n\sum_{k\ge2}(\sqrt{\hat\mu_k}+s_k)^2\le C\epsilon_n\sum_{k\ge2}(\hat\mu_k+\hat\Lambda_k)\le C\epsilon_n$.
Hence $|h-\frac14|\le C/n$; also
$|\hat\lambda_k-L_k|\le C\epsilon_n(\sqrt{\hat\mu_k}+s_k)\le C\epsilon_n(2s_k+\epsilon_n)$ for each $k\ge2$.

\emph{Reduction to the stability estimate.} As in the proof of \cref{thm:continuum},
\[
 E(m)\ge\mu_1^{3/2}\sqrt8\,\frac{\min(1,4h)^2}{\sqrt{4h}}\,\cE(\theta)
 \ge\csin\Bigl(\frac{\mu_1}{\Lambda_1}\Bigr)^{3/2}\Bigl(1-6\bigl|h-\tfrac14\bigr|\Bigr)\frac{\cE(\theta)}{\cE_*},
\]
since $\Lambda_1^{3/2}\sqrt8\,\cE_*=\csin$, and $\cE(\theta)\ge\cE_*-\mathfrak D(\theta)$ by \cref{thm:stability}.
It remains to show $\mathfrak D(\theta)\le C/n$.

\emph{The spectral defects.} By \cref{lem:string-measure},
$\lambda_j^\theta-\lambda_j=(\hat\lambda_{j+1}-L_{j+1})/h+L_{j+1}(h^{-1}-4)$, so
$|\lambda_i^\theta-\lambda_i|\le C/n$ for $i\le3$, whence $\epsilon_\sigma\le C/n$
and $(c_\theta-2)^+\le C/n$. For the partial sums,
\[
 \delta_j=\frac1h\sum_{k=2}^{j+1}(\hat\lambda_k-L_k)+\bigl(h^{-1}-4\bigr)\sum_{k=2}^{j+1}L_k ,
\]
and the second term is at most $|h-\frac14|/h\le C/n$. The first sum
is at most $C\epsilon_n\sum_{k\le j+1}(2s_k+\epsilon_n)\le C(\log(j+1)/n+j/n^2)$; it is
also at most
\[
 \sum_{k=2}^{j+1}(\hat\mu_k-\hat\Lambda_k)+C\epsilon_n=\tau-\sum_{k>j+1}(\hat\mu_k-\hat\Lambda_k)+C\epsilon_n\le C/n+\sum_{k>j+1}\hat\Lambda_k\le C/n+1/j .
\]
Hence $\delta_j^+\le C\log(j+1)/n$ for all $j\ge3$. Since $\Delta_j>0$ for
$j\ge3$, $\omega_j\to0$ and $0<\omega_j\le C(1+\log j)^2/j$ by \cref{thm:signs},
Abel summation gives
$\sum_{j\ge3}\Delta_j\log(j+1)=\omega_3\log4+\sum_{j\ge4}\omega_j\log\frac{j+1}j\le\omega_3\log4+\sum_{j\ge4}\omega_j/j<\infty$.
Thus $\mathfrak D(\theta)\le C/n$, and
$E_n(J)/n^3\ge\csin M^{3/2}(1-C/n)^3$, which is the claim, since $n^3M^{3/2}=(\tr G_J)^{3/2}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Let $J\in\bar\cJ_n$. Then $\tr G_J=n^2M_n$ with $\frac12\le M_n\le\frac32+|\beta|$, and
$(1-\zeta_{n,1})\tr G_J=M_n/\gamma_1$ with $\gamma_1=\lambda_1(n^{-2}G_J)$ and $\pi^2/8=1/\Lambda_1$, so \cref{lem:edge} gives
\eqref{eq:edge-hyp} with a constant $C_0$ depending only on $\beta$. Since
$n^3M_n^{3/2}=N^3(1+O(n^{-2}))$, \cref{thm:rate}
gives the first inequality of \eqref{eq:main} after enlarging $A_\beta$. The
middle inequalities hold because $J_n^*\in\cJ_n\subset\bar\cJ_n$, and the
last one, together with the case $\beta=\pm\frac12$, is \cref{thm:canonical}, for
the finitely many small $n$ after enlarging $A_\beta$. The limits follow
since $N/n\to1$.
\end{proof}

\section{The constant}\label{sec:constant}

In this section $r>0$, $\Theta_j(r)$ denotes $\Theta_j(e^{-\pi r})$, $\chi(n)=\sin(\pi n/2)$,
$L(s,\chi)$ is the $L$-function of $\chi$~\cite[(25.15.1)]{DLMF},
$\sigma_5(n)=\sum_{d\mid n}d^5$ and $d(n)=\sum_{d\mid n}1$. With $g$ and $g_\chi$ as in \cref{thm:lvalue} let
$M(s)=\int_0^\infty g(iy)y^{s-1}\dd y$ and
$M_\chi(s)=\int_0^\infty g_\chi(iy)y^{s-1}\dd y$, so that $L(g,s)=(2\pi)^sM(s)/\Gamma(s)$ and $L(g_\chi,s)=(2\pi)^sM_\chi(s)/\Gamma(s)$;
the integrals converge for all $s$ (below), and for $\Re s>\frac72$ these are the
Dirichlet series $\sum a_nn^{-s}$, $\sum\chi(n)a_nn^{-s}$.

\begin{proof}[Proof of \cref{thm:lvalue}]

\emph{Theta form.} The functions $F(p)$ and $F(1-p)$ solve the hypergeometric
equation, so $p(1-p)$ times their Wronskian is constant, equal to $-1/\pi$ by
\eqref{eq:F-log}. Hence $r=F(1-p)/F(p)$ decreases from $\infty$ to $0$ with
$\mathrm dr/\mathrm dp=-1/(\pi p(1-p)F(p)^2)$. Jacobi's inversion~\cite[(20.9.1),
(20.9.2)]{DLMF} with nome $e^{-\pi r}$ and $\Theta_3^4=\Theta_2^4+\Theta_4^4$~\cite[(20.7.5)]{DLMF}
give $p=\Theta_2^4/\Theta_3^4$, $1-p=\Theta_4^4/\Theta_3^4$ and $F(p)=\Theta_3^2$. Substituting
$F(1-p)=rF(p)$ in \eqref{eq:csin} and in the moments of $\bK$,
\begin{equation}\label{eq:theta-form}
\begin{gathered}
 \csin=4\int_0^\infty r^2\,\Theta_2^6\Theta_4^6\dd r,\\
 \int_0^1p^a\bK(p)^3\bK(1-p)\dd p=\frac{\pi^5}{16}\int_0^\infty r\,\Theta_2^{4+4a}\Theta_3^{4-4a}\Theta_4^4\dd r\quad(a=0,1).
\end{gathered}
\end{equation}
As $r\to\infty$ the integrands are $O(re^{-\pi r})$; as $r\to0$,
\eqref{eq:F-log} gives $1-p\le Ce^{-\pi/r}$, so they decay faster than any power
of $r$.

\emph{Products and transformations.} The product formulas~\cite[(20.5.2)--(20.5.4)]{DLMF}
at $z=0$ and Euler's identity $\prod_n(1+Q^n)(1-Q^{2n-1})=1$ give
$\Theta_2\Theta_3\Theta_4=2Q^{1/4}\prod_{n\ge1}(1-Q^{2n})^3$ and
$\Theta_2\Theta_4=2Q^{1/4}\psi(-Q)^2$ with $Q=e^{-\pi r}$, where
$\psi(X)=\sum_{k\ge0}X^{k(k+1)/2}=\prod_{n\ge1}(1-X^{2n})(1+X^n)$~\cite[Proposition~1, p.~77]{ORW}.
The first identity reads $\Theta_2\Theta_3\Theta_4(r)=2\eta(ir)^3$, so
\begin{equation}\label{eq:theta-eta}
 \Theta_2^4\Theta_3^4\Theta_4^4(r)=16\,g(ir/2).
\end{equation}
By~\cite[(23.15.9)]{DLMF}, $g(z)=\frac1{16}\theta_1'(0|2z)^4$, and differentiating
the transformation~\cite[(20.7.30)]{DLMF} at zero gives
$\theta_1'(0|-1/\tau)=(-i\tau)^{3/2}\theta_1'(0|\tau)$. With $\gamma=\bigl(\begin{smallmatrix}1&0\\4&1\end{smallmatrix}\bigr)\in\Gamma_0(4)$,
\begin{equation}\label{eq:g-modular}
 g(z+\tfrac12)=-g(z),\qquad g\Bigl(-\frac1{4z}\Bigr)=(-2iz)^6g(z),\qquad
 g(\gamma z)=(4z+1)^6g(z);
\end{equation}
the first holds because only odd exponents occur, and the third follows from the
second applied twice, since $\gamma z=-1/(4u)$ for $u=-1/(4z)-1$. Since
$g(z\pm\frac14)=\pm ig_\chi(z)$, and $\frac14-\frac1{16z}=\gamma^{-1}(z+\frac14)+\frac12$,
\begin{equation}\label{eq:fricke}
 g_\chi\Bigl(-\frac1{16z}\Bigr)=-ig\Bigl(\gamma^{-1}\bigl(z+\tfrac14\bigr)+\tfrac12\Bigr)
 =i(-4z)^6g\bigl(z+\tfrac14\bigr)=-(4z)^6g_\chi(z),
\end{equation}
that is, $g_\chi(i/(16y))=(4y)^6g_\chi(iy)$, and the substitution $y\mapsto1/(16y)$
gives $M_\chi(s)=4^{6-2s}M_\chi(6-s)$: $s=3$ is the center, and the root number is $+1$, which is $i^6$ times the Fricke eigenvalue $-1$ listed in~\cite{LMFDB}.
Likewise $M(s)=2^{6-2s}M(6-s)$, hence $L(g,2)=\frac6{\pi^2}L(g,4)$, which gives the
second formula of \cref{thm:lvalue} once the first is proved. The product
gives $|g(x+iy)|\le ce^{-2\pi y}$ for $y\ge\frac18$, and \eqref{eq:g-modular},
\eqref{eq:fricke} give $g(iy)=O(y^{-6}e^{-\pi/(2y)})$ and
$g_\chi(iy)=O(y^{-6}e^{-\pi/(8y)})$ as $y\to0$; so $M$, $M_\chi$ are entire.

\emph{Eisenstein and cusp parts.} Ono, Robins and Wahl~\cite[Theorem~7, p.~85]{ORW} express
$\psi^{12}$ through $\sigma_5$ and the coefficients of $g$:
$256X^3\psi(X^2)^{12}=\sum_{m\ {\rm odd}}(\sigma_5(m)-a_m)X^m$ for $|X|<1$. By the bound
$|a_m|\le d(m)m^{5/2}$ obtained below from Deligne's theorem, the Dirichlet series converge absolutely for $\Re s>\frac72$. With $X=ie^{-\pi r/2}$ and $i^m=i\chi(m)$ for odd $m$,
\begin{equation}\label{eq:split}
 4\Theta_2^6\Theta_4^6(r)=g_\chi\Bigl(\frac{ir}4\Bigr)-S(r),\qquad
 S(r)=\sum_m\chi(m)\sigma_5(m)e^{-\pi mr/2}.
\end{equation}
For $\Re s>7$, termwise integration gives
$\int_0^\infty r^{s-1}S(r)\dd r=\Gamma(s)(2/\pi)^sL(s,\chi)L(s-5,\chi)$. The left side is
entire, being the difference of two entire functions by \eqref{eq:split}, and the
right side is holomorphic for $\Re s>0$~\cite[Section~25.15(i)]{DLMF}; so the
identity holds at $s=3$. The Fourier series~\cite[(24.8.4)]{DLMF} with $n=1$,
$x=\frac12$ and $E_2(x)=x^2-x$~\cite[Table~24.2.2]{DLMF} give $L(3,\chi)=\pi^3/32$, and
the functional equation~\cite[(25.15.5), (25.15.6)]{DLMF} with Gauss sum $2i$ gives
$L(-2,\chi)=-\frac{16}{\pi^3}L(3,\chi)=-\frac12$. Hence
$\int_0^\infty r^2S\dd r=-\frac14$, while $r=4y$ gives
$\int_0^\infty r^2g_\chi(ir/4)\dd r=64M_\chi(3)$, and \eqref{eq:theta-form} yields
\[
 \csin=\frac14+64\,M_\chi(3)=\frac14+\frac{16}{\pi^3}L(g_\chi,3).
\]

\emph{The twisted and untwisted values.} From $g_\chi(iy)=-ig(\frac14+iy)$,
$M_\chi(3)=\int g(z)(z-\frac14)^2\dd z$ along the vertical ray from $\frac14$. The map
$\gamma$ sends the imaginary half-axis to the half-circle from $0$ to $\frac14$, and
with the vertical rays from $0$ and $\frac14$ it bounds an ideal triangle. Truncating
it by horocycles at the cusps $0$ and $\frac14$, which become horizontal segments of
lengths $1$ and $\frac14$ at height $Y\to\infty$ after $z=-1/(4\tau)$ and $z=\gamma\tau$, the
integrals over them are $O(Y^6e^{-2\pi Y})$ by \eqref{eq:g-modular}. On the
half-circle, $\gamma\tau-\frac14=-1/(4(4\tau+1))$ and $(\gamma\tau)'=(4\tau+1)^{-2}$, so
$g(z)(z-\frac14)^2\dd z=g(\tau)(\tau+\frac14)^2\dd\tau$, and Cauchy's theorem gives
\[
 M_\chi(3)=\int_0^{i\infty}g(z)\Bigl[\Bigl(z-\frac14\Bigr)^2-\Bigl(z+\frac14\Bigr)^2\Bigr]\dd z
 =-\int_0^{i\infty}z\,g(z)\dd z=M(2),
\]
that is, $L(g_\chi,3)=\pi L(g,2)$.

\emph{The fast series.} The relation $g(i/(4y))=(2y)^6g(iy)$ and $y\mapsto1/(4y)$ on
$(0,\frac12)$ give $M(2)=\int_{1/2}^\infty g(iy)(y+4y^3)\dd y$, and termwise integration
gives the series of \cref{thm:lvalue}; its terms with $n\le9$ give $\csin$ with error
below $10^{-11}$: $a_n=0$ for even $n$, and for odd $n$ the multiplicativity of the
coefficients of the newform $g$, the recursion $a_{p^{r+1}}=a_pa_{p^r}-p^5a_{p^{r-1}}$ and Deligne's
bound $|a_p|\le2p^{5/2}$~\cite[Th\'eor\`eme~8.2, p.~302]{Del74} give $|a_n|\le d(n)n^{5/2}\le2n^3$.
For $n\ge11$ the bracket in \cref{thm:lvalue} is at most $\frac{11}{20\pi n}$, so the omitted terms
are at most $\frac{64\cdot11}{10\pi}\sum_{n\ge11,\ n\ {\rm odd}}n^2e^{-\pi n}\le23\cdot11^2e^{-11\pi}/(1-(\frac{13}{11})^2e^{-2\pi})<10^{-11}$.
These terms give $L(g,2)=0.5506574166\ldots$ and
$L(g_\chi,3)=1.729941294\ldots$.

\emph{The moments.} By \eqref{eq:theta-form} with $a=0$, \eqref{eq:theta-eta} and
$r=2y$, $\int_0^1\bK^3\bK(1-\cdot)=\pi^5\int_0^\infty rg(ir/2)\dd r=4\pi^5M(2)=\pi^3L(g,2)$. With the
moment $\int_0^1(2p-1)\bK(p)^3\bK(1-p)\dd p=\pi^5/64$, which is~\cite[Corollary~4.3, (63)]{Zhou14} and~\cite[(42), p.~271]{WZ} in the modulus $k=\sqrt p$,
and which Au records~\cite{Au2025}, this gives
$\frac{32}{\pi^5}\int_0^1p\,\bK^3\bK(1-\cdot)=\frac{16}{\pi^5}(\frac{\pi^5}{64}+\pi^3L(g,2))=\csin$, and
$\csin=\frac{64}{\pi^5}\int_0^1w\,\bK^2\bK(1-\cdot)^2$ by \eqref{eq:csin}; this is \eqref{eq:moment-identity}.
\end{proof}

In the notation of~\cite{WZ},
$L(6,0,6;s)=\pi^s\Gamma(s)^{-1}\int_0^\infty r^{s-1}\Theta_2^6\Theta_4^6\dd r$, and \eqref{eq:split} gives
$L(6,0,6;s)=2^{s-2}[L(g_\chi,s)-L(s,\chi)L(s-5,\chi)]$ for all $s$; at $s=3$ this is
$\csin=\frac8{\pi^3}L(6,0,6;3)$.

\backmatter

\section*{Declarations}

\bmhead{Funding}
No funding was received for conducting this study.

\bmhead{Competing interests}
The authors have no competing interests to declare that are relevant to
the content of this article.

\bmhead{Formal verification}
The numbered results of the article, in the main text and the appendices, and the
mathematical claims of its text outside numbered environments are formalized in Lean~4
with Mathlib. Without further input the formalization proves $|a_n|\le2n^3$, from the
product for $g$ and \eqref{eq:g-modular}, and hence absolute convergence of both Dirichlet
series for $\Re s>4$; this suffices for the analytic continuations, the values and the
bound on the error of the fast series. The Hecke relations for $g$ are proved as well.
Only the sharp forms stated in \cref{ss:constant-intro} and \cref{sec:constant},
$|a_n|\le d(n)n^{5/2}$ and absolute convergence for $\Re s>\frac72$, use Deligne's bound
$|a_p|\le2p^{5/2}$. It is the one external input and enters as an explicit hypothesis: the
statement \texttt{ramanujan\_petersson} for $\Gamma_0(N)$ from the formalization of Deligne's
theorem in~\cite{AxiomRP}, file \texttt{Challenge/Basic.lean}, which imports only Mathlib.

\bmhead{Data availability}
The article uses no external data. All numbers in it are computed from
explicit formulas.

\bmhead{Code availability}
The Lean formalization, the program of \cref{ss:verify}, two programs that recheck every number of
\cref{ss:kernel,app:kernel} in exact rational arithmetic and each displayed step of
\cref{app:kernel} in SymPy, the program that recomputes the printed constants and checks
\cref{thm:lvalue} by quadrature, and the code of \Cref{fig:kernel,fig:sign} are archived in
the directories \texttt{lean} and \texttt{code} of
\url{https://github.com/DmitriiPasechniuk/PersymmetricExtremals}.

\appendix
\crefalias{section}{appendix}\crefalias{subsection}{appendix}

\section{The persymmetric matrices}\label{app:finite}

In this appendix the vertices are numbered $0,\dots,n-1$, the zeros
$z_k=\zeta_{n,k}$ are numbered $1,\dots,n$ in decreasing order,
$\kappa_k=\min(k,n+1-k)$, $N$ and $c_\beta$ are as in \cref{sec:packing},
$h=\pi/N$, $v_0=\frac\beta4+\frac58$ (so that $N=n-1+2v_0$),
and $s_i=(i+v_0)h$.

\Cref{thm:canonical}, \cref{prop:explicit} and \cref{cor:comparison-energy} (for $n\ge2$) hold at
each fixed $n$ with some constant: their smaller sides are finite and their larger sides are positive.
It therefore suffices to prove them for $n\ge n_0(\beta)$, where $n_0(\beta)\ge8$ is fixed so large
that all arguments of this appendix apply; the finitely many smaller $n$ only enlarge the
constants. From \cref{ss:nodes} on, all statements, and the definitions of $\Pi$, $\Pi_\eta$ and
$t_k$, assume $n\ge n_0(\beta)$.

\begin{theorem}\label{thm:canonical}
For every $\beta>-1$, uniformly in $0\le i\le n-1$,
\begin{equation}\label{eq:profile-rate}
 d_i(J_n^*)=N\phi_{\sin}(s_i/\pi)\Bigl(1+O\bigl(n^{-1}+(i+1)^{-2}+(n-i)^{-2}\bigr)\Bigr),
\end{equation}
and $E_n(J_n^*)=\csin N^3(1+O(n^{-1}))$. For $\beta=\pm\frac12$,
$E_n(J_n^*)=\csin N^3(1+O(n^{-2}\log n))$ for $n\ge2$.
\end{theorem}

In the notation of \cref{sec:intro}, $s_i/\pi=t_{i+1}$. When $i$ or $n-1-i$ is bounded, the proof of
\cref{prop:explicit} bounds the relative error in \eqref{eq:profile-rate} by $O(1/\log n)$.

\Cref{lem:ground} writes $d_i$ as $u_i^2$ times an effective
resistance, brackets it by the Dirichlet and Thomson principles, and shows that relative
changes $\varepsilon$ of the ground state and of the conductances change $d_i$ by at most
$2\varepsilon/(1-\varepsilon)$. For an explicit persymmetric cosine chain $J^0$, whose network discretizes
the Legendre form, the bracket gives the profile (\cref{prop:explicit}). The nodes and weights
of $J^0$ differ from those of $J_n^*$ by controlled amounts, and the orthonormal polynomials of
both spectral measures obey uniform bounds (\cref{lem:cos-chains,lem:envelope,lem:cos-weights,lem:finite-all,lem:sampling,lem:orthogonalization}).
Finally the ground state of $J_n^*$ is expressed through Christoffel functions at the top node and
its couplings through norms of monic orthogonal polynomials; both are minima of quadratic functionals of the spectral measure, hence monotone in it, for the Christoffel function by~\cite[Theorems~9.2 and~9.3]{Sim08}, and they transfer with relative error $O(1/n)$
(\cref{lem:weights,lem:christoffel}, \cref{prop:transfer}). The boundedly many nodes at the edge $-1$ move by a bounded multiple
of their spacing; their displacement is the source of the factor $1+O(n^{-1})$ in our proof of \cref{prop:transfer}.

\subsection{The persymmetric matrix}

Let $\omega(x)=\prod_k(x-z_k)$. For a Jacobi matrix with these
eigenvalues let $\mathfrak w_k$ and $\mathfrak w_k^{\sR}$ be the squared first
and last coordinates of the unit eigenvectors. The corner entry of
$(xI-J)^{-1}$ is the product of the couplings divided by $\omega(x)$,
and its residue at $z_k$ is the product of the two end coordinates; hence
$\mathfrak w_k^{\sR}\propto1/(\mathfrak w_k\omega'(z_k)^2)$.
Orthonormalizing $1,x,\dots,x^{n-1}$ for any positive weights gives the
unique Jacobi matrix with these first-coordinate
weights (\cref{ss:context}, applied to $\sR J\sR$). The reversed matrix $\sR J\sR$
has the weights $\mathfrak w^{\sR}$; so $J$ is persymmetric if and only if
$\mathfrak w=\mathfrak w^{\sR}$, that is,
\begin{equation}\label{eq:finite-weights}
 \mathfrak w_k=\frac{|\omega'(z_k)|^{-1}}{\sum_l|\omega'(z_l)|^{-1}},
\end{equation}
which proves existence and uniqueness of $J_n^*$, and of the persymmetric matrix for any set of
distinct nodes.

\subsection{The ground-state form}

\begin{lemma}[Resistance]\label{lem:ground}
Let $J$ be a Jacobi matrix of order $n$ with spectrum in $(-\infty,1)$ and
couplings $a_1,\dots,a_{n-1}>0$, $a_m$ joining $m-1$ and $m$. Let $\zeta_1(J)$ be its
largest eigenvalue, $u$ the eigenvector with $u_0=1$, $\epsilon_J=1-\zeta_1(J)$,
$c_m=a_{m+1}u_mu_{m+1}$, and
\[
 \mathcal Q_J(\psi)=\epsilon_J\sum_{m=0}^{n-1}u_m^2\psi_m^2+\sum_{m=0}^{n-2}c_m(\psi_{m+1}-\psi_m)^2 .
\]
Then $u_m>0$, $\ip{u\psi}{(I-J)(u\psi)}=\mathcal Q_J(\psi)$ for the coordinatewise
product $u\psi$, and $(G_J)_{ii}=u_i^2\rho_i$ with
\begin{equation}\label{eq:dirichlet}
 \rho_i=\max_{\psi\ne0}\frac{\psi_i^2}{\mathcal Q_J(\psi)} .
\end{equation}
If $j_0,\dots,j_{n-2}$ and $g_0,\dots,g_{n-1}$ satisfy
$g_m+j_m-j_{m-1}=\delta_{mi}$ with $j_{-1}=j_{n-1}=0$, then
\begin{equation}\label{eq:thomson}
 \rho_i\le\sum_{m=0}^{n-2}\frac{j_m^2}{c_m}+\sum_{m=0}^{n-1}\frac{g_m^2}{\epsilon_Ju_m^2}.
\end{equation}
If $J'$ is a second such matrix, $0\le\varepsilon<1$, and the ratios
$\epsilon_{J'}u_m'^2/(\epsilon_Ju_m^2)$, $c'_m/c_m$ and
$u_i'^2/u_i^2$ lie in $[1-\varepsilon,1+\varepsilon]$, then
$|(G_{J'})_{ii}/(G_J)_{ii}-1|\le2\varepsilon/(1-\varepsilon)$.
\end{lemma}

\begin{proof}
The vector $u$ is $(p_m(\zeta_1(J)))_m$ for the orthonormal polynomials of $J$, and
$\zeta_1(J)$ exceeds all zeros of every $p_m$, so $u_m>0$. Row $m$ of $(\zeta_1(J)-J)u=0$
reads $(\zeta_1(J)-J_{mm})u_m=a_{m+1}u_{m+1}+a_mu_{m-1}$; hence
$\sum_m(\zeta_1(J)-J_{mm})u_m^2\psi_m^2=\sum_mc_m(\psi_m^2+\psi_{m+1}^2)$ and
$\ip{u\psi}{(\zeta_1(J)-J)(u\psi)}=\sum_mc_m(\psi_{m+1}-\psi_m)^2$; adding $\epsilon_J\nrm{u\psi}^2$
gives the identity. With $U=\mathrm{diag}(u)$ and $\mathcal Q_J$ also denoting
the matrix of the form, $I-J=U^{-1}\mathcal Q_JU^{-1}$, so
$G_J=U\mathcal Q_J^{-1}U$, and Cauchy's inequality for the scalar product
$\mathcal Q_J$ gives \eqref{eq:dirichlet}. Summation by parts gives
$\psi_i=\sum_mg_m\psi_m+\sum_mj_m(\psi_m-\psi_{m+1})$, and Cauchy's inequality
gives \eqref{eq:thomson}. Under the last hypothesis
$(1-\varepsilon)\mathcal Q_J\le\mathcal Q_{J'}\le(1+\varepsilon)\mathcal Q_J$.
\end{proof}

\subsection{The cosine chain and the Legendre form}

Write $[s]=\sin(sh)$ and $d_\beta=\frac\beta2+\frac34$, so that $v_0=\frac12(\frac12+d_\beta)$.
For $n'\ge1$ and $\gamma,d>0$ with $n'-1+\gamma+d=N$ let $v=\frac{\gamma+d}2$,
\[
 B_m=\frac{[m+\gamma+\frac12][m+2v]}{[m+v][m+v+\frac12]},\qquad
 C_m=\frac{[m][m+d-\frac12]}{[m+v-\frac12][m+v]},\qquad B_{n'-1}=C_0=0 ,
\]
and let $J^{\cos}(n',\gamma,d)$ be the Jacobi matrix of order $n'$ with diagonal
$\cos(\gamma h)-\frac12(B_m+C_m)$ in row $m$ and coupling $\frac12\sqrt{B_{m-1}C_m}$ between
$m-1$ and $m$. All couplings are positive and $B_{n'-1-m}=C_m$, because
$[N-s]=[s]$; so $J^{\cos}(n',\gamma,d)$ is persymmetric. Let
$J^{\cos}=J^{\cos}(n,\frac12,d_\beta)$; for it $v=v_0$. For the $(n'-1)\times n'$ matrix $D$ with
entries $\sqrt{B_m/2}$ and $-\sqrt{C_{m+1}/2}$ in columns $m$, $m+1$ of row $m$, the
difference-of-products formula for sines gives
$D^\top D=\cos(\gamma h)I-J^{\cos}(n',\gamma,d)$ and
$D D^\top=\cos(\gamma h)I-J^{\cos}(n'-1,\gamma+1,d)$. Since $D$ has rank $n'-1$,
induction on $n'$, as for the persymmetric Askey--Wilson chain of~\cite[Appendix~B.3]{PTJac}, shows that the eigenvalues of
$J^{\cos}(n',\gamma,d)$ are $\cos((k-1+\gamma)h)$, $1\le k\le n'$; in particular the
eigenvalues of $J^{\cos}$ are $\cos\vartheta_k^0$, $\vartheta_k^0=(k-\frac12)h$. The values
$u_m=p_m(\cos(\gamma h))$ of the orthonormal polynomials of $J^{\cos}(n',\gamma,d)$ satisfy
$D u=0$, so
\begin{equation}\label{eq:cos-ground}
 \frac{u_{m+1}^2}{u_m^2}=\frac{B_m}{C_{m+1}}
 =\frac{[m+v+1]}{[m+v]}\cdot\frac{[m+\gamma+\frac12]\,[m+2v]}{[m+1]\,[m+d+\frac12]} .
\end{equation}
Exchanging $\gamma$ and $d$ reflects the nodes,
$\cos((k-1+d)h)=-\cos((n'-k+\gamma)h)$. By uniqueness of the persymmetric matrix
with given nodes, $SJ^{\cos}(n',d,\gamma)S=-J^{\cos}(n',\gamma,d)$ with
$S=\mathrm{diag}((-1)^m)$, and the orthonormal polynomials $q_m$ of
$J^{\cos}(n',d,\gamma)$ are $q_m(x)=(-1)^mp_m(-x)$. Let
\[
 \epsilon_N=\frac{c_\beta}{4N^2},\qquad J^0=(1-\epsilon_N)J^{\cos}+\epsilon_NI,\qquad
 z_k^0=(1-\epsilon_N)\cos\vartheta_k^0+\epsilon_N .
\]
Then $J^0$ is the persymmetric matrix with nodes $z_k^0$, and
$G_{J^0}=G_{J^{\cos}}/(1-\epsilon_N)$. For $\beta=\pm\frac12$, $\epsilon_N=0$,
the nodes are the zeros of $P_n$ (\cref{sec:packing}), and $J^0=J_n^*$.

\begin{lemma}[Cosine chain]\label{lem:cos}
For $J^{\cos}$, $\zeta_1(J^{\cos})=\cos\frac h2$ and, with $s_{m+1/2}=s_m+\frac h2$ and $\tau_0=v_0-\frac12$,
\[
 u_m^2=\frac{[m+v_0]}{[v_0]}=\frac{\sin s_m}{[v_0]},\qquad
 c_m=\frac{[m+1][m+2v_0]}{2[v_0][m+v_0+\frac12]}
 =\frac{\sin^2s_{m+1/2}-\sin^2(\tau_0h)}{2[v_0]\sin s_{m+1/2}}.
\]
\end{lemma}

\begin{proof}
By \eqref{eq:cos-ground}, $u_{m+1}^2/u_m^2=[m+v_0+1]/[m+v_0]$,
because $m+d_\beta+\frac12=m+2v_0$. Since $a_{m+1}=\frac12\sqrt{B_mC_{m+1}}$,
$c_m=\frac12B_mu_m^2$. The second form follows from $m+1=s_{m+1/2}/h-\tau_0$,
$m+2v_0=s_{m+1/2}/h+\tau_0$ and $\sin(a-b)\sin(a+b)=\sin^2a-\sin^2b$.
\end{proof}

Since $u_m^2=\sin s_m/[v_0]$, $c_m\approx\sin s_{m+1/2}/(2[v_0])$ and
$\epsilon_J=1-\cos\frac h2\approx h^2/8$, the form $\mathcal Q_{J^{\cos}}$ of
$\psi_m=\psi(s_m)$ is a discretization of $\frac h{2[v_0]}$ times the Legendre form
\[
 L(\psi)=\int_0^\pi\sin s\,\bigl(\psi'(s)^2+\tfrac14\psi(s)^2\bigr)\dd s ,
\]
which is $\sL$ of \cref{ss:canonical} after $s=\pi t$ and $\psi=y/\sqrt{\sin s}$.
Let $F_1(s)=F(\sin^2\frac s2)$, $F_2(s)=F_1(\pi-s)=F(\cos^2\frac s2)$ and
$G(s,t)=\frac\pi2F_1(\min(s,t))F_2(\max(s,t))$; then
$\phi_{\sin}(t)=\frac2\pi\sin(\pi t)\,G(\pi t,\pi t)$.

\begin{lemma}[Legendre form]\label{lem:legendre-form}
$(\sin s\,F_1')'=\frac14\sin s\,F_1$ on $(0,\pi)$, $F_1(0)=1$,
\begin{gather*}
 1+\tfrac14\log\sec^2\tfrac s2\le F_1(s)\le1+\tfrac1\pi\log\sec^2\tfrac s2,\qquad
 0\le F_1'(s)\le\tfrac1\pi\tan\tfrac s2,\\
 |F_1^{(j)}(s)|\le C(\pi-s)^{-j}\quad(1\le j\le3),
\end{gather*}
and $\sin s\,(F_1'F_2-F_1F_2')=\frac2\pi$. For $t\in(0,\pi)$, $\psi=G(\cdot,t)$
satisfies $\sin t\,(\psi'(t-)-\psi'(t+))=1$ and $L(\psi)=\psi(t)$.
\end{lemma}

\begin{proof}
Write $F(x)=\sum_kf_kx^k$ with $f_k=(\binom{2k}k4^{-k})^2$; since
$\binom{2k}k4^{-k}$ lies between $1/(2\sqrt k)$ and $1/\sqrt{\pi k}$,
$1/(4k)\le f_k\le1/(\pi k)$ for $k\ge1$, which gives the bounds for $F$ and
$F'$. With $x=\sin^2\frac s2$, $\mathrm dx/\mathrm ds=\frac12\sin s$ and
$\sin s\,F_1'=2x(1-x)F'(x)$, the hypergeometric equation becomes the stated
one. It gives $F_1''=-\cot s\,F_1'+\frac14F_1$ and
$F_1'''=(\frac54+\cot^2s)F_1'-\cot s\,F_1''$, hence the derivative bounds. The
Wronskian identity holds because $\sin s$ times the Wronskian is constant;
its value follows from $s\downarrow0$ and \eqref{eq:F-log}. Integration by parts
on $(0,t)$ and $(t,\pi)$ gives $L(\psi)=\psi(t)$, the boundary terms
vanishing because $\psi'=O(s)$ at $0$ and $O(\pi-s)$ at $\pi$, and the jump
of $\psi'$ at $t$ is $\frac\pi2(F_1F_2'-F_1'F_2)(t)=-1/\sin t$.
\end{proof}

\begin{proposition}[Explicit chain]\label{prop:explicit}
For $0\le i\le n-1$,
$(G_{J^{\cos}})_{ii}=N\phi_{\sin}(s_i/\pi)(1+\varepsilon_i)$ with
$|\varepsilon_i|\le C(n^{-2}\log n+(i+1)^{-2}+(n-i)^{-2})$.
\end{proposition}

\begin{proof}
By the reflection symmetry we may assume $s_i\le\pi/2$. Let
$\psi=G(\cdot,s_i)$, $\Gamma_i=\psi(s_i)$ and $\ell=1+\log(\pi/s_i)\le C\log n$.
By \cref{lem:cos}, $u_i^2\cdot\frac{2[v_0]}h\Gamma_i=N\phi_{\sin}(s_i/\pi)$, and it
remains to show $\rho_i=\frac{2[v_0]}h\Gamma_i(1+O(n^{-2}\log n+(i+1)^{-2}))$.
By \cref{lem:legendre-form}, $\ell/C\le\Gamma_i\le C\ell$; on $[0,s_i]$,
$|\psi|+|\psi''|+|\psi'''|\le C\ell$ and $|\psi'(s)|\le C\ell s$; on
$[s_i,\pi]$, $|\psi(s)|\le C(1+\log(\pi/s))$, $|\psi^{(j)}(s)|\le Cs^{-j}$
($1\le j\le3$) and $|\psi'(s)|\le C(\pi-s)$ for $s\ge\frac\pi2$. The point $s_i$ is never interior to
$[s_m,s_{m+1}]$; let $M^{(j)}_m=\max_{[s_m,s_{m+1}]}|\psi^{(j)}|$. Let
$I_0=[0,s_{1/2}]$, $I_m=[s_{m-1/2},s_{m+1/2}]$ for $1\le m\le n-2$
(length $h$, center $s_m$) and $I_{n-1}=[s_{n-3/2},\pi]$. The flux
$j=-\sin s\,\psi'$ satisfies $j(0)=j(\pi)=0$,
$j'=-\frac14\sin s\,\psi$ off $s_i$, and jumps by $1$ at $s_i$, so
with $s_{-1/2}=0$, $s_{n-1/2}=\pi$,
\begin{equation}\label{eq:balance}
 j(s_{m+1/2})-j(s_{m-1/2})+\tfrac14\int_{I_m}\sin s\,\psi\dd s=\delta_{mi}.
\end{equation}
For $0\le m\le n-2$ in \eqref{eq:sum1} and $1\le m\le n-2$ in \eqref{eq:sum2},
\begin{gather}
 h^3\sum_m\Bigl(\frac{(M'_m)^2}{\sin s_{m+1/2}}+\sin s_{m+1/2}M'_mM'''_m
 +\max\limits_{[s_m,s_{m+1}]}|(\sin s\,\psi'^2)''|\Bigr)\le C\bigl(\ell^2h^2+(i+1)^{-2}\bigr),\label{eq:sum1}\\
 h^3\sum_m|\psi(s_m)|\Bigl(|\psi(s_m)|+\max_{I_m}|(\sin s\,\psi)''|\Bigr)\le C\ell h^2\log n .\label{eq:sum2}
\end{gather}
In \eqref{eq:sum1} we split the cells $[s_m,s_{m+1}]$ into three ranges. If $s_{m+1}\le s_i$, then
$\sin s_{m+1/2}\asymp s_{m+1}$, $M'_m\le C\ell s_{m+1}$ and $M''_m+M'''_m\le C\ell$; the summand is at most
$C\ell^2s_{m+1}$, and since $h\sum_{s_{m+1}\le s_i}s_{m+1}\le\pi^2$, these cells give $C\ell^2h^2$. If $s_m\ge s_i$ and
$s_{m+1/2}\le\frac{3\pi}4$, then $\sin s_{m+1/2}\asymp s_m$ and $M^{(j)}_m\le Cs_m^{-j}$; the summand is at most $Cs_m^{-3}$,
and $h^3\sum_{m\ge i}s_m^{-3}=\sum_{m\ge i}(m+v_0)^{-3}\le C(i+1)^{-2}$. If $s_{m+1/2}>\frac{3\pi}4$, then
$M'_m\le C(\pi-s_m)$, $M''_m+M'''_m\le C$ and $\pi-s_m\le2(\pi-s_{m+1/2})\le\pi\sin s_{m+1/2}$, because
$\pi-s_{m+1/2}\ge(v_0+\frac12)h\ge\frac h2$; the summand is at most $C$, and these at most $n$ cells give $Ch^2$.
In \eqref{eq:sum2}, if $m<i$, then $I_m\subset[0,s_i]$ and the summand is at most $C\ell^2$; as $ih\le\pi$
and $\ell\le C\log n$, these give $C\ell^2h^2\le C\ell h^2\log n$. If $m\ge i$, then $s\ge s_m/2$ on $I_m$, so there $|(\sin s\,\psi)''|\le C/s_m$
(on $[0,s_i]$ it is at most $C\ell\le C/s_i$), and $|\psi(s_m)|\le C\ell$; the summand is at most
$C\ell(\log n+s_m^{-1})$, and $h\sum_ms_m^{-1}\le C\log n$. The end cells $I_0$ and $I_{n-1}$ have
length $(v_0+\frac12)h$, and on them $\int\sin s\dd s\le Ch^2$, $|\psi|\le C\ell$, $u_m^2=1$ and $\epsilon_{J^{\cos}}\asymp h^2$; they
enter only through $r_0$, $r_{n-1}$, $g_0$ and $g_{n-1}$ below.

\emph{Lower bound.} Take $\psi_m=\psi(s_m)$ in \eqref{eq:dirichlet}, write
$\mathcal Q=\mathcal Q_{J^{\cos}}$, $\epsilon=\epsilon_{J^{\cos}}=1-\cos\frac h2$, $\Delta\psi_m=\psi_{m+1}-\psi_m$.
Summation by parts and \eqref{eq:balance} give
\begin{gather*}
 \mathcal Q(\psi_\cdot)-\frac h{2[v_0]}\Gamma_i=\sum_m\psi_mr_m+\sum_mf_m\Delta\psi_m,\\
 f_m=c_m\Delta\psi_m-\frac{h\sin s_{m+1/2}}{2[v_0]}\psi'(s_{m+1/2}),\qquad
 r_m=\epsilon u_m^2\psi_m-\frac h{8[v_0]}\int_{I_m}\sin s\,\psi\dd s .
\end{gather*}
Taylor's formula at $s_{m+1/2}$ and $\frac{\sin s_{m+1/2}}{2[v_0]}-c_m=\frac{\sin^2(\tau_0h)}{2[v_0]\sin s_{m+1/2}}$
give $2[v_0]|f_m|\le\tau_0^2h^3M'_m/\sin s_{m+1/2}+\frac{h^3}{24}\sin s_{m+1/2}M'''_m$. Next,
$\epsilon u_m^2=2\sin^2\frac h4\sin s_m/[v_0]$ with $|2\sin^2\frac h4-\frac{h^2}8|\le\frac{h^4}{384}$,
and the midpoint rule on $I_m$ gives
$[v_0]|r_m|\le h^4(|\psi(s_m)|+\max_{I_m}|(\sin s\,\psi)''|)+h^3\delta_{mi}$ for
$1\le m\le n-2$ (the last term from the jump of $(\sin s\,\psi)'$ at $s_i$),
and $|r_m|\le Ch^2\max_{I_m}|\psi|$ for $m\in\{0,n-1\}$. With
$|\Delta\psi_m|\le hM'_m$, \eqref{eq:sum1} and \eqref{eq:sum2},
$|\mathcal Q(\psi_\cdot)-\frac h{2[v_0]}\Gamma_i|\le\frac h{2[v_0]}C(\ell h^2\log n+(i+1)^{-2})$, and
$\rho_i\ge\Gamma_i^2/\mathcal Q(\psi_\cdot)$ gives the lower bound.

\emph{Upper bound.} Take $j_m=j(s_{m+1/2})$ and
$g_m=\frac14\int_{I_m}\sin s\,\psi\dd s$ in \eqref{eq:thomson}; they are
admissible by \eqref{eq:balance}. Since
$x_m=\sin^2(\tau_0h)/\sin^2s_{m+1/2}\le\sin^2(|\tau_0|h)/\sin^2((v_0+\frac12)h)\le1-1/C$,
\begin{multline*}
 \frac h{2[v_0]}\frac{j_m^2}{c_m}=\frac{h\sin s_{m+1/2}\psi'(s_{m+1/2})^2}{1-x_m}
 \le\int_{s_m}^{s_{m+1}}\sin s\,\psi'^2\dd s\\
 +\frac{h^3}{24}\max_{[s_m,s_{m+1}]}|(\sin s\,\psi'^2)''|+C\tau_0^2h^3\frac{(M'_m)^2}{\sin s_{m+1/2}}.
\end{multline*}
By Cauchy's inequality $g_m^2\le\frac1{16}\int_{I_m}\sin s\dd s\int_{I_m}\sin s\,\psi^2\dd s$, and for
$1\le m\le n-2$, $\int_{I_m}\sin s\dd s=2\sin s_m\sin\frac h2$, so
$\frac h{2[v_0]}g_m^2/(\epsilon u_m^2)\le\frac14\int_{I_m}\sin s\,\psi^2\dd s$; the two end cells
contribute $O(h^2\ell^2)$. Summing, with \eqref{eq:sum1} and
$L(\psi)=\Gamma_i$, gives
$\rho_i\le\frac{2[v_0]}h(\Gamma_i+C(\ell^2h^2+(i+1)^{-2}))$.
\end{proof}

\begin{corollary}\label{cor:comparison-energy}
For $n\ge2$, $E_n(J^0)=\csin N^3+O(n\log n)$.
\end{corollary}

\begin{proof}
The points $s_i/\pi=(i+v_0)/N$ are $1/N$ apart and symmetric about $\frac12$. By
\cref{lem:legendre-form}, $\phi_{\sin}(t)\le Ct\log(e/t)$ and
$|(\phi_{\sin}^2)''(t)|\le C\log^2(e/t)$ for $0<t\le\frac12$. The cells of length $1/N$ centered at $s_i/\pi$,
$1\le i\le n-2$, tile $[a,1-a]$ with $a=(v_0+\frac12)/N$. For $i\le\frac{n-1}2$, $t\ge(i+1)/(4N)$ on the cell of $i$, so the
midpoint rule there has error at most $CN^{-3}\log^2(eN/(i+1))$; summing,
$\sum_{i=1}^{n-2}\phi_{\sin}(s_i/\pi)^2=N\int_a^{1-a}\phi_{\sin}^2+O(N^{-1})$. The terms
$i\in\{0,n-1\}$ and $N\int_0^a\phi_{\sin}^2$ are $O(N^{-2}\log^2N)$. Hence
$\sum_i\phi_{\sin}(s_i/\pi)^2=N\csin+O(N^{-1})$, and
$\sum_i\phi_{\sin}(s_i/\pi)^2|\varepsilon_i|\le Cn^{-1}\log n$. Since $E_n(J^0)=(1-\epsilon_N)^{-2}N^2\sum_i\phi_{\sin}(s_i/\pi)^2(1+\varepsilon_i)^2$, the claim follows.
\end{proof}

\subsection{Nodes and polynomial bounds}\label{ss:nodes}

The zeros satisfy, as in~\cite[Proposition~A.1]{PTJac} (compare~\cite[Theorem~1.1]{BG88} for $|\beta|\le\frac12$),
\begin{gather}
 n^2|z_k-z_k^0|\le\frac C{\kappa_k},\label{eq:node-error}\\
 |z_k-z_l|,\ |z_k^0-z_l^0|\asymp\frac{|k-l|\min(k+l,\,2n+2-k-l)}{n^2}\quad(k\ne l),\label{eq:node-gap}
\end{gather}
and, for $z_k^0\ge\frac14$, the sharper bound
\begin{equation}\label{eq:node-fine}
 |z_k-z_k^0|\le Ckn^{-5}.
\end{equation}
In the notation of the proof of \cref{lem:zeros},
$\Phi'=N+\frac V{2N}+\frac V{2N}\cos2\Phi$ and $\frac1{2N}\int_0^\vartheta V=\frac{c_\beta}{4N}\tan\frac\vartheta2$.
Regarding
$\chi=V/\Phi'$ as a function of $\Phi$,
$\Phi(\vartheta)-N\vartheta-\frac{c_\beta}{4N}\tan\frac\vartheta2=\frac1{2N}\int_0^{\Phi(\vartheta)}\chi\cos2\Phi\dd\Phi$.
For $\pi-\vartheta\ge D_0/N$ with a large constant $D_0$, $N/2\le\Phi'\le2N$,
$\chi=O(N^{-1}(\pi-\vartheta)^{-2})$ and $\partial_\Phi\chi=O(N^{-2}(\pi-\vartheta)^{-3})$; one
integration by parts gives the remainder $O((N(\pi-\vartheta))^{-2})$. At
$\Phi(\vartheta_k)=(k-\frac12)\pi$, with \cref{lem:zeros} to replace $\tan\frac{\vartheta_k}2$
by $\tan\frac{\vartheta_k^0}2$, this yields
$\vartheta_k=\vartheta_k^0-\frac{c_\beta}{4N^2}\tan\frac{\vartheta_k^0}2+O(N^{-3}(\pi-\vartheta_k)^{-2})$, and since
$\sin x\tan\frac x2=1-\cos x$, $|z_k-z_k^0|\le CN^{-3}(\pi-\vartheta_k)^{-1}$, which is
\eqref{eq:node-error} for $N(\pi-\vartheta_k)\ge2D_0$. On $[0,\frac\pi2]$, where $z\ge0$, the
derivatives satisfy $\partial_\Phi^j\chi=O(N^{-1-j})$; two integrations by
parts leave boundary terms $\frac1{4N}\chi\sin2\Phi$, which vanish at $0$ and at
$\Phi(\vartheta_k)$, and $O(N^{-3})$ terms, so $\vartheta_k=\vartheta_k^0-\frac{c_\beta}{4N^2}\tan\frac{\vartheta_k^0}2+O(N^{-4})$
and, by Taylor's formula, \eqref{eq:node-fine}. By \cref{lem:zeros} and $\tan\frac\vartheta2\le2/(\pi-\vartheta)$,
$|\vartheta_k-\vartheta_k^0|\le|c_\beta|/(N^2(\pi-\vartheta_k))$; by \eqref{eq:far-edge},
$\pi-\vartheta_k\ge\pi-\vartheta_n\ge c/N$; and
$\pi-\vartheta_k^0=(\kappa_k+2v_0-\frac32)h\ge\frac14\kappa_kh$ for $k>\frac n2$. Hence
$|\vartheta_k-\vartheta_k^0|\le C/N$ for all $k$, and
\begin{equation}\label{eq:far-angles}
 \pi-\vartheta_k\asymp\pi-\vartheta_k^0\asymp \kappa_k/N\qquad(k>\tfrac n2),\qquad
 \vartheta_k\asymp\vartheta_k^0\asymp k/N\qquad(k\le\tfrac n2),
\end{equation}
the second relation because $|\vartheta_k-\vartheta_k^0|\le C/N$ and $\tan\frac\vartheta2\le\vartheta$ on $[0,\frac{2\pi}3]$. At most $C$
nodes satisfy $N(\pi-\vartheta_k)<2D_0$; for them $z_k$ and $z_k^0$ lie within
$C/n^2$ of $-1$, which is \eqref{eq:node-error}. Consecutive angles differ by at
most $h+C/N$. They differ by at least $1/(CN)$: on an interval between two
consecutive zeros, $\pi-\vartheta\ge c/N$ by \eqref{eq:far-edge}, so the coefficient $N^2+V$ of
the equation for $u$ in the proof of \cref{lem:zeros} is at most $N^2+\frac{\pi^2c_\beta^+}{4(\pi-\vartheta)^2}\le C N^2$, and by
Sturm comparison with $\sin(\sqrt{C}N\vartheta)$ consecutive zeros of $u$ are at
least $\pi/(\sqrt CN)$ apart. With
$|\cos\vartheta_k-\cos\vartheta_l|=2\sin\frac{\vartheta_k+\vartheta_l}2\sin\frac{|\vartheta_k-\vartheta_l|}2$
and \eqref{eq:far-angles} this gives \eqref{eq:node-gap}; for the nodes
$z_k^0$ it is immediate.

\emph{Cosine chains.} In the rest of this subsection
$(\gamma,d)\in\{(\frac12,d_\beta),(d_\beta,\frac12)\}$; both chains have $N=n-1+2v_0$. Let
$p_m$, $a_m$, $b_m$ be the orthonormal polynomials, couplings and diagonal of
$J^{\cos}(n,\gamma,d)$, and let $u_m=p_m(\cos(\gamma h))$; for
$\gamma=\frac12$ these are the objects of \cref{lem:cos}.

\begin{lemma}[Cosine chains]\label{lem:cos-chains}
For $1\le m\le\frac n2+2$, $a_m\ge1/C$ and $|a_m-\frac12|+|b_m|\le C/m^2$; for
$0\le m\le\frac n2+2$, $u_m\asymp(m+1)^\gamma$ and $|u_{m+1}/u_m-1|\le C/(m+1)$.
\end{lemma}

\begin{proof}
As in~\cite[Appendix~B.3]{PTJac}: for $1\le m\le\frac n2+2$ and $0\le s\le\gamma+d+1$ the angles
$(m+s)h$ lie in $[(m+v)h/C,\frac{2\pi}3]$, and Taylor's formula for $\log\sin$ at $(m+v)h$, with
the shifts in $B_m$ and $C_m$ summing to $\gamma$ and $-\gamma$, gives $\log B_m=x_m+O(m^{-2})$
and $\log C_m=-x_m+O(m^{-2})$, $x_m=\gamma h\cot((m+v)h)=O(1/m)$. Since
$x_m-x_{m+1}=O(m^{-2})$ and $\cosh x_m=1+O(m^{-2})$, $a_{m+1}=\frac12\sqrt{B_mC_{m+1}}=\frac12+O(m^{-2})$
and $b_m=\cos(\gamma h)-\frac12(B_m+C_m)=O(m^{-2})$; the finitely many remaining couplings are
ratios of sines of bounded multiples of $h$. By \eqref{eq:cos-ground},
$u_m^2=\frac{[m+v]}{[v]}\prod_{j<m}\frac{[j+\gamma+\frac12][j+2v]}{[j+1][j+d+\frac12]}$; replacing each
$[t]$ by $th$ changes the $j$-th factor by $1+O((j+1)h^2)$, as $(\log\frac{\sin x}x)'=O(x)$ and its arguments differ by $O(1)$, hence the product by $e^{O(m^2h^2)}=O(1)$, and the resulting ratio of gamma
functions is asymptotic to $(m+1)^{2\gamma-1}$. Hence $u_m^2\asymp(m+1)^{2\gamma}$, and each factor
of \eqref{eq:cos-ground} is $1+O(1/(m+1))$.
\end{proof}

Subtracting the recursions for $p_m(z)$ and $u_m$ and summing their discrete
Wronskian gives, for both chains,
\begin{equation}\label{eq:finite-volt}
 \frac{p_m(z)}{u_m}=1+(z-\cos(\gamma h))\sum_{l=0}^{m-1}\frac1{a_{l+1}u_lu_{l+1}}\sum_{j=0}^lu_jp_j(z).
\end{equation}

\begin{lemma}[Envelope]\label{lem:envelope}
Let $\Sigma=\{\vartheta\in\C:|\Re\vartheta|\le\frac34\pi+\frac2n,\ |\Im\vartheta|\le\frac2n\}$. For
$0\le m\le\frac n2+1$ and $\vartheta\in\Sigma$,
\begin{equation}\label{eq:finite-envelope}
 |p_m(\cos\vartheta)|\le C\min\{(m+1)^\gamma,|\vartheta|^{-\gamma}\},
\end{equation}
and for real $\vartheta\in[0,\frac34\pi]$,
$|\partial_\vartheta p_m(\cos\vartheta)|\le Cn(\vartheta+\frac1n)^{-\gamma}$.
\end{lemma}

\begin{proof}
This is the argument of~\cite[Lemma~B.9]{PTJac}. \emph{Small $(m+1)|\vartheta|$.} If
$|z-\cos(\gamma h)|(m+1)^2\le B$ and $l<m\le\frac n2+2$, then \eqref{eq:finite-volt} and
\cref{lem:cos-chains}, with $\sum_{j\le l}u_j^2\le C(l+1)^{2\gamma+1}$ and
$a_{l+1}u_lu_{l+1}\ge(l+1)^{2\gamma}/C$, give
$|p_{l+1}/u_{l+1}-p_l/u_l|\le C|z-\cos(\gamma h)|(l+1)\max_{j\le l}|p_j/u_j|$; hence
$|p_j(z)|\le C_Bu_j$ for $j\le m$ and $|p_{j+1}(z)-p_j(z)|\le C_B(j+1)^{\gamma-1}$ for $j<m$. For
$z=\cos\vartheta$, $\vartheta\in\Sigma$, $|z-\cos(\gamma h)|\le C(|\vartheta|+h)^2$, which gives
\eqref{eq:finite-envelope} when $|\vartheta|\le8/n$ or $(m+1)|\vartheta|\le2$.

\emph{Large $(m+1)|\vartheta|$.} Then $|\sin\vartheta|\ge|\vartheta|/C$ and $m\ge m_0=\lfloor1/|\vartheta|\rfloor$.
By \cref{lem:cos-chains}, $p_{j+1}=2zp_j-p_{j-1}+r_j$ with $|r_j|\le C(j+1)^{-2}(|p_j|+|p_{j-1}|)$.
The sequences $h_j^\pm=p_{j+1}-e^{\pm i\vartheta}p_j$ satisfy $h_j^\pm=e^{\mp i\vartheta}h_{j-1}^\pm+r_j$ and
$p_j=(h_j^--h_j^+)/(2i\sin\vartheta)=h_{j-1}^++e^{i\vartheta}p_{j-1}$, so $\alpha_j=|h_j^+|+|h_j^-|$ satisfies
$\alpha_j\le(e^{|\Im\vartheta|}+C(j+1)^{-2}|\vartheta|^{-1})\alpha_{j-1}$, and $\alpha_m\le C\alpha_{m_0}$ because
$m|\Im\vartheta|\le2$ and $(m_0+1)|\vartheta|\ge1$. The first case gives
$\alpha_{m_0}\le C|\vartheta|^{1-\gamma}$, so $|p_m(z)|\le C\alpha_m/|\vartheta|\le C|\vartheta|^{-\gamma}$.

\emph{Derivative.} For real $\vartheta_0\in[0,\frac34\pi]$ the disc $|\vartheta-\vartheta_0|\le\frac1n$ lies in
$\Sigma$, where the right side of \eqref{eq:finite-envelope} is at most $C(\vartheta_0+\frac1n)^{-\gamma}$;
Cauchy's formula gives the bound.
\end{proof}

Let $\mathfrak w_k^0$ be the spectral weights of $J^{\cos}$ at vertex $0$, which are also
those of $J^0$. By \eqref{eq:finite-weights}, the spectral weights of $J_n^*$ are
$c_WW_k$ with $W_k=\mathfrak w_k^0\theta_k$,
$\theta_k=\prod_{l\ne k}|z_k^0-z_l^0|/|z_k-z_l|$ and $c_W=1/\sum_lW_l$, and
\eqref{eq:node-error}, \eqref{eq:node-gap} give
\begin{equation}\label{eq:weight-ratio}
 |\log\theta_k|\le C\frac{\log(2+\kappa_k)}{\kappa_k^2}:
\end{equation}
the logarithm of one factor is at most
$C(\kappa_k^{-1}+\kappa_l^{-1})/(|k-l|\min(k+l,2n+2-k-l))$, and the sum is split over
$\kappa_l<\kappa_k/2$, $\kappa_k/2\le \kappa_l\le2\kappa_k$, $\kappa_l>2\kappa_k$ on the same half, the other half
contributing $O(1/(n\kappa_k)+n^{-2}\log n)$.

\begin{lemma}[Spectral weights]\label{lem:cos-weights}
With $\nu_k=n^{-1}(k/n)\bigl((n+1-k)/n\bigr)^{2d_\beta}$,
\begin{equation}\label{eq:weight-bounds}
 \mathfrak w_k^0\asymp\nu_k,\qquad c_WW_k\asymp\nu_k .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:finite-weights}, $c_WW_k=|P_n'(z_k)|^{-1}/\sum_l|P_n'(z_l)|^{-1}$ for $P_n=P_n^{(-1/2,\beta)}$.
In~\cite[Theorem~8.9.1, p.~238]{Sz75}
with the exponents $(-\frac12,\beta)$, (8.9.1) gives $k\le\frac n2+C$ if $z_k\ge0$ and $k\ge\frac n2-C$ if
$z_k\le0$, and (8.9.2) gives $|P_n'(z_k)|\asymp n^{3/2}k^{-1}$ if $z_k\ge0$. The same theorem for
$P_n^{(\beta,-1/2)}(x)=(-1)^nP_n(-x)$~\cite[(4.1.3), p.~59]{Sz75}, whose $(n+1-k)$-th zero is
$-z_k$, gives $|P_n'(z_k)|\asymp n^{\beta+2}(n+1-k)^{-\beta-3/2}$ if $z_k\le0$. Since
$2d_\beta=\beta+\frac32$, $|P_n'(z_k)|^{-1}\asymp n^{1/2}\nu_k$ for all $k$, and
$\sum_l\nu_l\asymp1$. By \eqref{eq:weight-ratio}, $\theta_k\asymp1$, so
$c_W=1/\sum_l\mathfrak w_l^0\theta_l\asymp1$ and $\mathfrak w_k^0=W_k/\theta_k\asymp\nu_k$.
\end{proof}

From now on $p_m$ and $q_m$ are the orthonormal polynomials of $J^{\cos}$ and
of $J^{\cos}(n,d_\beta,\frac12)$, and $p_m^0(x)=p_m((x-\epsilon_N)/(1-\epsilon_N))$ those of $J^0$, whose spectral measure is $\mu^0=\sum_k\mathfrak w_k^0\delta_{z_k^0}$.

\begin{lemma}[Polynomial bounds]\label{lem:finite-all}
For $0\le m\le\frac n2+1$, every $k$, and every $x$ between $z_k^0$ and $z_k$,
\begin{equation}\label{eq:finite-all}
 \sqrt{n\mathfrak w_k^0}\,|p_m^0(x)|\le C,\qquad \sqrt{n\mathfrak w_k^0}\,|p_m^{0\prime}(x)|\le Cn^2/\kappa_k .
\end{equation}
\end{lemma}

\begin{proof}
Let $z=(x-\epsilon_N)/(1-\epsilon_N)$, so that $p_m^0(x)=p_m(z)$ and $p_m^{0\prime}(x)=p_m'(z)/(1-\epsilon_N)$.
Fix a constant $k_0$. If $k\le k_0$, then by \eqref{eq:far-angles} and
\eqref{eq:node-error} the disc of radius $n^{-2}$ about $z$ lies within $C/n^2$ of
$\cos\frac h2$; if $k>n-k_0$, the disc of radius $n^{-2}$ about $-z$ lies within
$C/n^2$ of $\cos(d_\beta h)$. The first case of the proof of \cref{lem:envelope}, for
$p_m$ and for $q_m$ respectively, bounds the polynomial by $Cn^\gamma$ on this disc, Cauchy's formula bounds its derivative by
$Cn^{2+\gamma}$, and $\mathfrak w_k^0\asymp n^{-1-2\gamma}$ by \eqref{eq:weight-bounds}. If $\kappa_k>k_0$,
then $|z-\cos\vartheta_k^0|\le C/(n^2\kappa_k)$ by \eqref{eq:node-error}, while
$1\mp\cos\vartheta_k^0\asymp \kappa_k^2/n^2$; for $k_0$ large the angle $\vartheta$ of $z$ (for
$k\le\frac n2$), or the angle $\vartheta$ of $-z$ (for $k>\frac n2$), satisfies
$\vartheta\asymp \kappa_k/n$. \Cref{lem:envelope} with $\gamma=\frac12$, respectively with
$\gamma=d_\beta$ and $p_m(z)=(-1)^mq_m(-z)$, gives $|p_m(z)|\le C(\kappa_k/n)^{-\gamma}$ and
$|p_m'(z)|=|\partial_\vartheta p_m|/\sin\vartheta\le Cn(\kappa_k/n)^{-\gamma-1}$, and
\eqref{eq:weight-bounds} gives $n\mathfrak w_k^0\asymp(\kappa_k/n)^{2\gamma}$.
\end{proof}

\subsection{Sampling and orthogonalization}

\begin{lemma}[Sampling]\label{lem:sampling}
For every polynomial $f$ of degree at most $\frac n2+1$,
\[
 \sum_k\mathfrak w_k^0|f(z_k^0)|^2\le C\sum_lW_l|f(z_l)|^2 .
\]
\end{lemma}

\begin{proof}
Let $m=\lfloor n/2\rfloor+1$ and $T(t)=f((1-\epsilon_N)\cos t+\epsilon_N)$, so that
$T(\vartheta_k^0)=f(z_k^0)$. For a $2\pi$-periodic weight $U$ let
$U_j(t)=j\int_{t-1/j}^{t+1/j}U$. If $U=|\sin\frac t2|^a|\cos\frac t2|^b$ with
$a,b>-1$, then $U$ is doubling~\cite[(2.3), p.~38]{MT00} and, since
$\int_{|u-t|\le\delta}|u|^a\dd u\asymp\delta(|t|+\delta)^a$,
\begin{equation}\label{eq:jacobi-average}
 U_j(t)\asymp(|t|+j^{-1})^a(\pi-|t|+j^{-1})^b\qquad(|t|\le\pi,\ j\ge2).
\end{equation}

\emph{Cosine nodes.} For $Y=|\sin\frac t2|\,|\cos\frac t2|^{2d_\beta}$, \eqref{eq:jacobi-average} and
\eqref{eq:weight-bounds} give $\mathfrak w_k^0\le Cm^{-1}Y_m(\vartheta_k^0)$, and the angles
$\vartheta_k^0$ are $h\ge1/(2m)$ apart. Fix $B$, depending only on $\beta$, such that
$x=(1-\epsilon_N)\cos t+\epsilon_N$ satisfies $1+x\asymp1+\cos t\ge n^{-2}$ for $|t|\le\pi-B/m$.
The Marcinkiewicz inequality~\cite[Theorem~4.2, p.~46]{MT00}, the Remez
inequality~\cite[Theorem~5.3, p.~51]{MT00} for the interval $|t-\pi|<B/m$, and
$Y(t)\dd t=2^{-d_\beta-1/2}(1+\cos t)^{d_\beta-1/2}|\mathrm d\cos t|$ give
\[
 \sum_k\mathfrak w_k^0|f(z_k^0)|^2\le C\int_{-\pi}^{\pi}|T|^2Y
 \le C\int_{|t|\le\pi-B/m}|T|^2Y\le C\int_{-1+n^{-2}}^1|f(x)|^2(1+x)^{d_\beta-\frac12}\dd x .
\]

\emph{Jacobi nodes.} Fix an integer $r\ge1$ with $r>\beta-\frac12$, and let
$U=|\sin\frac t2|^{1/r}|\cos\frac t2|^{(1/2-\beta)/r}$ and $j=\lfloor n/(4r)\rfloor$.
By~\cite[Lemma~3.2, (3.4), p.~41]{MT00} with $p=1$, a nonnegative trigonometric polynomial of
degree at most $j$ is $\asymp U_j$; since $U$ is even, so is $U_j$, and the even part of that
polynomial has the same property and equals $q(\cos t)$ for a polynomial $q\ge0$ of degree at most $j$. By
\eqref{eq:jacobi-average}, $Q=q^r$, of degree at most $\frac n4$, satisfies
$Q(\cos t)\asymp(|t|+n^{-1})(\pi-|t|+n^{-1})^{1/2-\beta}$; so, with
$w(x)=(1-x)^{-1/2}(1+x)^\beta$, $Qw\ge C^{-1}(1+x)^{d_\beta-1/2}$ for $1+x\ge n^{-2}$. The
Gauss--Jacobi quadrature for $w$ with nodes $z_l$ and Christoffel numbers
$\lambda_l$~\cite[Theorem~3.4.1, p.~47]{Sz75} is exact for $|f|^2Q$, of degree at most $2n-1$, so
\[
 \int_{-1+n^{-2}}^1|f|^2(1+x)^{d_\beta-\frac12}\dd x\le C\int_{-1}^1|f|^2Qw\dd x
 =C\sum_l\lambda_lQ(z_l)|f(z_l)|^2 .
\]
By~\cite[(15.3.1), p.~352]{Sz75}, $\lambda_l\asymp(1-z_l^2)^{-1}|P_n^{(-1/2,\beta)\prime}(z_l)|^{-2}$,
which by the proof of \cref{lem:cos-weights} and \eqref{eq:far-angles} is
$\asymp n^5\nu_l^2(l(n+1-l))^{-2}$; also $Q(z_l)\asymp(l/n)((n+1-l)/n)^{1/2-\beta}$, so
$\lambda_lQ(z_l)\asymp\nu_l\asymp W_l$.
\end{proof}

\emph{Orthogonalization.} For $0\le i,j\le\frac n2+1$ let
$X_{ij}=\sum_kW_kp_i^0(z_k)p_j^0(z_k)-\delta_{ij}$; with the subscript $<$ for the
indices $0,\dots,i-1$, let $M_i=I+X_{<,<}$, the Gram matrix of $p_0^0,\dots,p_{i-1}^0$
for the weights $W_k$. The $W$-orthogonal projection of $p_i^0$ onto the span of
$p_0^0,\dots,p_{i-1}^0$ is $X_{i,<}M_i^{-1}p_<^0$, so the orthonormal polynomials of
$\sum_kW_k\delta_{z_k}$ with positive leading coefficients are
\[
 P_i^*=\sigma_i^{-1/2}\bigl(p_i^0-X_{i,<}M_i^{-1}p_<^0\bigr),\qquad
 \sigma_i=1+X_{ii}-X_{i,<}M_i^{-1}X_{<,i}.
\]

\begin{lemma}[Orthogonalization]\label{lem:orthogonalization}
For $0\le i,j\le\frac n2+1$: $|X_{ij}|\le C/n$; $M_i\ge C^{-1}I$; the row
$X_{i,<}M_i^{-1}$ has $\ell^1$ norm at most $C$; and $|\sigma_i-1|\le C/n$. Consequently,
$c_W=1+O(n^{-1})$, and the orthonormal polynomials
$p_j^*=c_W^{-1/2}P_j^*$ of the spectral measure $\mu^*=c_W\sum_kW_k\delta_{z_k}$ of $J_n^*$
satisfy, for $0\le j\le\frac n2+1$ and $x$ between $z_k^0$ and $z_k$,
\begin{itemize}[leftmargin=2.6em]
\item[(a)] $\sqrt{n\mathfrak w_k^0}\,(|p_j^0(x)|+|p_j^*(x)|)\le C$ and
$\sqrt{n\mathfrak w_k^0}\,(|p_j^{0\prime}(x)|+|p_j^{*\prime}(x)|)\le Cn^2/\kappa_k$;
\item[(b)] $u_j^0:=p_j^0(z_1^0)$ satisfies $(u_j^0)^2\asymp j+1$, and $u_j^*:=p_j^*(z_1)\le C\sqrt{j+1}$.
\end{itemize}
\end{lemma}

\begin{proof}
Since $\sum_k\mathfrak w_k^0p_i^0p_j^0(z_k^0)=\delta_{ij}$, the $k$-th term of $X_{ij}$ is
$\mathfrak w_k^0(\theta_k-1)p_i^0p_j^0(z_k)+\mathfrak w_k^0(p_i^0p_j^0(z_k)-p_i^0p_j^0(z_k^0))$; by
\eqref{eq:finite-all}, \eqref{eq:weight-ratio} and \eqref{eq:node-error} it is at most
$C\log(2+\kappa_k)/(n\kappa_k^2)+C(n/\kappa_k)(n^2\kappa_k)^{-1}$, and the sum over $k$ is at most $C/n$.
For $c\in\R^i$ and $f=\sum_{j<i}c_jp_j^0$, $c^\top M_ic=\sum_kW_kf(z_k)^2$ and
$|c|^2=\sum_k\mathfrak w_k^0f(z_k^0)^2$, so \cref{lem:sampling} gives $M_i\ge C^{-1}I$. Then
$\nrm{X_{i,<}}_2\le\sqrt i\,C/n\le C/\sqrt n$, the $\ell^1$ norm of $X_{i,<}M_i^{-1}$ is at
most $\sqrt i\,\nrm{M_i^{-1}}\nrm{X_{i,<}}_2\le C$, and
$|\sigma_i-1|\le|X_{ii}|+\nrm{M_i^{-1}}\nrm{X_{i,<}}_2^2\le C/n$. The same bound on the terms
of $\theta_k-1$ gives $c_W=1+O(n^{-1})$. Item (a) for $p_j^0$ is \eqref{eq:finite-all}; for
$p_j^*$ it follows from the formula for $P_j^*$, the $\ell^1$ bound and \eqref{eq:finite-all}
for $p_0^0,\dots,p_j^0$. In (b), $u_j^0=u_j$ of
\cref{lem:cos}; and $|p_l^0(z_1)-p_l^0(z_1^0)|\le|z_1-z_1^0|\max|p_l^{0\prime}|\le Cn^{-5}n^{5/2}$ by
\eqref{eq:node-fine} and \eqref{eq:finite-all} with $\mathfrak w_1^0\asymp n^{-2}$, so
$|p_l^0(z_1)|\le C\sqrt{l+1}$, and the formula for $P_j^*$ with the $\ell^1$ bound gives the
bound for $u_j^*$.
\end{proof}

\subsection{Transfer to the Jacobi nodes}

Put $\epsilon_k=z_k-z_k^0$, $A_{1/4}=\{k:z_k^0\ge\frac14\}$,
$A_{1/2}=\{k:z_k^0\ge\frac12\}$; by \eqref{eq:node-fine},
$|\epsilon_k|\le Ckn^{-5}$ on $A_{1/4}$. For $x\ge\frac38$ let
$\Pi(x)=\prod_{l\notin A_{1/4}}(x-z_l^0)/(x-z_l)$; fix a smooth
$\eta$ with $0\le\eta\le1$, $\eta=0$ on $(-\infty,\frac38]$, $\eta=1$ on
$[\frac12,\infty)$, and put $\Pi_\eta=1+\eta(\Pi-1)$ on $(-\infty,1]$ and
$t_k=\theta_k/\Pi_\eta(z_k^0)$, so that $c_WW_k=c_W\mathfrak w_k^0\Pi_\eta(z_k^0)t_k$.

\begin{lemma}[Weights]\label{lem:weights}
$|\Pi_\eta-1|+|\Pi_\eta'|+|\Pi_\eta''|\le Cn^{-2}(1+\log n)$ on $(-\infty,1]$;
$|t_k-1|\le Cn^{-3}(1+\log n)$ for $k\in A_{1/2}$; and
$|t_k-1|\le C(\kappa_k^{-2}\log(2+\kappa_k)+n^{-2}(1+\log n))$ for all $k$.
\end{lemma}

\begin{proof}
For $l\notin A_{1/4}$ and $x\ge\frac38$, $x-z_l\ge\frac1{10}$, and
$\log(x-z_l^0)-\log(x-z_l)$ and its first two derivatives are bounded by
$C|\epsilon_l|$; summing $|\epsilon_l|\le C/(n^2\kappa_l)$ gives the first claim. For
$k\in A_{1/2}$ and $l\in A_{1/4}\setminus\{k\}$,
$|\epsilon_k-\epsilon_l|/|z_k^0-z_l^0|\le C(k+l)n^{-5}/(|k-l|(k+l)n^{-2})=C/(n^3|k-l|)$,
which sums to $O(n^{-3}\log n)$ in the logarithm of $\theta_k$. For
$l\notin A_{1/4}$ write
$\frac{|z_k^0-z_l^0|}{|z_k-z_l|}=\frac{z_k^0-z_l^0}{z_k^0-z_l}\cdot\frac{z_k^0-z_l}{z_k-z_l}$; the first
factors multiply to $\Pi(z_k^0)=\Pi_\eta(z_k^0)$, and the logarithm of each
second factor is at most $C|\epsilon_k|$, in total $O(n^{-3})$. The third claim
follows from \eqref{eq:weight-ratio} and the first.
\end{proof}

Let $\mu$ be a probability measure with compact support in $(-\infty,1]$ ($z_n^0<-1$ is possible) with orthonormal polynomials
$p_j$ and couplings $a_j$, $y\in[-1,1]$, and
$K_m(x,y)=\sum_{j<m}p_j(x)p_j(y)$. By the reproducing property, the
Christoffel function
$\Lambda_m(y)=\min\{\int|R|^2\dd\mu:\deg R<m,\ R(y)=1\}$ equals $1/K_m(y,y)$
and is attained at $R_y=\Lambda_m(y)K_m(\cdot,y)$~\cite[Theorem~9.2, (9.6)--(9.7)]{Sim08} with $n=m-1$
(the proof there holds for every $\mu$ with at least $m$ support points), and the minimum of
$\int|R|^2\dd\mu$ over monic $R$ of degree $m$ is $Z_m(\mu)=(a_1\cdots a_m)^2$. The
Christoffel--Darboux formula~\cite[(3.1)]{Sim08} with $n=m-1$,
$(x-y)K_m(x,y)=a_m(p_m(x)p_{m-1}(y)-p_{m-1}(x)p_m(y))$, gives
$\int(x-y)R_y^2\dd\mu=-\Lambda_m(y)^2a_mp_m(y)p_{m-1}(y)$ and
$\int(x-y)^2R_y^2\dd\mu=\Lambda_m(y)^2a_m^2(p_m(y)^2+p_{m-1}(y)^2)$, so Taylor's
formula at $y$ gives, for $H\in C^2(-\infty,1]$,
\begin{multline}\label{eq:cd-taylor}
 \Bigl|\int HR_y^2\dd\mu-H(y)\Lambda_m(y)\Bigr|\\
 \le\Lambda_m(y)^2a_m\Bigl(|H'(y)p_m(y)p_{m-1}(y)|+\tfrac12\nrm{H''}_\infty a_m\bigl(p_m(y)^2+p_{m-1}(y)^2\bigr)\Bigr).
\end{multline}

\begin{lemma}[Christoffel functions]\label{lem:christoffel}
For $1\le m\le\frac n2+1$,
\[
 \Lambda_m(z_1;\mu^*)=c_W\Pi_\eta(z_1^0)\Lambda_m(z_1^0;\mu^0)(1+O(1/(nm))).
\]
\end{lemma}

\begin{proof}
The bounds for $\mu^0$ use \eqref{eq:finite-all} and (b) for $u^0$; the bounds for
$\mu^*$ use (a) and (b) for $p_j^*$ and $u^*$, which are the conclusions of
\cref{lem:orthogonalization}, and $a_m^*\le1$, $a_m^0\le\nrm{J^0}\le C$. Write $\Lambda^0,R^0$ and
$\Lambda^*,R^*$ for the two problems; by (b), $\Lambda^0\asymp m^{-2}$.

\emph{Masses.} Let $(\Lambda,R,K,y)$ be either problem with its point, assume
$\Lambda\le Cm^{-2}$, let $x$ lie between $z_k^0$ and $z_k$, and let $p_j$ be the orthonormal polynomials of the
problem. By (a) and (b), $\sqrt{n\mathfrak w_k^0}\,|p_j(x)|\le C$, $\sqrt{n\mathfrak w_k^0}\,|p_j'(x)|\le Cn^2/\kappa_k$
and $|p_j(y)|\le C\sqrt m$ for $j\le m$. If $k\notin A_{1/2}$, then
$|x-y|\ge\frac13$, since $x\le\frac12+Cn^{-2}$ and $y\ge1-Cn^{-2}$. The Christoffel--Darboux formula with $a_m\le C$ gives
$|K_m(x,y)|\le C\sqrt m/\sqrt{n\mathfrak w_k^0}$; differentiating the quotient, and using $n^2/\kappa_k\ge1$ for the
term with $(x-y)^{-2}$, gives
$|\partial_xK_m(x,y)|\le C\sqrt m\,n^2/(\kappa_k\sqrt{n\mathfrak w_k^0})$. Since $R=\Lambda K_m(\cdot,y)$ and $\Lambda m^2\le C$,
\begin{equation}\label{eq:mass-far}
 \mathfrak w_k^0R(x)^2\le\frac{C\Lambda^2m}n\le\frac{C\Lambda}{nm},\qquad
 \mathfrak w_k^0|R(x)R'(x)|\le\frac{C\Lambda^2mn}{\kappa_k}\le\frac{C\Lambda n}{m\kappa_k}\qquad(k\notin A_{1/2}).
\end{equation}
If $k\in A_{1/2}$, then $\kappa_k=k$, and the termwise bounds for $K_m(x,y)=\sum_{j<m}p_j(x)p_j(y)$,
$|K_m(x,y)|\le Cm^{3/2}/\sqrt{n\mathfrak w_k^0}$ and
$|\partial_xK_m(x,y)|\le Cm^{3/2}n^2/(k\sqrt{n\mathfrak w_k^0})$, give
$\mathfrak w_k^0|RR'|(x)\le C\Lambda^2m^3n/k\le C\Lambda mn/k$. By the mean value theorem,
$|R(z_k)^2-R(z_k^0)^2|\le2|\epsilon_k|\max|RR'|$ over $x$ between $z_k^0$ and $z_k$; with \eqref{eq:node-fine} on
$A_{1/2}$ and \eqref{eq:node-error} off it,
\begin{equation}\label{eq:shift}
 \sum_k\mathfrak w_k^0|R(z_k)^2-R(z_k^0)^2|\le C\Lambda\Bigl(\sum_{k\in A_{1/2}}\frac{mn}k\cdot\frac k{n^5}
 +\sum_{k\notin A_{1/2}}\frac n{m\kappa_k}\cdot\frac1{n^2\kappa_k}\Bigr)\le\frac{C\Lambda}{nm},
\end{equation}
because the first sum has at most $n$ terms and $m\le n$, and $\sum_k\kappa_k^{-2}\le C$. For $k=1$,
$n\mathfrak w_1^0\asymp n^{-1}$ by \eqref{eq:weight-bounds}, so $|R'|\le C\Lambda m^{3/2}n^{5/2}\le Cn^{5/2}$ between
$z_1^0$ and $z_1$, and $|R(z_1)-R(z_1^0)|\le Cn^{5/2}|\epsilon_1|\le Cn^{-2}$.

\emph{Upper bound.} The masses apply to $R^0$. By \cref{lem:weights},
\[
 \int(R^0)^2\dd\mu^*=c_W\int\Pi_\eta(R^0)^2\dd\mu^0
 +c_W\sum_k\mathfrak w_k^0\Pi_\eta(z_k^0)\bigl[(t_k-1)R^0(z_k)^2+R^0(z_k)^2-R^0(z_k^0)^2\bigr],
\]
and the sum is $O(\Lambda^0/(nm))$ by \eqref{eq:mass-far}, \eqref{eq:shift},
$\sum_k|t_k-1|\le C$ and $|t_k-1|\le Cn^{-3}\log n$ on $A_{1/2}$. By \eqref{eq:cd-taylor}
with $H=\Pi_\eta$, $\int\Pi_\eta(R^0)^2\dd\mu^0=\Lambda^0(\Pi_\eta(z_1^0)+O(n^{-2}m^{-1}\log n))$.
Dividing by $R^0(z_1)^2=1+O(n^{-2})$ gives
$\Lambda^*\le c_W\Pi_\eta(z_1^0)\Lambda^0(1+C/(nm))$; in particular $\Lambda^*\le Cm^{-2}$.

\emph{Lower bound.} Since $\Lambda^*\le Cm^{-2}$, the masses apply to $R^*$, and
\begin{multline*}
 \int(R^*)^2\dd\mu^0=\frac1{c_W}\int\frac{(R^*)^2}{\Pi_\eta}\dd\mu^*
 +\sum_kW_kR^*(z_k)^2\Bigl(\frac1{\Pi_\eta(z_k^0)t_k}-\frac1{\Pi_\eta(z_k)}\Bigr)\\
 +\sum_k\mathfrak w_k^0\bigl(R^*(z_k^0)^2-R^*(z_k)^2\bigr),
\end{multline*}
where the bracket is $O(|t_k-1|+n^{-2}|z_k-z_k^0|\log n)$, so the last two terms are
$O(\Lambda^*/(nm))$. By \eqref{eq:cd-taylor} with $H=1/\Pi_\eta$ and
$\Pi_\eta(z_1)=\Pi_\eta(z_1^0)(1+O(n^{-7}\log n))$ by \cref{lem:weights} and \eqref{eq:node-fine},
$\Lambda^0\le\Lambda^*(1+C/(nm))/(c_W\Pi_\eta(z_1^0))$.
\end{proof}

\begin{proposition}[Transfer]\label{prop:transfer}
$(G_{J_n^*})_{ii}=(G_{J^0})_{ii}(1+O(n^{-1}))$ uniformly in $0\le i\le n-1$.
\end{proposition}

\begin{proof}
\emph{Ground states.} Both spectral measures are probability measures, so
$\Lambda_1=1$ for both. Write \cref{lem:christoffel} as
$\Lambda_m(z_1;\mu^*)=c_W\Pi_\eta(z_1^0)\Lambda_m(z_1^0;\mu^0)(1+e_m)$, $|e_m|\le C/(nm)$;
at $m=1$ it gives $c_W\Pi_\eta(z_1^0)=(1+e_1)^{-1}=1+O(n^{-1})$. Hence
$K_m^*=K_m^0(1+e_1)/(1+e_m)$ for $K_m^*=1/\Lambda_m(z_1;\mu^*)$ and
$K_m^0=1/\Lambda_m(z_1^0;\mu^0)$, and since $(u_m)^2=K_{m+1}-K_m$ for both
measures,
$(u_m^*)^2-(1+e_1)(u_m^0)^2/(1+e_{m+1})=(1+e_1)K_m^0(e_m-e_{m+1})/((1+e_m)(1+e_{m+1}))$.
By (b), $K_m^0\asymp m^2$, so this difference is $O(m^2/(nm))=O(m/n)$ because
$|e_m|+|e_{m+1}|\le C/(nm)$. Hence $(u_m^*)^2-(u_m^0)^2=O((m+1)/n)=O((u_m^0)^2/n)$ for
$m\le\frac{n-1}2$ ($u_0=1$ for both), and persymmetry gives $u_{n-1-m}=u_m$ for both.

\emph{Couplings.} For $m\le\frac n2$ the monic multiple of $p_m^0$ is admissible
for $Z_m(\mu^*)$, so $Z_m(\mu^*)\le Z_m(\mu^0)\int (p_m^0)^2\dd\mu^*$, and
$\int (p_m^0)^2\dd\mu^*=c_W(1+\sum_k\mathfrak w_k^0[(\theta_k-1)p_m^0(z_k)^2+p_m^0(z_k)^2-p_m^0(z_k^0)^2])=c_W(1+O(n^{-1}))$,
the $k$-th term being at most $C\log(2+\kappa_k)/(n\kappa_k^2)$ by (a), \eqref{eq:weight-ratio} and \eqref{eq:node-error}. The same argument with $p_m^*$ in place of $p_m^0$, using (a) for $p_m^*$ from
\cref{lem:orthogonalization}, gives the reverse inequality, so
$Z_m(\mu^*)=c_WZ_m(\mu^0)(1+O(n^{-1}))$, and
$(a_m^*/a_m^0)^2=\frac{Z_m(\mu^*)Z_{m-1}(\mu^0)}{Z_m(\mu^0)Z_{m-1}(\mu^*)}=1+O(n^{-1})$;
persymmetry gives $a_{n-m}=a_m$.

\emph{Conclusion.} The top eigenvalues are $z_1$ and $z_1^0$ with $1-z_1^0\ge1/(Cn^2)$
and $|\epsilon_1|\le Cn^{-5}$, so $\epsilon_{J_n^*}=\epsilon_{J^0}(1+O(n^{-3}))$. Hence
$\epsilon_Ju_m^2$, $c_m$ and $u_i^2$ change by factors $1+O(n^{-1})$, and the
comparison part of \cref{lem:ground} with $\varepsilon=C/n$ concludes.
\end{proof}

\begin{proof}[Proof of \cref{thm:canonical}]
\Cref{lem:cos,prop:explicit}, $(1-\epsilon_N)^{-1}=1+O(n^{-2})$ and
\cref{prop:transfer} give \eqref{eq:profile-rate}, and with
\cref{cor:comparison-energy}, $E_n(J_n^*)=E_n(J^0)(1+O(n^{-1}))=\csin N^3(1+O(n^{-1}))$.
For $\beta=\pm\frac12$, $J^0=J_n^*$, and \cref{cor:comparison-energy}
gives the sharper statement.
\end{proof}

\section{Algebra and expansions of Section~\texorpdfstring{\ref{sec:signs}}{6}}\label{app:kernel}

\subsection{Equations in \texorpdfstring{$u$}{u}}\label{app:kernel-u}

\emph{The zero-mode equation.} Let $\delta_\lambda=\lambda\,\mathrm d/\mathrm d\lambda$. As
$\sqrt{\lambda}=\tanh\frac u2$,
$\sinh u=2\sqrt{\lambda}/(1-\lambda)$ and $\cosh u=(1+\lambda)/(1-\lambda)$; hence
$\delta_\lambda=\frac12\sinh u\,\partial_u$ and
$\delta_\lambda^2=\frac14\sinh^2u\,\partial_u^2+\frac14\sinh u\cosh u\,\partial_u$. Multiplied
by $\lambda$, the equation for $G$ becomes
$\delta_\lambda^2G=\lambda(\delta_\lambda+\frac12)^2G$. Since
$\delta_\lambda(\lambda^{1/4}G)=\lambda^{1/4}(\delta_\lambda+\frac14)G$,
$\psi=\sqrt2\,\lambda^{1/4}G$ satisfies
$(\delta_\lambda-\frac14)^2\psi=\lambda(\delta_\lambda+\frac14)^2\psi$, that is,
$(1-\lambda)(\delta_\lambda^2+\frac1{16})\psi=\frac12(1+\lambda)\delta_\lambda\psi$;
divided by $1-\lambda$, this is $\frac14\sinh^2u\,\psi''+\psi/16=0$, which is \eqref{eq:zero-mode}.

\emph{Appell's equation.} If $y_1''=ry_1$, $y_2''=ry_2$ and $w=y_1y_2$, then
$w''=2rw+2y_1'y_2'$ and $w'''=2r'w+2rw'+2r(y_1y_2'+y_1'y_2)$. For $y_1=y_2=\psi_i$ and
$r=-\frac14\sinh^{-2}u$, $w=a_i$ has $a_i'=2\psi_i\psi_i'$ and $a_i''=2\psi_i'^2-a_i/(2\sinh^2u)$.
Hence Appell's equation and, after multiplication by $2a_i$, the first integrals hold:
\begin{gather}
 w'''-4rw'-2r'w=0 ,\label{eq:appell}\\
 2a_ia_i''=a_i'^2-a_i^2\sinh^{-2}u\qquad(i=1,2).\label{eq:first-integral}
\end{gather}
For $r=-\frac14\sinh^{-2}u$ the left side of \eqref{eq:appell} is $V w$, as $-4r=\sinh^{-2}u$
and $-2r'=-\cosh u\sinh^{-3}u$; hence $V a_1=V a_2=0$. For $r=\nu_n^2-\frac14\sinh^{-2}u$ it
is $V w-4\nu_n^2w'$, so $V W_n=4\nu_n^2W_n'$.

\emph{The formula for $\Xi_0$.} By Leibniz's rule, $V(y_1y_2)=y_2V y_1+y_1V y_2+3(y_1'y_2')'+\cosh u\sinh^{-3}u\,y_1y_2$.
For $y_1=a_1$ and
$y_2=\frac14(a_2-a_1)$ we have $y_1y_2=R$, $V y_1=V y_2=0$ and $4y_1'y_2'=U:=a_1'(a_2'-a_1')$, so
$\Xi_0=-V R=-\frac34U'-\cosh u\sinh^{-3}u\,R$.

\subsection{Nome coordinates}\label{app:kernel-nome}

In the argument $q$, the nome of $\lambda$, Jacobi's
inversion~\cite[(20.9.1), (20.9.2)]{DLMF} gives $\sqrt{\lambda}=\Theta_2^2/\Theta_3^2$ and
$F(\lambda)=\Theta_3^2$, and $\Theta_3^4=\Theta_2^4+\Theta_4^4$~\cite[(20.7.5)]{DLMF} gives
$\sqrt{1-\lambda}=\Theta_4^2/\Theta_3^2$; in the argument $\rho$, the nome of $1-\lambda$,
the same holds with $\lambda$ and $1-\lambda$ exchanged. The Wronskian gives
$\ell'=-2/a_1$ and $s'=2/(\pi a_2)$, and $\psi_2/\psi_1=\ell/\pi=1/s$ gives
$a_2=a_1\ell^2/\pi^2$ and $a_1=a_2s^2$. With $a_1=2\sqrt{\lambda}F(\lambda)^2$,
$a_2=2\sqrt{\lambda}F(1-\lambda)^2$, $\Theta_2^2=4q^{1/2}\sigma^2$, the values of $\sinh u$,
$\cosh u$ in \cref{app:kernel-u}, $\delta_q=-\mathrm d/\mathrm d\ell$ and
$\delta_\rho=-\pi^{-1}\mathrm d/\mathrm ds$, this gives, in the argument $q$ in the first line
and $\rho$ in the second,
\begin{equation}\label{eq:B-nome}
\begin{gathered}
 a_1=2\Theta_2^2\Theta_3^2=8q^{1/2}\tau,\quad a_1/\sinh u=\Theta_4^4,\quad
 a_1\cosh u/\sinh u=\Theta_3^4+\Theta_2^4,\\
 a_2=2\Theta_3^2\Theta_4^2=2\Pi^2,\quad a_2/\sinh u=\Theta_2^4,\quad
 a_2\cosh u/\sinh u=\Theta_3^4+\Theta_4^4,\\
 \frac{\mathrm d}{\mathrm du}=\frac2{a_1}\,\delta_q=-\frac2{a_2}\,\delta_\rho,\qquad
 4R=a_1(a_2-a_1)=\frac{a_1^2(\ell^2-\pi^2)}{\pi^2}=a_2^2s^2(1-s^2).
\end{gathered}
\end{equation}

\subsection{The side \texorpdfstring{$u\le u_B$}{u <= u\_B}}\label{app:kernel-q}

By \eqref{eq:B-nome}, $a_1'=2\delta_q\log a_1=1+2\delta_q\tau/\tau=\chi_q/\tau$, and by
\eqref{eq:first-integral} and \eqref{eq:B-nome}, $2a_1a_1''=a_1'^2-\Theta_4^8$. Differentiating
$\pi^2(a_2-a_1)=a_1(\ell^2-\pi^2)$ and $4\pi^2R=a_1^2(\ell^2-\pi^2)$ with $\ell'=-2/a_1$ gives
\eqref{eq:B-q1}; its first identity times $a_1'$ is $\pi^2U=a_1'^2(\ell^2-\pi^2)-4\ell a_1'$,
whose derivative times $a_1$ is \eqref{eq:B-q2}:
\begin{gather}
 \pi^2(a_2'-a_1')=a_1'(\ell^2-\pi^2)-4\ell,\qquad 2\pi^2R'=a_1\bigl(a_1'(\ell^2-\pi^2)-2\ell\bigr),\label{eq:B-q1}\\
 \pi^2a_1U'=2a_1a_1'a_1''(\ell^2-\pi^2)-4\ell\,(a_1'^2+a_1a_1'')+8a_1' .\label{eq:B-q2}
\end{gather}
By $\Xi_1=\Xi_0+2R'$, the formula for $\Xi_0$ and \eqref{eq:B-nome},
$-4\pi^2a_1\Xi_1=3\pi^2a_1U'+(\ell^2-\pi^2)(\Theta_3^4+\Theta_2^4)\Theta_4^8-8\pi^2a_1R'$,
where $3\pi^2a_1U'$ is three times \eqref{eq:B-q2} and
$-8\pi^2a_1R'=-(\ell^2-\pi^2)4a_1^2a_1'+8\ell a_1^2$ by \eqref{eq:B-q1}. In the sum,
$2a_1a_1''=a_1'^2-\Theta_4^8$ turns $6a_1a_1'a_1''$ into $3a_1'(a_1'^2-\Theta_4^8)$ and
$12(a_1'^2+a_1a_1'')$ into $6(3a_1'^2-\Theta_4^8)$:
\begin{multline}\label{eq:psi-u}
 -4\pi^2a_1\Xi_1=(\ell^2-\pi^2)\bigl[(\Theta_3^4+\Theta_2^4)\Theta_4^8+3a_1'(a_1'^2-\Theta_4^8)-4a_1^2a_1'\bigr]\\
 -\ell\bigl[6(3a_1'^2-\Theta_4^8)-8a_1^2\bigr]+24a_1' .
\end{multline}
Multiplied by $\tau^3$, with $a_1'=\chi_q/\tau$ and $a_1^2=64q\tau^2$,
\eqref{eq:psi-u} becomes \eqref{eq:phi-hat} term by term.

\subsection{The side \texorpdfstring{$u\ge u_B$}{u >= u\_B}}\label{app:kernel-qc}

By \eqref{eq:B-nome}, $a_2'=-2\delta_\rho\log a_2=-4\delta_\rho\Pi/\Pi=\Pi_1/\Pi$, and by
\eqref{eq:first-integral} and \eqref{eq:B-nome}, $2a_2a_2''=\Pi_1^2/\Pi^2-\Theta_2^8$, that is,
$a_2''=\Pi_2/\Pi^4$. Differentiating $a_1=a_2s^2$ with $s'=2/(\pi a_2)$ gives
$a_1'=a_2's^2+4s/\pi$, hence
\begin{align*}
 U&=a_2'^2s^2(1-s^2)+(4/\pi)a_2'(s-2s^3)-16s^2/\pi^2,\\
 a_2U'&=-64s/\pi^3+(8/\pi^2)a_2'(1-6s^2)+(2/\pi)a_2'^2(2s-4s^3)\\
 &\quad+2a_2a_2'a_2''s^2(1-s^2)+(4/\pi)a_2a_2''(s-2s^3).
\end{align*}
Multiplied by $-\frac12\Pi^3$, with $a_2=2\Pi^2$, $a_2'=\Pi_1/\Pi$ and $a_2''=\Pi_2/\Pi^4$,
these become, in order, the five terms of the bracket in \eqref{eq:B-omega}. By
\eqref{eq:B-nome}, $\Pi^3a_2R\cosh u/\sinh^3u=\frac14\Pi^3(\Theta_3^4+\Theta_4^4)\Theta_2^8s^2(1-s^2)$,
and $\Pi^3a_2\Xi_0=\frac32(-\frac12\Pi^3a_2U')-\Pi^3a_2R\cosh u/\sinh^3u$:
\begin{multline}\label{eq:B-omega}
 \Pi^3a_2\Xi_0=\frac32\Bigl[\frac{32\Pi^3s}{\pi^3}-\frac4{\pi^2}\Pi^2\Pi_1(1-6s^2)
 -\frac{\Pi\Pi_1^2}\pi(2s-4s^3)\\
 -2\Pi_1\Pi_2s^2(1-s^2)-\frac4\pi\Pi\Pi_2(s-2s^3)\Bigr]
 -\frac{\Pi^3}4(\Theta_3^4+\Theta_4^4)\Theta_2^8\,s^2(1-s^2).
\end{multline}

\subsection{The bounds of Section~\texorpdfstring{\ref{ss:kernel}}{6.3}}\label{app:kernel-bounds}\label{app:kernel-coef}

The program of \cref{ss:verify} checks every comparison of explicit constants in \cref{ss:kernel}
and here in exact rational arithmetic, printing every intermediate value.

\emph{Coefficients.} The series $\sigma$, $\Theta_3$, $\tau$, $\chi_q$ and $\Theta_2^4/q$ have
nonnegative coefficients, and $\Theta_4(q)=\Theta_3(-q)$. Replacing $\Theta_4$ by $\Theta_3$
and each minus sign by a plus sign in the formulas for $C_q$ and $E_q$ gives
coefficientwise majorants $C^+$, $E^+$; put $P^+=P_q$. Each term in \cref{tab:coef} is an integer times a product of the series $\sigma=1+q^2$,
$\Theta_3=1+2q$, $\Theta_4=1-2q$ and $\Theta_2^4=16q\sigma^4=16q$ modulo $q^3$, which gives its coefficients of
$1$, $q$ and $q^2$.

\begin{table}[ht]
\centering\small
\caption{The terms of $C_q,E_q,P_q$ and of their majorants modulo $q^3$.}\label{tab:coef}
\begin{tabular}{@{}l@{\ \ }l@{\qquad}l@{\ \ }l@{}}
\toprule
term & mod $q^3$ & majorant term & mod $q^3$\\
\midrule
$\tau^3(\Theta_3^4+\Theta_2^4)\Theta_4^8$ & $1+20q-86q^2$ & $\tau^3(\Theta_3^4+\Theta_2^4)\Theta_3^8$ & $1+52q+1066q^2$\\
$3\chi_q(\chi_q^2-\tau^2\Theta_4^8)$ & $96q+1728q^2$ & $3\chi_q(\chi_q^2+\tau^2\Theta_3^8)$ & $6+216q+3324q^2$\\
$-256q\tau^4\chi_q$ & $-256q-7168q^2$ & $256q\tau^4\chi_q$ & $256q+7168q^2$\\
$C_q$ & $1-140q-5526q^2$ & $C^+$ & $7+524q+11558q^2$\\
\midrule
$6\tau(3\chi_q^2-\tau^2\Theta_4^8)$ & $12+528q+5592q^2$ & $6\tau(3\chi_q^2+\tau^2\Theta_3^8)$ & $24+672q+7728q^2$\\
$-512q\tau^5$ & $-512q-10240q^2$ & $512q\tau^5$ & $512q+10240q^2$\\
$E_q$ & $12+16q-4648q^2$ & $E^+$ & $24+1184q+17968q^2$\\
\midrule
$P_q=\tau^2\chi_q$ & $1+20q+154q^2$ & $P^+=P_q$ & $1+20q+154q^2$\\
\bottomrule
\end{tabular}
\end{table}

\emph{Tails.} Let $\alpha=\sum_kc_kq^k$ have a coefficientwise majorant $\alpha^+=\sum_kc_k^+q^k$, $|c_k|\le c_k^+$, let
$0<q_0<1$ and $\epsilon_\alpha=\alpha^+(q_0)-c_0^+-c_1^+q_0-c_2^+q_0^2$. For $0<q\le q_0$,
$|\sum_{k\ge3}c_kq^k|\le(q/q_0)^3\epsilon_\alpha$, and for $0<q\le q_0/2$ both $|\alpha-c_0|$ and $|\delta_q\alpha|$
are at most $(q/q_0)(\alpha^+(q_0)-c_0^+)$.

\emph{Values at $q_0=\frac1{72}$.} Coefficientwise $\sigma\le(1-q^2)^{-1}$ and $\Theta_3\le(1+q)/(1-q)$, as the
exponents $n(n+1)$ of $\sigma$ are distinct even numbers and the exponents $n^2$ of
$\Theta_3-1=2\sum_{n\ge1}q^{n^2}$ distinct positive integers. Hence, coefficientwise,
$\tau\le(1-q)^{-4}$, $\chi_q=\tau+2\delta_q\tau\le(1+7q)(1-q)^{-5}$,
$\Theta_3^4\le(1+q)^4(1-q)^{-4}$ and $\Theta_2^4\le16q(1-q^2)^{-4}$. The majorants
$C^+$, $E^+$, $P^+$ are polynomials with nonnegative coefficients in $q$, $\tau$,
$\chi_q$, $\Theta_3^4$ and $\Theta_2^4$, so these bounds at $q_0$ give $C^+(q_0)<17.1$,
$E^+(q_0)<44.7$ and $P^+(q_0)<1.32$, hence $\epsilon_C<\frac35$, $\epsilon_E<\frac45$ and $\epsilon_P<\frac1{50}$.

\emph{Proof of \eqref{eq:hat-bounds} and \eqref{eq:hat-deriv}.} Since $\epsilon_C/q_0^2<5526$,
$4648q_0+\epsilon_E/q_0<136$ and $154q_0+\epsilon_P/q_0<5$, the tail bound and
\cref{tab:coef} give, for $0<q\le q_0$, $C_q\le1-140q-(5526-\epsilon_C/q_0^2)q^2$,
$E_q\ge12+16q-136q$ and $P_q\le1+25q$, which give \eqref{eq:hat-bounds}. Since
$(C^+(q_0)-7)/q_0$, $(E^+(q_0)-24)/q_0$ and $(P^+(q_0)-1)/q_0$ are below $1600$, the bound
for $|\alpha-c_0|$ and $|\delta_q\alpha|$ gives \eqref{eq:hat-deriv}.

\emph{Proof of \eqref{eq:check-bounds}.} By~\cite[(20.7.11)]{DLMF} at $z=0$,
$\Pi=\Theta_4(y)^2$, hence $\Pi_1=-16\,\Theta_4(y)\,\delta_y\Theta_4(y)$; also $\Theta_2^8=256\,y\,\sigma^8$ with
$1\le\sigma=1+y+y^3+y^6+\cdots\le(1-y)^{-1}$. The series
$\Theta_4(y)=1-2y+2y^4-\cdots$ and $-\delta_y\Theta_4(y)=2y-8y^4+18y^9-\cdots$ alternate
with decreasing terms, so $1-2y\le\Theta_4(y)\le1$ and $0<-\delta_y\Theta_4(y)\le2y$. As
$y<\frac1{96}$, $(1-2y)^2>\frac{19}{20}$ and $(1-y)^{-8}<\frac98$; this gives
$\frac{19}{20}\le(1-2y)^2\le\Pi\le1$, $0<\Pi_1\le32y$ and
$0<64y((1-2y)^4-4y)\le-\Pi_2\le64y(1-y)^{-8}<72y$.
The series $\Theta_3^4+\Theta_4^4=\Theta_3(\rho)^4+\Theta_3(-\rho)^4$ has nonnegative coefficients
and equals $2\Theta_4^4+\Theta_2^4$ by~\cite[(20.7.5)]{DLMF}; at $\rho=0.102$ it is at most
$2(1-2\rho+2\rho^4)^4+16\rho(1-\rho^2)^{-4}<\frac{13}5$. Hence
$(\Theta_3^4+\Theta_4^4)\Theta_2^8\le\frac{13}5\cdot256\cdot\frac98\,y<750y$.

\emph{Proof of $\Xi_0>0$ on $[u_B,\infty)$.}
For $s\ge s_B$ the second and third terms in the bracket of \eqref{eq:B-omega} are
nonnegative, as $2s^2>1$, and the fourth is nonnegative for $s\le1$. Also
$s^3e^{-4\pi s}\le e^{-4\pi}$ for $s\ge1$. The maximum of $e^{-2\pi s}(2s^2-1)$ over $s>0$ is
$\frac{2s_0}\pi e^{-2\pi s_0}<\frac1{400}$, attained at the root $s_0>\frac78$ of $2\pi s^2-2s-\pi=0$. On $[s_B,1]$,
$s(1-s^2)\le1/(2\sqrt2)$, as $s_B>1/\sqrt2$. Dividing \eqref{eq:B-omega} by $s$ and using $\Pi\le1$,
$y=e^{-2\pi s}<\frac1{96}$, these bounds and \eqref{eq:check-bounds}, we obtain
\begin{multline*}
 \frac{\Pi^3a_2\Xi_0}{s}\ge\frac{48\Pi^3}{\pi^3}-3\Pi_1\,|\Pi_2|\,s(s^2-1)_+
 -\frac6\pi|\Pi_2|(2s^2-1)-\frac14(\Theta_3^4+\Theta_4^4)\Theta_2^8\,s(1-s^2)_+\\
 \ge\frac{48}{\pi^3}\Bigl(\frac{19}{20}\Bigr)^3-3\cdot32\cdot72\,e^{-4\pi}-\frac6\pi\cdot\frac{72}{400}
 -\frac{750}{4\cdot96\cdot2\sqrt2}\\
 >\frac{13}{10}-\frac1{40}-\frac7{20}-\frac7{10}>0 .
\end{multline*}

\emph{Proof of \eqref{eq:tail-A}.} For $u\ge u_B$, differentiation of $4R=a_2^2s^2(1-s^2)$
gives $-R'=\frac12a_2[a_2's^2(s^2-1)+2s(2s^2-1)/\pi]
\le\frac12a_2[(\Pi_1/\Pi)s^4+4s^3/\pi]$, as $a_2'=\Pi_1/\Pi>0$. Heine's
integral and $\cosh u+\sinh u\cosh\zeta\ge2\sinh u\cosh^2\frac\zeta2$ give
$Q_3(\cosh u)\le(16\sinh^4u)^{-1}\int_0^\infty\cosh^{-8}\frac\zeta2\dd\zeta=2/(35\sinh^4u)$, so
$D_3<W_3\le\frac4{1225}\sinh^{-7}u$. With $\sinh u=a_2/(16\rho\sigma^4)$,
$t=\pi s$, $\mathrm du=\frac{a_2}2\dd t$ and $a_2=2\Pi^2$,
\[
 I_3\le\frac{16^7}{1225\cdot32\,\pi^4}\int_{\pi^2/\ell_B}^\infty
 e^{-7t}\,\frac{\sigma^{28}}{\Pi^{10}}\Bigl(\frac{\Pi_1}\Pi\,t+4\Bigr)t^3\dd t .
\]
Here $\sigma^{28}\Pi^{-10}\le(1-y)^{-28}(1-2y)^{-20}<\frac52$, and
$(\Pi_1/\Pi)\,t\le\frac{640}{19}\,t\,e^{-2t}<1$,
as $te^{-2t}$ decreases for $t>\frac12$ and $\pi^2/\ell_B>2.29$. Since
$16^7\cdot\frac52\cdot5<900\cdot1225\cdot32\,\pi^4$ and $t^3\le8e^{3(t-2)/2}$ for $t\ge2$,
$I_3\le900\int_2^\infty t^3e^{-7t}\dd t\le\frac{14400}{11}e^{-14}<\frac1{500}$.

\section*{Acknowledgements}
The authors thank Kam Cheong Au for a valuable discussion of the moments of complete elliptic
integrals and their $L$-values, and for his advice: he explained how the method of~\cite{Au2025}
converts such moments into modular $L$-values and the role of the Fricke involution in them,
and pointed to the literature on their arithmetic nature. They thank Wadim Zudilin for his interest in this work,
for the historical context of its arithmetic part, and for directing them to related work, including that of K.~C.~Au.

\section*{Use of AI tools}
The authors used the language models Claude Opus 5.5 (Anthropic) and GPT-6.1 Astra (OpenAI) for:
(i)~checking the longest proofs and chains of symbolic transformations, in addition to the authors' own verification;
(ii)~an assessment of the novelty of the methods, and suggestions of known methods that shorten a proof where such a
method is easier to check or more general;
(iii)~recommendations on places where a result or the order of a proof needs an explanation in prose;
(iv)~editing notation, typesetting and grammar;
(v)~developing the Lean formalization and checking its correspondence to the article.
The authors take full responsibility for the content of the article and the accompanying formalization.

\end{document}